\documentclass[a4paper,10pt]{amsart}
\usepackage{amsthm,amsmath,amsfonts,amssymb}
\usepackage{bm}
\usepackage[margin=28mm]{geometry}
\usepackage{mathtools,mathrsfs}
\usepackage{enumitem}

\usepackage{xurl}

\usepackage[pdfdisplaydoctitle,colorlinks,breaklinks,urlcolor=blue,linkcolor=blue,citecolor=blue]{hyperref}
\usepackage{aliascnt}
\usepackage[nameinlink,noabbrev]{cleveref}

\newcommand{\A}{\mathcal{A}}

\newcommand{\D}{\mathbb{D}}

\newcommand{\E}{\mathcal{E}}

\newcommand{\F}{\mathcal{F}}

\newcommand{\HH}{\mathcal{H}}

\newcommand{\M}{\mathcal{M}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\T}{\mathbb{T}}

\DeclareMathOperator{\trace}{Tr}

\renewcommand{\epsilon}{\varepsilon}
\renewcommand{\setminus}{\smallsetminus}

\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\wick}[1]{:\mathrel{#1}:}

\newtheorem{theorem}{Theorem}[section]
\newtheorem*{introtheorem}{Theorem}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\newaliascnt{hypothesis}{theorem}
\newtheorem{hypothesis}[hypothesis]{Hypothesis}
\aliascntresetthe{hypothesis}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\newaliascnt{question}{theorem}

\aliascntresetthe{question}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmata}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\numberwithin{equation}{section}

\newbox\aiusebox
\newenvironment{aiuse}{\begin{abstract}
}{\end{abstract}\global\setbox\aiusebox=\box\abstractbox
}

\title[Phase Transition in Point Vortex Ensembles]{Phase Transition and Spontaneous Translation Symmetry Breaking in Negative Temperature Point Vortex Ensembles}
\author[F. Grotto]{Francesco Grotto}
\address{Francesco Grotto, Dipartimento di Matematica, Università di Pisa, Largo Bruno Pontecorvo 5, 56127 Pisa, Italia.}
\email{francesco.grotto@unipi.it}
\author[M. Romito]{Marco Romito}
\address{Marco Romito, Dipartimento di Matematica, Università di Pisa, Largo Bruno Pontecorvo 5, 56127 Pisa, Italia.}
\email{marco.romito@unipi.it}

\date\today

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Phase Transition and Spontaneous Translation Symmetry Breaking in Negative Temperature Point Vortex Ensembles},pdfauthor={Francesco Grotto and Marco Romito},
 pdfsubject={Quenched vortex strengths, phase transitions, large deviations and Gaussian fluctuations},
 pdfkeywords={point vortices, negative temperature, Gaussian fluctuations, sinh-Gordon}}
\newcommand{\Expect}{\mathbb E}

\newcommand{\V}{\mathcal V}
\newcommand{\Uset}{\mathcal U}
\newcommand{\Sfun}{\mathcal S}
\newcommand{\cG}{\mathcal G}
\newcommand{\cB}{\mathcal B}
\newcommand{\EllK}{\mathrm K}
\newcommand{\EllE}{\mathrm E}
\newcommand{\Dettwo}{\det\nolimits_2}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\DeclareMathOperator{\sn}{sn}
\DeclareMathOperator{\cn}{cn}
\DeclareMathOperator{\dn}{dn}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\artanh}{artanh}

\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator*{\argmax}{arg\,max}

\newcommand{\dx}{\,\mathrm dx}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Law}{\operatorname{Law}}
\newcommand{\bh}{\beta_H}
\newcommand{\bs}{\beta_{\mathrm{stab}}}
\newcommand{\bc}{\beta_{\mathrm{coll}}}
\newcommand{\bp}{\beta_{\mathrm{phase}}}
\newcommand{\dettwo}{\operatorname{det}\nolimits_2}

\newcommand{\calC}{\mathcal C}
\newcommand{\calE}{\mathcal E}

\newcommand{\eps}{\varepsilon}

\begin{document}

\begin{aiuse}
This work was largely generated and proof-checked by large language
models through a series of interactions with the authors. It extends
the study of negative-temperature point vortex ensembles initiated in
the authors' previous works, retaining several of their main ideas.
The authors intend to release an expanded version with a fuller
exposition in the near future.
\end{aiuse}

\begin{abstract}
We establish a canonical phase transition and spontaneous translation
symmetry breaking for balanced two-species point vortices on the
square torus. A sharp inequality identifies the transition at
$\beta=4\pi^2$, below collapse at $\beta=16\pi$. In the intervening
regime, all global minimizers form one translation orbit of an explicit
dipole. We prove a large deviation principle below collapse and
identify the uniform random phase, phase-centered Gaussian
fluctuations, and precise partition asymptotics in the ordered regime.
For general prescribed bounded strengths, we distinguish global
ordering, local instability, and collapse.
\end{abstract}

\setbox\abstractbox=\vtop{\unvbox\aiusebox
  \vskip10pt
  \unvbox\abstractbox
}
\maketitle
\tableofcontents
\clearpage

\section{Introduction}
We prove a phase transition and spontaneous breaking of translation
symmetry in a canonical ensemble of two species of point vortices on
the square torus. With equal populations of strengths $+1$ and $-1$,
the equilibrium changes at an explicit negative temperature from a
spatially uniform state to a dipole of oppositely signed vortex
clouds. We identify every globally minimizing profile throughout the
ordered regime and describe both its random position and the Gaussian
fluctuations around it. These two-species results are the main focus
of the paper. They are embedded in a theory for general prescribed
bounded vortex strengths, which also explains how the transition
depends on the strength distribution.

The spatial domain is the unit square torus
$\T^2=\mathbb R^2/\mathbb Z^2$, with Lebesgue measure $dx$ of mass one
and mean-zero Green kernel $G=(-\Delta)^{-1}$. For prescribed strengths
$\xi_i$, the canonical law and partition function are
\begin{equation*}
 d\mu_{N,\beta}=Z_N(\beta)^{-1}e^{\beta E_N}\,dx^{\otimes N},
 \qquad
 E_N=\frac1N\sum_{i<j}\xi_i\xi_jG(x_i-x_j).
\end{equation*}
Thus $\beta>0$ corresponds to negative physical inverse temperature.
Particles are labeled and self-interactions are omitted. In the
balanced case we take $N=2n$, with exactly $n$ strengths of each sign,
and write $Z_N^\pm$ for the partition function and
$L_n^\pm=n^{-1}\sum_{\xi_i=\pm1}\delta_{x_i}$ for the two empirical
probability measures. The mean-field signed vorticity is
$\mathfrak q_N=(L_n^+-L_n^-)/2$.

\subsection{The two-species transition and its equilibrium profiles}
For conditional probability densities $\rho_+,\rho_-$, let
$\Ent(\rho)=\int\rho\log\rho$ and $Q(f)=\langle f,Gf\rangle$.
The balanced density free energy is
\begin{equation*}
 \A_\beta(\rho_+,\rho_-)
 =\frac12[\Ent(\rho_+)+\Ent(\rho_-)]
 -\frac\beta8 Q(\rho_+-\rho_-).
\end{equation*}
We extend this action by $+\infty$ outside the finite-entropy domain.
Its minimizers correspond to those of the potential action
\begin{equation}\label{intro:action}
 \F_\beta(u)=\frac1{2\beta}\int|\nabla u|^2
 -\frac12\log\int e^u-\frac12\log\int e^{-u},
 \qquad \int u=0,
\end{equation}
through $\rho_\pm=e^{\pm u}/\int e^{\pm u}$.
The first nonzero eigenvalue of $-\Delta$ is $4\pi^2$.

\begin{introtheorem}
For every real $u\in H^1(\T^2)$,
\begin{equation*}
 \log\int e^u+\log\int e^{-u}
 \le\frac1{4\pi^2}\int|\nabla u|^2.
\end{equation*}
The coefficient is optimal, and equality holds only for constants.
Consequently, the unique balanced minimizing density pair is $(1,1)$
for $0<\beta\le4\pi^2$. For every $4\pi^2<\beta<16\pi$, all
minimizing potentials form one free translation orbit
$\{U_\beta(\cdot-a):a\in\T^2\}$ of an explicit nonconstant profile.
The corresponding densities are
$\rho_{\pm,\beta}=e^{\pm U_\beta}/A_\beta$, where
$A_\beta=\int e^{U_\beta}=\int e^{-U_\beta}$.
At these nonconstant profiles, the Hessian has precisely the two
translation zero modes and is strictly positive transverse to them.
\end{introtheorem}
The sharp inequality, complete minimizing set, and Hessian assertion
are proved in Theorems~\ref{pde:thm:main} and~\ref{ell:thm:main} and
Proposition~\ref{fl:prop:nondeg}; the exact transition is stated in
Corollary~\ref{pde:cor:transition}.

The profile is concrete. With $\EllK(m)$ and $\EllE(m)$ the complete
elliptic integrals with parameter $m$, put
\begin{equation*}
 \begin{split}
 U_m(x,y)&=4\artanh\!\left[
 \sqrt{\frac m{1-m}}\,
 \cn\bigl(2\EllK(m)(x+y)\mid m\bigr)
 \cn\bigl(2\EllK(m)(x-y)\mid m\bigr)\right],\\
 \mathfrak b(m)&=16\EllK(m)
 \bigl[4\EllE(m)-(3-2m)\EllK(m)\bigr].
 \end{split}
\end{equation*}
The map $\mathfrak b$ is a strictly increasing bijection from
$(0,1/2)$ onto $(4\pi^2,16\pi)$, and
$U_\beta=U_{m_\beta}$ with $\mathfrak b(m_\beta)=\beta$.
Each conditional density has one maximum, and the two maxima are
separated by the half-diagonal $(1/2,1/2)$ of the torus. Exchanging the
species translates the same dipole and creates no additional orbit.
The branch emerges continuously: for each fixed $r$, as
$\beta\downarrow4\pi^2$,
\begin{equation*}
 U_\beta(x,y)=\sqrt{\frac{2(\beta-4\pi^2)}{\pi^2}}
 \bigl(\cos2\pi x+\cos2\pi y\bigr)
 +O_{C^r}\bigl((\beta-4\pi^2)^{3/2}\bigr).
\end{equation*}
There is no nonconstant global minimizer coexisting with the flat
state at the transition and no later exchange between inequivalent
minimizing branches in $(4\pi^2,16\pi)$.

The variational classification describes the finite-particle
ensemble through a large deviation principle. Write
$p(\beta)=-\min\A_\beta$ and
$\M_\beta=\operatorname*{argmin}\A_\beta$.
\begin{introtheorem}
For every $0<\beta<16\pi$, the balanced empirical pair satisfies a
speed-$N$ large deviation principle in the weak topology, with good
rate function $I_\beta=\A_\beta+p(\beta)$, and
$N^{-1}\log Z_N^\pm(\beta)\to p(\beta)$.
It concentrates exponentially in every fixed weak neighborhood of
$\M_\beta$. In particular,
\begin{equation*}
 \begin{cases}
 (L_n^+,L_n^-)\longrightarrow(dx,dx)\quad\text{in probability},
       &0<\beta\le4\pi^2,\\[2pt]
 (L_n^+,L_n^-)\Longrightarrow
 (\rho_{+,\beta}(\cdot-a)dx,\rho_{-,\beta}(\cdot-a)dx),
       &4\pi^2<\beta<16\pi,
 \end{cases}
\end{equation*}
where $a$ is Haar-uniform on $\T^2$.
\end{introtheorem}
The full statements are Corollaries~\ref{mf:thm:ldp}
and~\ref{mf:cor:orbit}.

This gives the precise sense of spontaneous translation symmetry
breaking. Every finite-$N$ Gibbs law is translation invariant, and
each one-particle marginal remains uniform. Above $4\pi^2$, a typical
empirical configuration nevertheless has a nonconstant macroscopic
profile with a uniformly random position. Conditioning on that
position, or aligning the configuration with its dipole, selects one
member of the minimizing orbit. Averaging over the position restores
the symmetry and conceals the ordered profile.

The transition can also be expressed through a scalar order parameter.
For $k\in\mathbb Z^2$, define
\begin{equation*}
 \widehat{\mathfrak q}_N(k)
 =\frac1N\sum_{i=1}^N\xi_i e^{-2\pi i k\cdot x_i},
 \qquad
 M_N=\left(|\widehat{\mathfrak q}_N(1,0)|^2
          +|\widehat{\mathfrak q}_N(0,1)|^2\right)^{1/2}.
\end{equation*}
The empirical-pair limit implies $M_N\to M(\beta)$ in probability,
where $M(\beta)=0$ for $0<\beta\le4\pi^2$ and $M(\beta)>0$ for
$4\pi^2<\beta<16\pi$. Positivity follows from the strict coordinate
monotonicity of the centered profile and
$-\Delta U_\beta=\beta\mathfrak q_\beta$, where
$\mathfrak q_\beta=(\rho_{+,\beta}-\rho_{-,\beta})/2$.
The branch expansion above gives
\begin{equation*}
 M(\beta)=\frac{\sqrt{\beta-4\pi^2}}{\pi}
 +O\bigl((\beta-4\pi^2)^{3/2}\bigr)
 \qquad(\beta\downarrow4\pi^2).
\end{equation*}
Thus the ordering has exponent $1/2$. Translation invariance forces
the expectation of each nonzero Fourier coefficient to vanish at
every $N$; its magnitude detects the ordered phase without selecting
the dipole's position.

There is a thermodynamic singularity as well. The reduced quartic
form \eqref{critical:quartic}, evaluated along the explicit minimizing
branch, yields
\begin{equation*}
 p(\beta)=
 \begin{cases}
 0,&0<\beta\le4\pi^2,\\[2pt]
 \displaystyle\frac{(\beta-4\pi^2)^2}{8\pi^4}
 +O\bigl((\beta-4\pi^2)^3\bigr),&\beta\downarrow4\pi^2
 \text{ from above}.
 \end{cases}
\end{equation*}
The action along this branch has a one-sided analytic expansion:
the profile is analytic in $\sqrt m$ near zero, its action is even
in $\sqrt m$, and $\mathfrak b'(0)=2\pi^2$. Consequently $p$ is
$C^1$ across the transition, while
$p''(4\pi^2-)=0$ and $p''(4\pi^2+)=1/(4\pi^4)$.
The energy conjugate to $\beta$ is continuous, with no latent heat.
This is therefore a continuous, second-order transition in the
Ehrenfest sense; see \cite[\S1.1.2]{TongSFT} for this classification
and its relation to an order parameter. The singularity concerns
the large-$N$ mean-field limit on the fixed torus; finite-$N$
partition functions are analytic near $4\pi^2$.

\subsection{Fluctuations and Onsager condensation}
The random phase is also essential at the fluctuation scale. Below
the transition, the signed vorticity fluctuates around zero. Above
it, one must first remove a random macroscopic dipole and its two
translation directions. Let $a_N$ be the equivariant
maximum-likelihood phase defined later, and in the ordered regime set
\begin{equation*}
 \eta_N^\sigma=\frac1{\sqrt N}
 \left(\sum_{\xi_i=\sigma}\delta_{x_i-a_N}
       -\frac N2\rho_{\sigma,\beta}\,dx\right),\qquad \sigma=\pm1.
\end{equation*}
All Gaussian fields below have zero spatial mean; their homogeneous
covariance operators act on $L^2_0(\T^2)$.
For a self-adjoint Hilbert--Schmidt operator $K$ with eigenvalues
$\kappa_j<1$, our regularized determinant convention is
$\Dettwo(I-K)=\prod_j(1-\kappa_j)e^{\kappa_j}$.

\begin{introtheorem}
For every $s>1$, the balanced ensemble has the following fixed-parameter
limits as $N=2n\to\infty$.
If $0<\beta<4\pi^2$, then
\begin{equation*}
 \sqrt N\,\mathfrak q_N\Longrightarrow
 \mathcal N\bigl(0,(I-\beta G)^{-1}\bigr)
 \quad\text{in }H^{-s}(\T^2),\qquad
 Z_N^\pm(\beta)\longrightarrow\Dettwo(I-\beta G)^{-1/2}.
\end{equation*}
If $4\pi^2<\beta<16\pi$, then
\begin{equation*}
 \begin{gathered}
 (a_N,\eta_N^+,\eta_N^-)
 \Longrightarrow(a,\eta_\beta^+,\eta_\beta^-)
 \quad\text{in }\T^2\times H^{-s}(\T^2)^2,\\
 Z_N^\pm(\beta)=C_\beta N e^{Np(\beta)}(1+o(1)).
 \end{gathered}
\end{equation*}
where $a$ is Haar-uniform and independent of the centered Gaussian
pair $\eta_\beta$, and $C_\beta$ is explicit and positive.
The Gaussian covariance is obtained by inverting the density Hessian
on the mass-preserving orthogonal complement of the translation
scores, in the weighted density space defined below.
\end{introtheorem}
The flat result is given in Theorem~\ref{fl:thm:flat}. The
phase-centered theorem is Theorem~\ref{fl:thm:main}, with covariance
and partition constant in \eqref{fl:eq:covariance}
and~\eqref{fl:eq:Zasymp}. The two-dimensional minimizing orbit gives
the factor $N$ in the nonconstant-phase partition asymptotic. The
unshifted field $\sqrt N\,\mathfrak q_N$ is not tight in that phase;
the Gaussian law describes the remainder after subtracting and
aligning the dipole. At $\beta=4\pi^2$ the macroscopic law is still
flat, but the first four Fourier directions have degenerate quadratic
precision. We prove $Z_N^\pm(4\pi^2)\ge cN$ and
$N^{-1}\log Z_N^\pm(4\pi^2)\to0$ in
Proposition~\ref{critical:prop}. A rescaled critical fluctuation law
and endpoint-uniform asymptotics are left open.

These results give a precise canonical realization of Onsager's
negative-temperature condensation picture. The ordering transition
occurs at $4\pi^2$, strictly before the collapse threshold
$16\pi$. Throughout the interval between them the two vortex clouds
are smooth, have positive width, and minimize the global free energy.
Their profiles, separation, random position, and fluctuations are all
identified. In particular, the uniform averaged density is compatible
with macroscopic clustering in a typical configuration. The
phase-centered limit separates this positional randomness from
internal Gaussian fluctuations of the ordered state.

There is also an exact link to concentration at the upper end of
the branch. For centered mean-field minimizers, as
$\beta\uparrow16\pi$,
\begin{equation*}
 \begin{gathered}
 \rho_{+,\beta}\,dx\Rightarrow\delta_{(0,0)},\qquad
 \rho_{-,\beta}\,dx\Rightarrow\delta_{(1/2,1/2)},\\
 \ell_\beta\sim\frac{\sqrt{16\pi-\beta}}{4\pi},\qquad
 \ell_\beta^2\rho_{+,\beta}(\ell_\beta z)
 \longrightarrow\frac1{\pi(1+|z|^2)^2}.
 \end{gathered}
\end{equation*}
The concentration scale and local limit are proved in
Subsection~\ref{sec:balanced-endpoints}. This is a separate limit of
the mean-field profiles; the particle partition function is infinite
at $\beta=16\pi$ for $N\ge4$. The resulting description connects the
continuous onset of an ordered dipole to its eventual concentration,
while distinguishing both from the dynamical formation and lifetime
of Onsager vortices. Comparisons with earlier condensation theories,
simulations, and experiments are given in the literature discussion
below.

\subsection{General prescribed strengths and the partition estimates}
The balanced case fits into a common quenched framework. Assume
$|\xi_i^{(N)}|\le M$ and
$\nu_N=N^{-1}\sum_i\delta_{\xi_i^{(N)}}\Rightarrow\nu$, with
$q_j=\int\xi^j\,d\nu$ and $q_2>0$. The strength law is prescribed;
no averaging over strengths occurs inside the Gibbs weight. For
mean-zero $u\in H^1(\T^2)$, define
\begin{equation*}
 L_\nu(u)=\int\log\left(\int e^{\xi u}\,dx\right)\nu(d\xi),
 \qquad
 \bh=\inf_{\substack{u\ne0\\\int u=0}}
 \frac{\int|\nabla u|^2}{2L_\nu(u)}.
\end{equation*}
The global homogeneous threshold $\bh$, the homogeneous stability
threshold $\bs=4\pi^2/q_2$, and the collapse threshold
$\bc=8\pi/\calC_\nu$ satisfy
$8\pi/q_2\le\bh\le\min\{\bs,\bc\}$. Here $\calC_\nu$ is the
supremum of $(\int_K\xi\,d\nu)^2/\nu(K)$ over positive-mass
Borel sets of strengths contained in either strict half-line.
For conditional densities $r_\xi$, write
\begin{equation*}
 F_{\beta,\nu}(r)=\int\Ent(r_\xi)\,\nu(d\xi)
 -\frac\beta2 Q\!\left(\int\xi(r_\xi-1)\,\nu(d\xi)\right).
\end{equation*}

\begin{introtheorem}
For every $0<\beta<\bc$, the marked empirical measure
$\widehat\rho_N=N^{-1}\sum_i\delta_{(x_i,\xi_i)}$ satisfies a
speed-$N$ large deviation principle on
$\mathcal P(\T^2\times[-M,M])$ with the weak topology.
Its good rate equals $F_{\beta,\nu}-\min F_{\beta,\nu}$ on
finite-entropy measures with strength marginal $\nu$, and is
$+\infty$ otherwise. Moreover,
$N^{-1}\log Z_N(\beta)\to-\min F_{\beta,\nu}$.
For every $0<\beta<\bh$ and every $s>1$,
\begin{equation*}
 \begin{split}
 Z_N(\beta)&\longrightarrow\Dettwo(I-\beta q_2G)^{-1/2},\\
 \frac1{\sqrt N}\sum_i\xi_i^{(N)}(\delta_{x_i}-dx)
 &\Longrightarrow
 \mathcal N\bigl(0,q_2(I-\beta q_2G)^{-1}\bigr)
 \quad\text{in }H^{-s}(\T^2).
 \end{split}
\end{equation*}
\end{introtheorem}
These conclusions are proved in Theorems~\ref{thm:ldp},
\ref{thm:partition}, and~\ref{thm:clt}, together with
Corollary~\ref{thm:subcollapse}. The thresholds are identified in
Theorem~\ref{thm:thresholds}. If $\bh<\bc$, every
$\bh<\beta<\bc$ has nonhomogeneous global minimizers. Fourth-order
examples show that $\bh$ can lie strictly below both stability and
collapse, even for neutral two-species laws with unequal strengths.
For symmetric bounded strength laws, the balanced sharp inequality
instead gives $\bh=\bs=4\pi^2/q_2$, with uniqueness also at that
parameter. Thus neutrality alone does not determine the transition
mechanism.

The probabilistic input is partition-function control with a strict
temperature margin. We give two proofs: a stopped cluster expansion
combined with interaction splitting for one species, and a
Bou\'e--Dupuis stochastic-control argument for general prescribed
strengths. The first covers the whole one-species range $\beta<8\pi$.
The second gives order-one bounds in the homogeneous regime and
exponential-scale bounds throughout strict subcollapse. For the
nonconstant balanced phase, a localized exponential estimate supplies
the additional uniform integrability needed for the phase-centered
Gaussian theorem.

\subsection{Sources of the arguments and comparison with the literature}
Our two immediate probabilistic starting points are the cluster expansion and
the Gaussian representation of the authors' previous works~\cite{Grotto2026,GR2020}.
The former proves the determinant limit
and Gaussian vorticity fluctuations for one species on the square torus
at sufficiently small negative physical inverse temperature. We retain
its canonical cancellations and unicyclic skeletons, but split off a
fixed smooth interaction before estimating the singular remainder. The
latter develops partition-function convergence to the energy--enstrophy
Gaussian ensemble at positive physical temperature on the torus and in
bounded domains. The real Gaussian transform used for attractive
interactions here has a different sign from the oscillatory transform
appropriate to repulsion. In both approaches, a uniform partition bound
at a slightly larger parameter is the decisive input for the Gaussian
change of measure; the independent-reference limit is a canonical
$U$-statistic limit of the type studied by Dynkin--Mandelbaum~\cite{DM1983}.

The full-subcritical one-species bound must also be compared directly
with the recent preprint of Delgadino--Gvalani--Rosenzweig~\cite{DGR2026sharp}.
They prove an order-one partition bound for
the periodic attractive logarithmic gas under a global log-HLS
inequality, using a positive-definite smooth/singular splitting,
centering inside cells, and an overcrowding estimate. In dimension two
their kernel is $2\pi G$; their parameter is therefore $\beta/(2\pi)$
in our convention. The scalar torus inequality gives their threshold
$B=4$, so their result already supplies the bound for our one-species
ensemble throughout $\beta<8\pi$.
For the one-species case our treatment provides two further alternative arguments,
but our results extend to a more general setting treating prescribed signed and
unequal intensities and fluctuations around a nonconstant translation orbit.
The shared principle of restricting local particle counts also appears in our localized
ultraviolet estimate, whose reference densities are nonuniform and
whose enlarged moment parameter can exceed the unrestricted collapse
threshold.

Our second partition-control argument comes from the stochastic
variational approach to singular Gibbs measures. The representation
formula is due to Bou\'e--Dupuis~\cite{BD1998}, with the
infinite-dimensional extensions in \cite{BudDup2000,Budhiraja2024}.
Barashkov--Gubinelli~\cite{BarashkovGubinelli2020} use stochastic
control and renormalized coercivity to construct the $\Phi^4_3$ measure;
the Wick and covariance estimates here are also related to those in
Barashkov--Gunaratnam--Hofstetter~\cite{BGH2023}. These works supply the
variational method rather than a vortex partition theorem. The
model-specific work below is the exact cancellation of the divergent
variance, control of noise-dependent shifts in two size regimes, and
the distinction between a zero-additive-constant global inequality,
which gives an order-one bound, and an additive inequality, which gives
only the exponential-scale bound needed for large deviations.

The variable-strength variational problem and its concentration
threshold are grounded in Ricciardi--Suzuki~\cite{RS2014}. Their
average of logarithms is the appropriate quenched functional, and their
strict-subcritical theorem supplies the boundedness input stated below.
Conditional entropy duality then permits a common treatment
of homogeneous stability, global minimization, and same-sign
concentration. Our threshold comparison and the optimized fourth-order
examples concern the separation of these mechanisms for a fixed
strength law; neutrality and symmetry of that law have different
consequences. The balanced sharp inequality makes the global threshold
explicit for every symmetric bounded strength law.

The marked large-deviation argument draws on the logarithmic
quasi-continuity mechanism of Bodineau--Guionnet~\cite{BG1999} and the
free-energy perspective of Berman~\cite{Berman}. Mariani~\cite{Mariani2018}
provides the equivalence with $\Gamma$-convergence of scaled relative
entropies on laws of empirical measures. The additional points required
by our deterministic triangular arrays are recovery laws with exactly
the actual empirical strength marginal and a local collision estimate
compatible with the whole strict-subcollapse range. We prove the
unnormalized variational limit before deriving pressure. An ordinary
continuum free-energy $\Gamma$-limit, or convergence of mean energy
under an arbitrary order-$N$ entropy bound, would not replace these
steps.

Onsager's negative-temperature mechanism~\cite{Onsager1949}
predicts that sufficiently energetic vortex configurations favor
large-scale organization of like-signed vortices. Joyce--Montgomery~\cite{JM1973}
develop this picture through negative-temperature guiding-center
plasma states. The rigorous canonical and microcanonical theories of
Caglioti--Lions--Marchioro--Pulvirenti~\cite{CLMP1992,CLMP1995},
Kiessling~\cite{Kiessling1993}, and Eyink--Spohn~\cite{EyinkSpohn1993}
establish the entropy--energy formulation and the role of
nonuniform equilibria in logarithmic vortex systems. Our balanced
results refine that picture by identifying the complete canonical
minimizing orbit and its finite-particle fluctuations on the square
torus. The ensemble and geometry are part of this conclusion; we do
not infer equivalence with a microcanonical ensemble.

There are direct physical precedents for two-species Onsager
condensation. Billam et al.~\cite{Billam2014}
study neutral vortices in a periodic square through microcanonical
sampling with a core-separation constraint and Gross--Pitaevskii
simulations, obtaining opposite-sign macroscopic clusters and
large-scale kinetic-energy accumulation. Simula--Davis--Helmerson~\cite{Simula2014}
find the emergence of two coherent Onsager vortex clusters in
simulations of an isolated planar superfluid and explain their
formation through evaporative heating of vortices. These works
address dynamical routes and quantum-fluid realizations. Our results
give equilibrium statements for the singular canonical point-vortex
measure, with a particle-limit theorem throughout its ordered regime.

Yu--Billam--Nian--Reeves--Bradley~\cite{Yu2016} give a particularly
close mean-field comparison. For a neutral gas in a disk, their
microcanonical theory describes a continuously emerging dipole,
circulation-exchange and rotational symmetry breaking, and a
clustering transition distinct from high-energy supercondensation.
Our distinction between ordering and singular concentration therefore
has precedents. The additional conclusions here are the exact
canonical thresholds on the square torus, the classification of
all global minimizers across the ordered interval, and the full
empirical-measure and phase-centered fluctuation limits. In the
present geometry species exchange is already realized by a
translation, so the minimizing set has one orbit. Fluctuation
descriptions also precede our work: Esler--Ashbee~\cite{EA2015}
develop microcanonical statistics and a transition from unimodal to
bimodal leading-mode distributions. Their distinction between
fluctuation and hydrodynamic energy scalings is relevant when
comparing those laws with our speed-$N$ variational limit and the
Gaussian remainder around its nonconstant minimizers.

The experiments of Gauthier et al.~\cite{Gauthier2019} and
Johnstone et al.~\cite{Johnstone2019} observe vortex clustering and
the emergence of large-scale flow in planar superfluids, supporting
the physical relevance of negative-temperature vortex ordering.
They concern confined Bose--Einstein condensates driven away from
global equilibrium, rather than the canonical torus limit proved
here. Our equilibrium theory identifies a sharply defined onset,
the ordered profiles that can be hidden by spatial averaging, and
the fluctuations after their random position is removed; it does
not establish an inverse cascade, a formation time, or a lifetime
for these structures. More generally, the speed-$N$ LDP locates
minimizers but does not determine relative weights of inequivalent
coexisting phases on subexponential scales.

For the scalar elliptic input, Lin--Lucia~\cite{LL2007} identify
periodic minimizers and give the sharp zero-additive-constant inequality
on rectangular tori. Gui--Moradifam~\cite{GM} and
Gu--Gui--Hu--Li~\cite{GGHL2021} develop symmetry and uniqueness for the
single-exponential mean-field equation, the latter on arbitrary flat
tori. The balanced functional here involves two separately normalized
exponentials, so those scalar classifications do not establish its
sharp inequality. The circle estimate used in its analysis follows
from Lebedev--Milin in the form recalled by Chang--Gui~\cite{CG}.

Explicit elliptic sinh--Poisson vortex arrays are classical; early
constructions include Ting--Chen--Lee~\cite{TCL1987}. The product
family of Kuvshinov--Schep~\cite{KS2000}, recalled in
Chow--Tsang--Mak~\cite[Eq.~(4)]{CTM2003}, contains the family used
here after rotation and period normalization. More precisely, set
their moduli to $k=k_1=\sqrt m$ and their wave numbers to
$r=s=2\sqrt2\EllK(m)$, and rotate to
$\xi=(x+y)/\sqrt2$, $\eta=(x-y)/\sqrt2$.
Gurarie--Chow~\cite{GC2004} also study diagonal and elongated arrays
and their dynamical stability numerically. Those stability observations
do not establish a canonical entropy-Hessian kernel.
We claim neither the
first construction of that family nor a classification of every
stationary sinh--Gordon solution. The argument below instead proves
that every nonconstant global minimizer in the balanced square-torus
problem belongs to the specified orbit, identifies the canonical
parameter and its exact range, and proves the normal Hessian
nondegeneracy needed for the fluctuation theorem. An explicit solution
formula alone gives none of these variational or spectral conclusions.

Several recent results place the partition and fluctuation questions
in a broader setting. Delgadino--Gvalani--Rosenzweig~\cite{DGR2026HS}
obtain quantitative determinant normalization and linear-statistics
limits for diffusive log/Riesz gases in the Hilbert--Schmidt regime,
with an attractive logarithmic result in a perturbative range.
Wang--Zhao~\cite{WZ2026} prove uniform partition estimates and
determinant limits for repulsive modulated Coulomb-type energies at
all positive temperatures on Euclidean space. These results treat
more kernels and quantitative questions that we do not address because of our focus on the fluid dynamical vortex model, but
do not identify the signed balanced translation orbit at negative
temperature. Chodron de Courcel--Rosenzweig--Serfaty~\cite{CdCRS2025}
distinguish stability and uniqueness thresholds and prove entropic
propagation of chaos for the attractive periodic log gas using
modulated free energy; their dynamics is overdamped and differs from
the Hamiltonian vortex interpretation. Ren--Wang~\cite{RenWang2026}
give sharp quantitative chaos estimates for mean-field Gibbs measures
under their convexity and regularity hypotheses. Our fixed-tag result
is qualitative and uses deletion of finitely many interactions.

Positive-temperature generalized-Euler equilibria with random strengths
and their fluctuations are studied by Geldhauser--Romito~\cite{GeldhauserRomito2021},
with a jointly vanishing interaction cutoff for the more singular kernels.
Grotto--Luongo--Romito~\cite{GLR2024} establish space-time equilibrium
fluctuation limits for neutral vortices in bounded domains. The
present work remains stationary; in particular its phase-centered
Gaussian law is not a theorem about motion of the phase. For recent
comparisons at other scales, Andreasson--Svensson~\cite{AS2026}
characterize finite-particle collapse and endpoint cluster measures
for general logarithmic couplings on the sphere, whereas our
$\bc$ describes boundedness of the limiting free energy and the
strict range below it. Carre\~no-Donoso et al.~\cite{Carreno2026}
study dipolar and zonal states of an imbalanced gas in a disk using
microcanonical theory, simulations, and annihilation--reinjection
dynamics. Those results motivate related phase questions but do not
replace the canonical torus classification or the centered Gaussian
limit proved here.

\subsection{Organization of the paper}
Section~\ref{part:general} develops the common density--potential
duality, compactness estimates, threshold comparisons, and examples
for prescribed strengths. Section~\ref{part:analytic} treats the
balanced equation: polarization and a third-order Jacobi identity
classify global minimizers, the elliptic parameter identifies the
transition and the complete orbit, and the linearized analysis gives
normal nondegeneracy. It also gives the endpoint concentration scales
and quantitative stability at the transition.

Section~\ref{part:partition} contains the two alternative
partition-control arguments in full. Section~\ref{part:ldp} proves the
marked large deviation principle, deriving pressure from an
unnormalized lifted free-energy limit before normalizing the
relative entropy. Recovery laws retain the actual finite-$N$
strength marginal, and local collision estimates handle the
logarithmic singularity. The balanced empirical-pair LDP follows
by specialization.

Section~\ref{part:statistics} proves the independent-reference limit
and Gaussian change of measure once, and derives homogeneous
partition asymptotics, marked chaos, and fixed-tag convergence in
total variation. Section~\ref{part:neutral} proves the balanced
phase-centered theorem using localized exponential integrability
and an exact translation-pinning identity, and concludes with the
critical behavior.

All distributional fluctuation fields lie in $H^{-s}(\T^2)$ for
every $s>1$ and have zero spatial average. All cutoffs, spatial
partitions, and inverse temperatures are fixed before the particle
limit unless stated otherwise. The general-array statements are
asymptotic and allow a finite exceptional initial segment of
nonnormalizable particle laws. The rectangular scalar example is
explicitly identified as such.

\section{General strengths: variational theory and thresholds}\label{part:general}

\subsection{The quenched ensemble and variational formulation}\label{par:heat-regularization}
Let $\T^2=\R^2/\mathbb Z^2$, with normalized Lebesgue measure $dx$. All spatial potentials and fluctuation fields have zero spatial average. Let
\begin{equation}
 A=-\Delta,\qquad G=A^{-1}\quad\text{on }L^2_0(\T^2),\qquad
 \lambda_1=4\pi^2,\qquad\lambda_k=4\pi^2|k|^2\quad(k\in\mathbb Z^2\setminus\{0\}).
\end{equation}
We also write $G(x-y)$ for its kernel, normalized by $\int G=0$. Its diagonal singularity is
\begin{equation}\label{eq:green-sing}
 G(x)=-\frac1{2\pi}\log |x|+O(1)\qquad(x\longrightarrow0).
\end{equation}
In particular, $G\in L^2(\T^2)$, and $G$ is Hilbert--Schmidt but not trace class as an operator on $L^2_0$.

For each $N$, prescribe deterministic intensities $\xi_1^{(N)},\ldots,\xi_N^{(N)}$ satisfying
\begin{equation}\label{eq:marks}
 |\xi_i^{(N)}|\le M,\qquad
 \nu_N=\frac1N\sum_{i=1}^N\delta_{\xi_i^{(N)}}\Rightarrow\nu,
 \qquad q_2:=\int\xi^2\,\nu(d\xi)>0.
\end{equation}
Superscripts $(N)$ are suppressed when no ambiguity is possible. Write
\begin{equation}
 m_N=\frac1N\sum_i\xi_i,\qquad q_N=\frac1N\sum_i\xi_i^2,
 \qquad q_j=\int\xi^j\,\nu(d\xi).
\end{equation}
Then $q_N\to q_2$ and $m_N\to q_1$. Zero intensity is permitted. Neither neutrality nor symmetry of the intensity law is assumed.

With $P_N=dx^{\otimes N}$, define
\begin{equation}
 E_N(x)=\frac1N\sum_{i<j}\xi_i\xi_jG(x_i-x_j),\qquad
 Z_N(\beta)=\Expect_{P_N}e^{\beta E_N},\qquad
 d\mu_{N,\beta}=Z_N(\beta)^{-1}e^{\beta E_N}\,dP_N.
\end{equation}
The sign convention is important: $\beta>0$ corresponds to \emph{negative physical inverse temperature}. Self-interactions are excluded. Nonzero mean intensity is compatible with this convention because $G$ annihilates constants.
The Gibbs law and its empirical law are defined whenever $Z_N(\beta)<\infty$.
All general-array asymptotic assertions concern sufficiently large $N$ and
disregard any finite exceptional initial segment. A bound (P) at $b>\beta$
implies this eventual integrability by H\"older; it is proved in the ranges used below.

The marked empirical measure and centered vorticity fluctuation are
\begin{equation}\label{eq:empirical}
 \widehat\rho_N=\frac1N\sum_i\delta_{(x_i,\xi_i)},\qquad
 \eta_N=\frac1{\sqrt N}\sum_i\xi_i(\delta_{x_i}-dx).
\end{equation}
The deterministic centering in $\eta_N$ is $m_Ndx$, not $q_1dx$. Replacing it by $q_1dx$ adds $\sqrt N(m_N-q_1)dx$, which need not vanish without a rate assumption. On mean-zero test functions the two centerings agree.

The two specializations developed below are the identical-strength one-species law $\nu=\delta_1$ and the balanced law $\nu=\tfrac12(\delta_1+\delta_{-1})$, with exactly equal finite populations. The general ensemble keeps the full prescribed intensity array; an intensity law is never averaged inside the Gibbs weight.

An admissible state is a measurable family of probability densities $r=(r_\xi)_{\xi\in[-M,M]}$ on $\T^2$, with fixed intensity marginal $\nu$. Set
\begin{align}
 H_\nu(r)&=\int\nu(d\xi)\int r_\xi\log r_\xi\dx,\\
 w_r(x)&=\int\xi(r_\xi(x)-1)\,\nu(d\xi),\qquad
 \calE_\nu(r)=\ip{w_r}{Gw_r},\label{eq:w}\\
 F_{\beta,\nu}(r)&=H_\nu(r)-\frac\beta2\calE_\nu(r).\label{eq:freeenergy}
\end{align}
We initially restrict to finite entropy; the energy is then finite, as proved below. The zero-temperature notation is not used here. At the homogeneous state $r_\xi\equiv1$, both entropy and energy are zero.

For mean-zero $u\in H^1(\T^2)$ define
\begin{equation}
 D(u)=\int|\nabla u|^2\dx,\qquad
 L_\nu(u)=\int\log\left(\int e^{\xi u}\dx\right)\nu(d\xi),\qquad
 J_{\beta,\nu}(u)=\frac{D(u)}{2\beta}-L_\nu(u).
\end{equation}
This is an \emph{average of logarithms}, not the logarithm of an average over intensities. It is the quenched variational formulation; the density--potential duality is consistent with \cite{RS2014}.

On a unit-area rectangular torus, set $\rho_0=\min\{8\pi,\lambda_1\}$. Lin--Lucia \cite[Theorem~1.1 and (1.4)]{LL2007} prove
\begin{equation}\label{eq:LL-input}
 \log\int e^u\dx\le\frac{D(u)}{2\rho_0},\qquad \int u=0,
\end{equation}
with equality only for $u=0$. In particular, on the unit square,
\begin{equation}\label{eq:scalar-square}
 \log\int e^u\dx\le\frac{D(u)}{16\pi}.
\end{equation}
This is a zero-additive-constant inequality, not merely the usual boundedness version of Moser--Trudinger. It implies, for every finite $L,t$,
\begin{equation}\label{eq:exp-H1-ball}
 \sup_{\substack{\int u=0\\D(u)\le L^2}}\int e^{t|u|}\dx
 \le 2\exp\left(\frac{t^2L^2}{16\pi}\right).
\end{equation}
The last assertion follows by $e^{t|u|}\le e^{tu}+e^{-tu}$; it is a consequence rather than a separate imported theorem.

\begin{lemma}\label{lem:entropy-duality}
For each mean-zero $u\in H^1(\T^2)$,
\begin{equation}\label{eq:entropy-var}
 L_\nu(u)=\sup_r\{\ip{w_r}{u}-H_\nu(r)\},
\end{equation}
where the supremum is attained at $r_\xi=e^{\xi u}/\int e^{\xi u}$. For every finite-entropy state $r$, $w_r\in H^{-1}_0(\T^2)$ and
\begin{equation}\label{eq:rough-energy-bound}
 \calE_\nu(r)\le\frac{q_2}{4\pi}H_\nu(r).
\end{equation}
\end{lemma}
\begin{proof}
The nonnegativity of conditional relative entropy gives, for each $\xi$,
\begin{equation*}
 \int r_\xi\log r_\xi\dx-\xi\int r_\xi u\dx
 +\log\int e^{\xi u}\dx\ge0.
\end{equation*}
The identity follows after integrating in $\nu$, with equality at the indicated conditional exponential density. Integrability is justified by the entropy inequality applied to $\pm 2\xi u$ and \eqref{eq:exp-H1-ball}; alternatively begin with bounded $u$ and truncate. The maximizing exponential density has finite entropy, since $\int e^{M|u|}(1+|u|)\dx<\infty$ and $\int e^{\xi u}\dx\ge1$.

Averaging \eqref{eq:scalar-square} applied to $\xi u$ gives
\begin{equation}\label{eq:average-scalar}
 L_\nu(u)\le C_\nu D(u),\qquad C_\nu=\frac{q_2}{16\pi}.
\end{equation}
For smooth mean-zero $u$ and $t>0$, \eqref{eq:entropy-var} applied to $\pm tu$ yields
\begin{equation*}
 |\ip{w_r}{u}|\le\frac{H_\nu(r)}{t}+C_\nu tD(u).
\end{equation*}
Optimizing in $t$ shows $|\ip{w_r}{u}|\le2\sqrt{C_\nu H_\nu(r)D(u)}$. Thus $w_r$ extends to an element of $H^{-1}_0$ and
$\norm{w_r}_{\dot H^{-1}}^2\le4C_\nu H_\nu(r)$, which is \eqref{eq:rough-energy-bound}. If $H_\nu(r)=0$, all $r_\xi=1$ almost everywhere and the conclusion is immediate.
\end{proof}

\noindent\emph{Green energies and heat regularization.}
For a spatial density $f$, write $H(f)=\int f\log f$; for a mean-zero distribution $g$ of finite Green energy write $Q(g)=\langle g,Gg\rangle$.
The $H^{-1}$ energy above agrees with the singular-kernel integral, and its mixed versions are compatible with heat approximation. Here are the details used in the density formulation. For a probability density $f$ of finite entropy, the preceding estimate for the law $\delta_1$ gives $Q(f-1)\le H(f)/(4\pi)$. Let $C_t=e^{t\Delta}G$. The heat-kernel formula gives
\begin{equation*}
 C_t\ge\min G,\qquad G-C_t=\int_0^t(p_s-1)\,ds\ge-t,\qquad C_t\le G+t.
\end{equation*}
The Fourier quantities $\langle f,C_t*f\rangle$ increase to $Q(f-1)$ as $t\downarrow0$. Since $C_t\to G$ off the diagonal, Fatou's lemma applied after subtracting $\min G$ shows that $\iint G(x-y)f(x)f(y)\,dx\,dy$ is finite and at most this Fourier limit. The upper bound $C_t\le G+t$ gives the reverse inequality in the limit. Thus the two definitions coincide.

For two such densities, Fourier Cauchy--Schwarz bounds the mixed heat energies by the product of their finite self-energy square roots. Applying the same Fatou and upper-bound argument to the positive product measure identifies the mixed integral with its Fourier limit as well. Constants disappear because $G$ has zero mean. The argument extends to nonnegative finite-mass densities by normalization, and then to signed combinations by their positive and negative parts. In particular it applies to the marked vorticity: the nonnegative densities $v_\pm=\int\xi_\pm r_\xi\,\nu(d\xi)$ have masses $m_\pm=\int\xi_\pm\,\nu(d\xi)$, and, when $m_\pm>0$, conditional Jensen gives
\begin{equation*}
 H(v_\pm/m_\pm)\le\frac1{m_\pm}\int\xi_\pm H(r_\xi)\,\nu(d\xi)\le\frac{M}{m_\pm}H_\nu(r).
\end{equation*}
Parts of zero mass are absent. This justifies all singular-kernel pairings in $\calE_\nu$ on the finite-entropy domain.

Heat regularization contracts conditional entropy. For $r_\xi^t=e^{t\Delta}r_\xi$, weak lower semicontinuity therefore gives $H_\nu(r^t)\to H_\nu(r)$, while Fourier convergence gives $\calE_\nu(r^t)\to\calE_\nu(r)$. The positive heat kernel supplies smooth strictly positive spatial densities. These are the continuum approximation properties used in the exact-mark recovery construction of Lemma~\ref{lem:quenched-recovery}.

\begin{hypothesis}\label{ass:H}
For the inverse temperature $\beta>0$ under consideration, there exists $\gamma>\beta$ such that, for all sufficiently large $N$ and every mean-zero $u\in H^1(\T^2)$,
\begin{equation*}\tag{H}
 L_{\nu_N}(u)=\frac1N\sum_{i=1}^N\log\int e^{\xi_i u}\dx
 \le\frac{D(u)}{2\gamma}.
\end{equation*}
There is no additive constant, and the same $\gamma$ works for all these $N$.
\end{hypothesis}

\begin{hypothesis}
For some $\gamma>\beta$ and $A_\gamma<\infty$, uniformly for all sufficiently large $N$,
\begin{equation*}\tag{B}\label{eq:B}
 L_{\nu_N}(u)\le \frac{D(u)}{2\gamma}+A_\gamma
 \qquad\text{for every mean-zero }u\in H^1(\T^2).
\end{equation*}
\end{hypothesis}

\begin{hypothesis}
For the chosen $\beta>0$, there exist $b>\beta$, $C_b<\infty$, and $N_0$ such that
\begin{equation*}\tag{P}
 Z_N(b)\le e^{C_bN}\qquad(N\ge N_0).
\end{equation*}
\end{hypothesis}
Hypothesis (H) is the case of zero additive constant. Hypothesis (B) permits negative nonhomogeneous minima and coexistence; its passage from the limiting law to the empirical laws is proved in Lemma~\ref{lem:additive-transfer}.

\begin{theorem}\label{thm:mf}
The mean-field problems satisfy
\begin{equation}\label{eq:duality}
 \inf_r F_{\beta,\nu}(r)=\inf_{\int u=0}J_{\beta,\nu}(u).
\end{equation}
Minimizing pairs are related by
\begin{equation}\label{eq:mf-equation}
 r_\xi(x)=\frac{e^{\xi u(x)}}{\int e^{\xi u}\dx},\qquad
 u=\beta Gw_r,\qquad
 -\Delta u=\beta\int\xi\left(\frac{e^{\xi u}}{\int e^{\xi u}\dx}-1\right)\nu(d\xi).
\end{equation}
Under \cref{ass:H}, the limiting law also satisfies $L_\nu(u)\le D(u)/(2\gamma)$, and
\begin{equation}\label{eq:entropy-gap}
 \frac\gamma2\calE_\nu(r)\le H_\nu(r),\qquad
 F_{\beta,\nu}(r)\ge\left(1-\frac\beta\gamma\right)H_\nu(r).
\end{equation}
Thus the homogeneous state is the unique minimizer. The homogeneous Hessian is strictly positive, with
\begin{equation}
 I-\beta q_2G\ge\left(1-\frac\beta\gamma\right)I.
\end{equation}
The corresponding finite-$N$ inequalities hold with $\nu_N,q_N$.
\end{theorem}

\begin{remark}
In this theorem, uniqueness and spectral stability are consequences of (H), not extra assumptions. Conversely, uniqueness alone on a noncompact variational space does not automatically imply (H). The precise converse below collapse, with strict homogeneous stability, is stated in \cref{prop:attainment}.
\end{remark}

\begin{proof}[Proof of the duality and coercivity assertions of \cref{thm:mf}]
Introduce the joint functional
\begin{equation}
 \mathscr A_\beta(r,u)=H_\nu(r)+\frac{D(u)}{2\beta}-\ip{w_r}{u}.
\end{equation}
For fixed $u$, \cref{lem:entropy-duality} gives $\inf_r\mathscr A_\beta(r,u)=J_{\beta,\nu}(u)$. For fixed $r$, completion of the square gives
\begin{equation}\label{eq:square-completion}
 \mathscr A_\beta(r,u)
 =F_{\beta,\nu}(r)+\frac1{2\beta}D(u-\beta Gw_r).
\end{equation}
Taking the two infima in either order proves \eqref{eq:duality}. Equality cases give \eqref{eq:mf-equation}; no minimax interchange is used, only two infima.

For a fixed $u$, the map $\xi\mapsto\log\int e^{\xi u}\dx$ is continuous on $[-M,M]$, by domination by $e^{M|u|}$. Hence (H) passes from $\nu_N$ to $\nu$. The entropy inequality gives
\begin{equation*}
 H_\nu(r)\ge\ip{w_r}{u}-\frac{D(u)}{2\gamma}.
\end{equation*}
Taking the supremum over $u\in H^1_0{}^{\!\mathrm{mean}}$ yields
$H_\nu(r)\ge\gamma\calE_\nu(r)/2$, and then \eqref{eq:entropy-gap}. Equality in the final lower bound is possible only if $H_\nu(r)=0$, because $\gamma>\beta$. This identifies the unique homogeneous minimizer.
\end{proof}

\begin{lemma}\label{lem:hessian}
At $r_\xi=1$, on the quenched tangent space $\int h_\xi\dx=0$, the Hessian is
\begin{equation}
 \delta^2F_{\beta,\nu}(1)[h,h]
 =\int\norm{h_\xi}_2^2\,\nu(d\xi)
 -\beta\ip{\int\xi h_\xi\,\nu(d\xi)}{G\int\xi h_\xi\,\nu(d\xi)}.
\end{equation}
It is strictly coercive if and only if $\beta<\lambda_1/q_2$. If $L_\nu\le D/(2\gamma)$, then $\gamma q_2\le\lambda_1$.
\end{lemma}
\begin{proof}
The second variation of $r\log r$ at $r=1$ is $h^2$, and the energy is quadratic. For a real spatial eigenfunction with eigenvalue $\lambda_k$, the intensity-space quadratic form is
\begin{equation*}
 \norm{a}_{L^2(\nu)}^2-\frac\beta{\lambda_k}
 \left|\int\xi a(\xi)\,\nu(d\xi)\right|^2.
\end{equation*}
It has eigenvalue $1-\beta q_2/\lambda_k$ in the direction $\xi$, and eigenvalue $1$ in the orthogonal complement. Its smallest eigenvalue is $1-\beta q_2/\lambda_1$. This proves the stability assertion and the formula for $\bs$.

For smooth mean-zero $\varphi$, expand
\begin{equation*}
 L_\nu(t\varphi)=\frac{q_2t^2}{2}\norm{\varphi}_2^2+O(t^3).
\end{equation*}
The assumed inequality gives $\gamma q_2\norm{\varphi}_2^2\le D(\varphi)$. Testing a first eigenfunction yields $\gamma q_2\le\lambda_1$. The same argument works for $\nu_N$, so
\begin{equation}\label{eq:finite-gap}
 I-bq_NG_\eps\ge(1-b/\gamma)I\qquad(0<b<\gamma).
\end{equation}
This also completes the spectral assertion of \cref{thm:mf}; here $G_\eps=e^{-\eps A}G$ denotes the heat regularization used in the partition estimates.
\end{proof}

\subsection{Global transition, local stability, and collapse}

For a fixed bounded intensity law $\nu$ with $q_2>0$, define
\begin{equation}\label{eq:BH}
 \bh(\nu)=\inf_{\substack{u\ne0\,,\,\int u=0}}\frac{D(u)}{2L_\nu(u)}
 =\inf_{\calE_\nu(r)>0}\frac{2H_\nu(r)}{\calE_\nu(r)}.
\end{equation}
The first infimum is over $H^1(\T^2)$. Here $L_\nu(u)>0$ for $u\ne0$, by strict Jensen and $q_2>0$. The threshold $\bh$ is the upper endpoint of the strict (H) regime: a parameter $\gamma>\beta$ with $L_\nu\le D/(2\gamma)$ exists exactly when $\beta<\bh$.

The homogeneous stability and collapse thresholds are
\begin{equation}
 \begin{aligned}
 \bs&=\sup\{\beta:\text{the homogeneous Hessian is strictly positive}\},\\
 \bc&=\sup\{\beta:\inf F_{\beta,\nu}>-\infty\}.
 \end{aligned}
\end{equation}
For clarity, define the \emph{genuine pre-collapse phase threshold} by
\begin{equation}\label{eq:BP}
 \bp=\inf\{\beta\in(0,\bc):F_{\beta,\nu}\text{ has multiple minimizers}\},
 \qquad\inf\varnothing=+\infty.
\end{equation}
The numerical boundary of the interval with exactly one minimizer is instead $\bh$. If $\bh=\bc$, uniqueness can end because minimizers cease to exist, not because multiple minimizers appear. A critical minimizer exactly at $\bc$ is a separate endpoint question and is excluded from the definition \eqref{eq:BP}.

\begin{remark}
The threshold $\bs$ concerns the homogeneous branch. Nonhomogeneous equilibria have translation zero modes, so strict positivity at such an equilibrium is not the same question unless translations are first factored out. Similarly, ``one-sign'' below means all nonzero intensities have the same sign; it is not a synonym for a thermodynamic pure phase.
\end{remark}

Define
\begin{equation}\label{eq:Cnu}
 \calC_\nu=\sup_{\substack{K\subset(0,M]\ \mathrm{or}\ K\subset[-M,0)\\\nu(K)>0}}
 \frac{\left(\int_K\xi\,\nu(d\xi)\right)^2}{\nu(K)},
\end{equation}
where $K$ is Borel. The supremum is positive and at most $q_2$. Including zero intensities cannot improve it.

For a compactly supported probability law $\nu$, let $\calC_\nu$ be \eqref{eq:Cnu}. Ricciardi--Suzuki \cite[Theorem~4, with (6)]{RS2014} imply that
\begin{equation}\label{eq:RS-input}
 \inf_{\int u=0}\left\{\frac{D(u)}{2b}-L_\nu(u)\right\}>-\infty
 \quad\text{whenever}\quad b<\frac{8\pi}{\calC_\nu}.
\end{equation}
Their intensity interval $[-1,1]$ is converted to $[-M,M]$ by $\xi=M\alpha$ and $v=Mu$. We use only the strict subcritical theorem. Unboundedness above the displayed threshold is proved below by concentration; the general critical endpoint is left open here.

\begin{lemma}\label{lem:weak-exp}
If $u_n\rightharpoonup u$ in mean-zero $H^1(\T^2)$, then
\begin{equation}\label{eq:weak-L}
 L_\nu(u_n)\longrightarrow L_\nu(u).
\end{equation}
As $D(u)\to0$,
\begin{equation}\label{eq:small-H1}
 L_\nu(u)=\frac{q_2}{2}\norm{u}_2^2+O(D(u)^{3/2}),
\end{equation}
uniformly on sufficiently small $H^1$ balls for bounded intensity support.
\end{lemma}
\begin{proof}
Rellich compactness gives $u_n\to u$ in $L^2$. By the elementary exponential increment inequality,
\begin{equation*}
 \sup_{|\xi|\le M}\int|e^{\xi u_n}-e^{\xi u}|\dx
 \le M\norm{u_n-u}_2
 \left(\norm{e^{M|u_n|}}_2+\norm{e^{M|u|}}_2\right)\longrightarrow0,
\end{equation*}
where the bracket is uniformly bounded by \eqref{eq:exp-H1-ball}. Every normalizing integral is at least one, so the logarithm is Lipschitz on their range with Lipschitz constant at most one. This proves \eqref{eq:weak-L}.

For \eqref{eq:small-H1}, Taylor's formula gives, uniformly for $|\xi|\le M$,
\begin{equation*}
 \int e^{\xi u}\dx=1+\frac{\xi^2}{2}\norm{u}_2^2
 +O\left(\int|u|^3e^{M|u|}\dx\right).
\end{equation*}
The last integral is $O(D(u)^{3/2})$ by Sobolev, H\"older, and \eqref{eq:exp-H1-ball}. Expanding the logarithm adds an $O(D(u)^2)$ error. Integrating in $\nu$ proves the assertion.
\end{proof}

\begin{lemma}\label{lem:BH-equivalence}
For every $\gamma>0$, the following are equivalent:
\begin{equation}
 L_\nu(u)\le\frac{D(u)}{2\gamma}\quad\text{for all mean-zero }u;
 \qquad
 H_\nu(r)\ge\frac\gamma2\calE_\nu(r)\quad\text{for all }r.
\end{equation}
Consequently the two infima in \eqref{eq:BH} agree. The inequality with coefficient $1/(2\bh)$ holds, while a coefficient $1/(2\gamma)$ with $\gamma>\beta$ exists exactly for $\beta<\bh$.
\end{lemma}
\begin{proof}
The forward implication was proved by maximizing the entropy inequality over $u$ in the duality argument above. Conversely, Cauchy--Schwarz in $\dot H^{-1}$--$\dot H^1$ gives
\begin{equation*}
 \ip{w_r}{u}-H_\nu(r)
 \le\sqrt{\calE_\nu(r)D(u)}-\frac\gamma2\calE_\nu(r)
 \le\frac{D(u)}{2\gamma}.
\end{equation*}
Take the supremum over $r$ and use \eqref{eq:entropy-var}. The remaining conclusions follow immediately by taking the largest admissible $\gamma$. Positivity and finiteness follow from \eqref{eq:average-scalar} and a first-eigenfunction test, respectively.
\end{proof}

\begin{lemma}\label{lem:subcritical-min}
For every $0<\beta<8\pi/\calC_\nu$, $J_{\beta,\nu}$ has a smooth minimizer. The associated conditional densities in \eqref{eq:mf-equation} minimize $F_{\beta,\nu}$. On compact parameter intervals strictly below $8\pi/\calC_\nu$, the minimizing potentials are precompact in every $C^k$ topology, and their conditional densities are uniformly bounded in every spatial $C^k$ norm and bounded away from zero uniformly in the intensity.
\end{lemma}
\begin{proof}
Choose $\beta<b<8\pi/\calC_\nu$. By \eqref{eq:RS-input}, $J_{b,\nu}\ge-C_b$. Hence
\begin{equation*}
 J_{\beta,\nu}(u)=J_{b,\nu}(u)
 +\frac12\left(\frac1\beta-\frac1b\right)D(u)
 \ge cD(u)-C_b.
\end{equation*}
A minimizing sequence is bounded in mean-zero $H^1$. Weak compactness, lower semicontinuity of $D$, and \cref{lem:weak-exp} yield a minimizer $u$.

The Euler--Lagrange equation is \eqref{eq:mf-equation}. Its right-hand side belongs to every finite $L^p$, since $\int e^{\xi u}\dx\ge1$ and its absolute value is at most $\beta M(e^{M|u|}+1)$. Elliptic regularity first yields $u\in W^{2,p}$ for all finite $p$, hence boundedness and classical regularity. Bootstrapping, using bounded intensity support, gives smoothness in $x$. The joint-functional identity \eqref{eq:square-completion} then gives the minimizing density family. No regularity in the intensity variable beyond measurability was required.

For compactness, fix $0<\beta_-\le\beta\le\beta_+<8\pi/\calC_\nu$ and choose $b$ with $\beta_+<b<8\pi/\calC_\nu$. Since a minimizer satisfies $J_{\beta,\nu}(u)\le J_{\beta,\nu}(0)=0$, the preceding coercive bound gives a uniform $H^1$ bound. Equation~\eqref{eq:exp-H1-ball} then gives uniform bounds on the right side of \eqref{eq:mf-equation} in every finite $L^p$. Elliptic estimates and bootstrapping yield bounds in every $C^k$. The formula for $r_\xi$ gives the same spatial bounds uniformly for $|\xi|\le M$, and $e^{-2M\|u\|_\infty}\le r_\xi\le e^{2M\|u\|_\infty}$ gives uniform positivity. Limits at converging parameters remain global minimizers by comparison with each fixed test potential and continuity of $L_\nu$.
\end{proof}

\begin{theorem}\label{thm:thresholds}
On the unit square torus,
\begin{equation}
 \bs=\frac{4\pi^2}{q_2},\qquad \bc=\frac{8\pi}{\calC_\nu},
\end{equation}
and
\begin{equation}\label{eq:threshold-order}
 \frac{8\pi}{q_2}\le\bh\le\min\{\bs,\bc\}.
\end{equation}
For every $\beta<\bc$, the free energy has a minimizer. For every $\beta<\bh$, that minimizer is uniquely homogeneous. If $\bh<\bc$, then
\begin{equation}\label{eq:phaseH}
 \bp=\bh,
\end{equation}
and all $\beta\in(\bh,\bc)$ have nonhomogeneous global minimizers and hence multiple translates. If $\bh=\bc$, there is no pre-collapse nonhomogeneous minimizing phase, so \eqref{eq:BP} gives $\bp=+\infty$.

For general $\nu$, boundedness or existence exactly at $\beta=\bc$ is not asserted. The subcritical formula for $\bc$ uses \cite[Theorem~4 and formula~(6)]{RS2014}; the supercritical direction is proved below.
\end{theorem}

There is no universal order between $\bs$ and $\bc$. Their comparison is explicit:
\begin{equation}\label{eq:ratio-threshold}
 \frac{\bc}{\bs}=\frac{2q_2}{\pi\calC_\nu}.
\end{equation}
Thus $\bc<\bs$, $\bc=\bs$, or $\bc>\bs$ according as $\calC_\nu$ is greater than, equal to, or less than $2q_2/\pi$.

For finitely many distinct nonzero species, $\nu=\sum_{j=1}^m p_j\delta_{a_j}$, formula \eqref{eq:Cnu} becomes
\begin{equation}
 \bc=8\pi\min_{\substack{\varnothing\ne I\subset\{1,\ldots,m\}\\ a_j\text{ have the same sign on }I}}
 \frac{\sum_{j\in I}p_j}{\left(\sum_{j\in I}p_ja_j\right)^2}.
\end{equation}
It is essential to allow subsets containing several species of the same sign.

\begin{proof}[Proof of the collapse formula in \cref{thm:thresholds}]
The subcritical direction is \eqref{eq:RS-input}, together with the density--potential duality. For the supercritical direction, choose a positive-mass same-sign set $K$ and put
\begin{equation*}
 m=\nu(K),\qquad Q_K=\int_K\xi\,\nu(d\xi).
\end{equation*}
Let $\rho\in C_c^\infty(B(0,1))$ be a nonnegative probability density and set $\rho_\delta(x)=\delta^{-2}\rho(x/\delta)$ in a small coordinate disk of the torus. Define $r_\xi=\rho_\delta$ on $K$ and $r_\xi=1$ off $K$. Then
\begin{align}
 H_\nu(r)&=2m\log(1/\delta)+O(1),\label{eq:bubble-H}\\
 w_r&=Q_K(\rho_\delta-1),\nonumber\\
 \calE_\nu(r)&=\frac{Q_K^2}{2\pi}\log(1/\delta)+O(1),\label{eq:bubble-E}
\end{align}
where the last equality follows by scaling the logarithmic kernel \eqref{eq:green-sing}; its bounded remainder contributes $O(1)$ and the logarithmic self-energy of the smooth bump is finite. Thus
\begin{equation}\label{eq:bubble-F}
 F_{\beta,\nu}(r)=\left(2m-\frac{\beta Q_K^2}{4\pi}\right)\log(1/\delta)+O(1).
\end{equation}
For $\beta>8\pi/\calC_\nu$, a set $K$ can be chosen with $Q_K^2/m>8\pi/\beta$, so \eqref{eq:bubble-F} tends to $-\infty$. This proves the threshold formula. The finite-species formula follows by taking $K$ to be a subset of the distinct species. Finally Cauchy--Schwarz gives $Q_K^2/m\le\int_K\xi^2\,\nu(d\xi)\le q_2$.
\end{proof}

\begin{proof}[Proof of the ordering and phase assertions of \cref{thm:thresholds}]
The formula for $\bs$ was proved in \cref{lem:hessian}. Averaging the scalar inequality gives $\bh\ge8\pi/q_2$. The small first-eigenfunction test gives $\bh\le\lambda_1/q_2$. Also $J_{\beta,\nu}\ge0$ for $\beta\le\bh$, so collapse cannot occur below $\bh$; equivalently \eqref{eq:bubble-H}--\eqref{eq:bubble-E} inserted in the entropy quotient give $\bh\le\bc$. This proves \eqref{eq:threshold-order}.

For $\beta<\bh$, \cref{lem:BH-equivalence} and \cref{thm:mf} show uniqueness. For $\beta>\bh$, there exists $u$ with $J_{\beta,\nu}(u)<0$. If $\beta<\bc$, \cref{lem:subcritical-min} supplies a minimizer, and it cannot be zero. A unique minimizer on the torus would be invariant under every translation and hence constant; the mean-zero normalization would force it to be zero. Thus its distinct translates are multiple minimizers. This proves \eqref{eq:phaseH} when $\bh<\bc$, and proves absence of a pre-collapse phase when $\bh=\bc$. It also proves that no later return to a homogeneous globally minimizing phase is possible: the same negative competitor remains negative as $\beta$ increases.

Formula \eqref{eq:ratio-threshold} is immediate from the explicit local and collapse thresholds. The equality criteria \eqref{eq:equality-stab}--\eqref{eq:equality-collapse} follow from \cref{lem:BH-equivalence} and the corresponding upper bounds for $\bh$.
\end{proof}

\begin{proposition}\label{prop:attainment}
If
\begin{equation}
 \bh<\min\{\bs,\bc\},
\end{equation}
then the quotient defining $\bh$ is attained at a nonzero function. At $\beta=\bh$, the homogeneous state coexists with a nonhomogeneous minimizer. Above $\bh$ and below both other thresholds, the homogeneous Hessian remains strictly positive, while the state is not globally minimizing.
In the potential formulation it is a strict local minimum in the mean-zero $H^1$ topology.

Conversely, if $\beta<\bc$, the free energy has a unique minimizer, and the homogeneous Hessian is strictly positive, then $\beta<\bh$. Thus, below collapse, the interior of the unique strictly stable phase is exactly the strict (H) regime.
\end{proposition}

The exact global criteria for equality are
\begin{align}
 \bh=\bs
 &\quad\Longleftrightarrow\quad
 L_\nu(u)\le\frac{q_2}{2\lambda_1}D(u)\quad\text{for every mean-zero }u,\label{eq:equality-stab}\\
 \bh=\bc
 &\quad\Longleftrightarrow\quad
 L_\nu(u)\le\frac{D(u)}{2\bc}\quad\text{for every mean-zero }u.\label{eq:equality-collapse}
\end{align}
Equality with $\bs$ alone does not prove that the transition is continuous. It only identifies the numerical boundary; finite-amplitude minimizers at that boundary require separate analysis.

\begin{proof}[Proof of \cref{prop:attainment}]
Assume $\bh<\min\{\bs,\bc\}$ and choose $\bh<b<\bc$. Let $u_n\ne0$ be a sequence with
\begin{equation*}
 r_n:=\frac{D(u_n)}{2L_\nu(u_n)}\longrightarrow\bh.
\end{equation*}
Since $J_{b,\nu}\ge-C_b$, we have $L_\nu(u_n)\le D(u_n)/(2b)+C_b$. Substitution of $D(u_n)=2r_nL_\nu(u_n)$ gives
\begin{equation*}
 D(u_n)(1-r_n/b)\le2r_nC_b.
\end{equation*}
Because $r_n<b$ eventually, the sequence is bounded in $H^1$. Extract $u_n\rightharpoonup u$. By \cref{lem:weak-exp}, $L_\nu(u_n)\to L_\nu(u)$.

If $u=0$, this convergence and $D(u_n)=2r_nL_\nu(u_n)$ force $D(u_n)\to0$. But \eqref{eq:small-H1} and Poincar\'e imply
\begin{equation*}
 L_\nu(u_n)\le\frac{q_2}{2\lambda_1}D(u_n)+CD(u_n)^{3/2},
\end{equation*}
so $\liminf r_n\ge\lambda_1/q_2=\bs$, a contradiction. Thus $u\ne0$. Weak lower semicontinuity gives
\begin{equation*}
 \frac{D(u)}{2L_\nu(u)}\le\liminf r_n=\bh.
\end{equation*}
By definition of $\bh$, equality holds. In particular $J_{\bh,\nu}(u)=0=J_{\bh,\nu}(0)$, giving coexistence. The corresponding density is nonhomogeneous: otherwise the minimizing-pair equation $u=\bh Gw_r$ would force $u=0$.

For the converse, uniqueness below collapse forces the minimizer to be homogeneous by translation invariance and therefore $\beta\le\bh$. Strict homogeneous stability means $\beta<\bs$. If $\beta=\bh$, the assumptions give $\bh<\min\{\bs,\bc\}$, and the just-proved attainment would contradict uniqueness. Hence $\beta<\bh$.
For the asserted local minimum, \eqref{eq:small-H1} and Poincar\'e give
\begin{equation*}
 J_{\beta,\nu}(u)\ge
 \frac12\left(\frac1\beta-\frac{q_2}{\lambda_1}\right)D(u)
 -C D(u)^{3/2}.
\end{equation*}
When $\beta<\bs$, this is positive for every sufficiently small nonzero
mean-zero $H^1$ potential. No claim of local minimality in an unspecified
topology on density measures is needed.
\end{proof}

\subsection{Dependence on strengths and a fourth-order transition criterion}

\begin{proposition}\label{prop:continuity}
If $\nu_n,\nu$ are supported in $[-M,M]$, $\nu_n\Rightarrow\nu$, and $q_2(\nu)>0$, then
\begin{equation}
 \bh(\nu_n)\longrightarrow\bh(\nu).
\end{equation}
More precisely, with $S(\nu)=1/(2\bh(\nu))$,
\begin{equation}
 |S(\nu_n)-S(\nu)|\le\frac{M}{4\pi}W_1(\nu_n,\nu).
\end{equation}
Consequently, for every $\beta<\bh(\nu)$, a common $\gamma>\beta$ in (H) holds for all sufficiently large empirical laws $\nu_N$. Hence \cref{thm:partition-control,thm:chaos,thm:clt} apply throughout $0<\beta<\bh(\nu)$ under \eqref{eq:marks}.
\end{proposition}

\begin{proof}[Proof of \cref{prop:continuity}]
For nonzero mean-zero $u$, define
\begin{equation*}
 f_u(\xi)=\frac{\log\int e^{\xi u}\dx}{D(u)}.
\end{equation*}
It is convex, nonnegative, vanishes at zero, and satisfies $f_u(\xi)\le\xi^2/(16\pi)$ for every real $\xi$. For $|\xi|\le M$, convexity and the values at $\pm2M$ bound every subgradient between $-M/(4\pi)$ and $M/(4\pi)$. For example the right derivative is at most
\begin{equation*}
 \frac{f_u(2M)-f_u(\xi)}{2M-\xi}
 \le\frac{(2M)^2}{16\pi M}=\frac{M}{4\pi},
\end{equation*}
and the left bound follows symmetrically. The entire family $(f_u)$ is therefore uniformly Lipschitz on $[-M,M]$.

Now $S(\nu)=\sup_{u\ne0}\int f_u\,d\nu$. The Kantorovich--Rubinstein bound yields
\begin{equation*}
 |S(\nu_n)-S(\nu)|\le\sup_{u\ne0}\left|\int f_u\,d(\nu_n-\nu)\right|
 \le\frac{M}{4\pi}W_1(\nu_n,\nu).
\end{equation*}
Weak convergence on a common compact interval implies $W_1\to0$. The first-eigenfunction expansion gives $S(\nu)\ge q_2/(2\lambda_1)>0$, so inversion proves continuity of $\bh$. For $\beta<\gamma<\bh(\nu)$, eventually $\gamma<\bh(\nu_N)$, which is exactly the uniform finite-$N$ inequality (H).
\end{proof}

\begin{lemma}\label{lem:additive-transfer}
Under \eqref{eq:marks}, every $\beta<\bc(\nu)$ satisfies (B) for some $\gamma>\beta$.
\end{lemma}
\begin{proof}
Choose $\beta<\gamma<\gamma'<\bc$. By \eqref{eq:RS-input},
\begin{equation*}
 L_\nu(u)\le D(u)/(2\gamma')+A_{\gamma'}.
\end{equation*}
The argument proving \cref{prop:continuity} actually gives the stronger square-torus estimate
\begin{equation}
 |L_{\nu_N}(u)-L_\nu(u)|
 \le\frac{M}{4\pi}W_1(\nu_N,\nu)D(u).
\end{equation}
For $u=0$ this is immediate; otherwise divide by $D(u)$ and use the uniform Lipschitz bound in the intensity variable. Eventually the coefficient on the right is smaller than $1/(2\gamma)-1/(2\gamma')$. This yields (B), with the same finite additive constant. This proves the first implication in \eqref{eq:chain}. Proposition~\ref{prop:additive-partition} proves the second implication and \eqref{eq:exponential-Z}.
\end{proof}

\begin{proposition}\label{prop:quartic}
For a bounded law $\nu$, if
\begin{equation}\label{eq:quartic-condition}
 \frac{q_3^2}{q_2q_4}>\frac3{13},
\end{equation}
then $\bh<\bs$. If also $\bs<\bc$, then
\begin{equation}\label{eq:quartic-chain}
 \bp=\bh<\bs<\bc.
\end{equation}
The condition is sufficient, not necessary.
\end{proposition}

The test underlying this proposition is explicit. Put $\beta_0=4\pi^2/q_2$ and
\begin{align}
 f(x,y)&=\cos(2\pi x)+\cos(2\pi y),\label{eq:test-f}\\
 g(x,y)&=\frac{q_3}{12q_2}\bigl(\cos(4\pi x)+\cos(4\pi y)\bigr)
 +\frac{q_3}{q_2}\cos(2\pi x)\cos(2\pi y).
\end{align}
Then
\begin{equation}\label{eq:quartic-expansion}
 J_{\beta_0,\nu}(tf+t^2g)
 =\frac1{96}\left(3q_4-\frac{13q_3^2}{q_2}\right)t^4+O(t^6).
\end{equation}
The full computation, including the optimization over second harmonics, is in the calculation below.

\begin{proof}[Proof of \cref{prop:quartic}]
For a small bounded mean-zero $u$, the cumulant expansion is
\begin{equation}
 L_\nu(u)=\frac{q_2}{2}\int u^2\dx+\frac{q_3}{6}\int u^3\dx
 +\frac{q_4}{24}\left[\int u^4\dx-3\left(\int u^2\dx\right)^2\right]
 +O(\norm{u}_\infty^5).
\end{equation}
This expansion is uniform in $\xi$ because the intensity support is bounded. Let $f$ be \eqref{eq:test-f}, and first take arbitrary real coefficients $A,B$ in
\begin{equation*}
 g=A(\cos(4\pi x)+\cos(4\pi y))+B\cos(2\pi x)\cos(2\pi y).
\end{equation*}
Orthogonality of the trigonometric modes gives
\begin{align}
 \int f^2\dx=1,\quad \int f^3\dx=0,\quad \int f^4\dx=\frac94,
 \quad \int fg\dx=0,\\
 \int f^2g\dx=\frac{A+B}{2},\qquad
 \norm{g}_2^2=A^2+\frac{B^2}{4},\qquad
 \frac{D(g)}{\lambda_1}=4A^2+\frac{B^2}{2}.
\end{align}
For $u_t=tf+t^2g$ and $\beta_0=\lambda_1/q_2$, the $t^2$ term cancels and the $t^3$ term vanishes. The $t^4$ coefficient in $J_{\beta_0,\nu}(u_t)$ is
\begin{equation}
 \frac{q_2}{2}\left(3A^2+\frac{B^2}{4}\right)
 -\frac{q_3}{4}(A+B)+\frac{q_4}{32}.
\end{equation}
This is minimized at $A=q_3/(12q_2)$ and $B=q_3/q_2$, giving the coefficient in \eqref{eq:quartic-expansion}.

The map $t\mapsto J_{\beta_0,\nu}(u_t)$ is analytic near zero. Translation by $(1/2,1/2)$ sends $f$ to $-f$ and leaves $g$ unchanged; hence it sends $u_t$ to $u_{-t}$. Translation invariance makes the function of $t$ even. Thus the error after the quartic term is $O(t^6)$, without any symmetry assumption on $\nu$.

Under \eqref{eq:quartic-condition}, the coefficient is negative. Fix a sufficiently small nonzero $t$ with $J_{\beta_0,\nu}(u_t)<0$. By continuity in $\beta$, the same strict inequality holds for some $\beta<\beta_0$. Therefore $\bh<\bs$. If $\bs<\bc$, \cref{thm:thresholds} identifies the genuine phase threshold and proves \eqref{eq:quartic-chain}.
\end{proof}

\subsection{Examples, rescaling, and symmetric strength laws}

\begin{example}
\emph{Identical positive intensities.}
For $\nu=\delta_a$, $a>0$,
\begin{equation}\label{eq:single}
 \bh=\bc=\frac{8\pi}{a^2}<\frac{4\pi^2}{a^2}=\bs.
\end{equation}
The homogeneous minimizer is unique even at $\beta=8\pi/a^2$, by \cite[Theorem~1.1]{LL2007}. Above that value the functional is unbounded below. Thus there is no intervening phase of multiple global minimizers. With definition \eqref{eq:BP}, $\bp=+\infty$; if one instead calls the endpoint of uniqueness the phase boundary, its value is $8\pi/a^2$.

For one positive species $\delta_a$ on a unit-area rectangular torus with first eigenvalue $\lambda_1$, the Lin--Lucia theorem gives
\begin{equation}\label{eq:rectangle}
 \bh=\frac{\min\{8\pi,\lambda_1\}}{a^2},\qquad
 \bs=\frac{\lambda_1}{a^2},\qquad \bc=\frac{8\pi}{a^2}.
\end{equation}
Thus sufficiently elongated rectangles have $\bh=\bp=\bs<\bc$. When $\lambda_1=8\pi$, the three numerical boundaries $\bh,\bs,\bc$ coincide, but there is still no pre-collapse interval of multiple minimizers. The numerical results in the preceding subsections refer to the square torus unless stated otherwise.

\noindent\emph{Verification.}
For $\nu=\delta_a$, put $v=au$. Then
\begin{equation*}
 J_{\beta,\delta_a}(u)=\frac{D(v)}{2\beta a^2}-\log\int e^v\dx.
\end{equation*}
By \eqref{eq:LL-input}, zero is the unique minimizer for $\beta a^2\le\min\{8\pi,\lambda_1\}$. The local upper bound and collapse upper bound give the opposite inequality for $\bh$, proving \eqref{eq:rectangle}. The collapse constant is $a^2$, since the only nonempty active species set contains intensity $a$. On the square, $\lambda_1=4\pi^2>8\pi$, which gives \eqref{eq:single}. Equality in \eqref{eq:LL-input} gives uniqueness at the critical scalar endpoint, and \eqref{eq:bubble-F} gives unboundedness above it.

\end{example}

\begin{example}
\emph{Unequal positive intensities.}
For
\begin{equation}\label{eq:positive-example}
 \nu=\frac1{101}\delta_{10}+\frac{100}{101}\delta_1,
\end{equation}
we have
\begin{equation}
 q_2=\frac{200}{101},\quad q_3=\frac{1100}{101},\quad q_4=100,
 \quad \frac{q_3^2}{q_2q_4}=\frac{121}{202}>\frac3{13}.
\end{equation}
Here $\calC_\nu=(110/101)^2$, and
\begin{equation}\label{eq:positive-chain}
 \bp=\bh<\bs=\frac{101\pi^2}{50}
 <\frac{20402\pi}{3025}=\bc.
\end{equation}
Therefore the identical-strength one-sign picture does not extend to arbitrary positive intensity distributions.

\noindent\emph{Verification.}
For \eqref{eq:positive-example}, direct arithmetic gives
\begin{equation*}
 q_2=\frac{100+100}{101},\quad
 q_3=\frac{1000+100}{101},\quad
 q_4=\frac{10000+100}{101}=100.
\end{equation*}
The two singleton values of $Q_K^2/\nu(K)$ are both $100/101$, whereas the full two-species value is $(110/101)^2$. The latter is larger, giving $\calC_\nu=12100/10201$. The moment ratio is $121/202>3/13$, so $\bh<\bs$. Finally
\begin{equation*}
 \frac{\bc}{\bs}=\frac{404}{121\pi}>1.
\end{equation*}
This verifies every inequality in \eqref{eq:positive-chain}; it does not evaluate $\bh$ itself.

\end{example}

\begin{example}
\emph{An asymmetric non-neutral signed example.}
For
\begin{equation}\label{eq:asym-example}
 \nu=\frac1{17}\delta_4+\frac{16}{17}\delta_{-1},
\end{equation}
we have $q_1=-12/17$, $q_2=32/17$, $q_3=48/17$, and $q_4=16$. The fourth-order coefficient in \eqref{eq:quartic-expansion} is $-5/68$, and
\begin{equation}\label{eq:asym-chain}
 \bp=\bh<\bs=\frac{17\pi^2}{8}<\frac{17\pi}{2}=\bc.
\end{equation}
These examples establish strict separation, but do not compute the exact numerical value of $\bh$ for the displayed mixtures.

\noindent\emph{Verification.}
For \eqref{eq:asym-example}, the two same-sign subsets are singletons, both giving $\calC_\nu=16/17$. The moments are
\begin{equation*}
 q_2=\frac{32}{17},\quad q_3=\frac{48}{17},\quad q_4=16,
\end{equation*}
and the quartic coefficient is
\begin{equation*}
 \frac1{96}\left(48-13\frac{(48/17)^2}{32/17}\right)=-\frac5{68}.
\end{equation*}
Thus $\bh<\bs$. The comparison $17\pi^2/8<17\pi/2$ is equivalent to $\pi<4$. This proves \eqref{eq:asym-chain}.

\end{example}

\begin{example}
\emph{Neutral two-species laws.}
Neutrality means $q_1=0$. It neither implies symmetry of $\nu$ nor forces $q_3=0$.

For
\begin{equation}\label{eq:neutral-law}
 \nu=\frac{b}{a+b}\delta_a+\frac{a}{a+b}\delta_{-b},\qquad a,b>0,
\end{equation}
we have
\begin{equation}\label{eq:neutral-moments}
 q_2=ab,\quad q_3=ab(a-b),\quad q_4=ab(a^2-ab+b^2),
\end{equation}
and
\begin{equation}\label{eq:neutral-thresholds}
 \bs=\frac{4\pi^2}{ab},\qquad
 \bc=\frac{8\pi(a+b)}{ab\max\{a,b\}}.
\end{equation}
Let $r=\max\{a,b\}/\min\{a,b\}\ge1$ and $r_0=2/(\pi-2)$. Then
\begin{equation}\label{eq:neutral-ratio}
 \frac{\bc}{\bs}=\frac2\pi\left(1+\frac1r\right),
 \qquad
 \begin{cases}
 \bs<\bc,&1\le r<r_0,\\
 \bs=\bc,&r=r_0,\\
 \bc<\bs,&r>r_0.
 \end{cases}
\end{equation}
Both orders occur even under neutrality. Same-sign subpopulations can concentrate while the opposite sign remains diffuse.

The fourth-order condition is equivalent to
\begin{equation}\label{eq:r1}
 r>r_1:=\frac{23+\sqrt{129}}{20}.
\end{equation}
In particular, throughout $r_1<r<r_0$ there is a genuine transition with $\bp=\bh<\bs<\bc$.

\end{example}

\begin{example}
\emph{A concrete neutral strict-separation example.}
For
\begin{equation}
 \nu=\frac4{11}\delta_7+\frac7{11}\delta_{-4},
\end{equation}
we have $q_2=28$, $q_3=84$, $q_4=1036$, and $q_3^2/(q_2q_4)=9/37>3/13$. The quartic coefficient is $-7/4$, so
\begin{equation}\label{eq:neutral-chain}
 \bp=\bh<\bs=\frac{\pi^2}{7}<\frac{22\pi}{49}=\bc.
\end{equation}
This disproves equality of phase and stability thresholds for general neutral laws.

\noindent\emph{Verification.}
Neutrality gives the proportions in \eqref{eq:neutral-law}. Direct calculation yields \eqref{eq:neutral-moments}. The two possible concentration constants are
\begin{equation*}
 \frac{a^2b}{a+b},\qquad \frac{ab^2}{a+b},
\end{equation*}
so $\calC_\nu=ab\max\{a,b\}/(a+b)$, proving \eqref{eq:neutral-thresholds} and \eqref{eq:neutral-ratio}.

The quartic ratio simplifies to
\begin{equation*}
 \frac{q_3^2}{q_2q_4}=\frac{(a-b)^2}{a^2-ab+b^2}
 =\frac{(r-1)^2}{r^2-r+1}.
\end{equation*}
The condition that this exceed $3/13$ is $10r^2-23r+10>0$. For $r\ge1$ it is equivalent to \eqref{eq:r1}. Since $r_1<r_0$, this gives the asserted interval of strict separation.

For $a=7,b=4$, the neutral proportions are $4/11,7/11$, and
\begin{equation*}
 q_2=28,\quad q_3=84,\quad q_4=1036,
 \quad\frac{q_3^2}{q_2q_4}=\frac9{37}>\frac3{13}.
\end{equation*}
The quartic coefficient is
\begin{equation*}
 \frac1{96}\left(3\cdot1036-13\frac{84^2}{28}\right)=-\frac74.
\end{equation*}
Moreover, $\calC_\nu=196/11$, giving $\bc=22\pi/49$, while $\bs=\pi^2/7$. Their strict order is equivalent to the classical inequality $\pi<22/7$. This proves \eqref{eq:neutral-chain}.

\end{example}

\noindent\emph{Rescaling intensities.}
If $\nu^{(a)}$ is the law of $a\xi$ with $a\ne0$, then
$L_{\nu^{(a)}}(u)=L_\nu(au)$ and $D(au)=a^2D(u)$. Consequently $\bh,\bs,\bc$, and any genuine finite $\bp$ are all divided by $a^2$. Thus normalizing $q_2$ to one preserves every strict ordering and every equality of the thresholds.

\noindent\emph{Symmetric intensity laws.}
The balanced sharp inequality proved in Theorem~\ref{pde:thm:main} has a consequence for every symmetric strength distribution, not only for two unit species.
\begin{corollary}
Let $\nu$ be symmetric about zero, boundedly supported, and satisfy $q_2>0$. Then
\begin{equation}\label{eq:symmetric-threshold}
 L_\nu(u)\le\frac{q_2}{8\pi^2}D(u),\qquad
 \bh=\bp=\bs=\frac{4\pi^2}{q_2}<\frac{16\pi}{q_2}\le\bc.
\end{equation}
Equality in the potential inequality holds only for constant $u$. The homogeneous state is the unique global minimizer for $0<\beta\le4\pi^2/q_2$, and nonhomogeneous global minimizers exist for every $4\pi^2/q_2<\beta<\bc$.
\end{corollary}
\begin{proof}
Symmetry and Theorem~\ref{pde:thm:main}, applied to $\xi u$, give
\begin{equation*}
 L_\nu(u)=\frac12\int\left[\log\int e^{\xi u}\dx+\log\int e^{-\xi u}\dx\right]\nu(d\xi)
 \le\frac12\int\frac{\xi^2}{4\pi^2}D(u)\,\nu(d\xi).
\end{equation*}
If $u$ is nonconstant, the integrand inequality is strict for every $\xi\ne0$, a set of positive $\nu$ mass because $q_2>0$. A first-eigenfunction test gives the opposite bound $\bh\le4\pi^2/q_2$, proving equality with $\bs$ and uniqueness at that parameter. For any same-sign set $K$, Cauchy--Schwarz and symmetry give
\begin{equation*}
 \frac{\left(\int_K\xi\,\nu(d\xi)\right)^2}{\nu(K)}
 \le\int_K\xi^2\,\nu(d\xi)\le\frac{q_2}{2}.
\end{equation*}
Consequently $\calC_\nu\le q_2/2$ and $\bc\ge16\pi/q_2>4\pi^2/q_2$. The phase assertions follow from Theorem~\ref{thm:thresholds}.
\end{proof}
For the balanced unit law, \eqref{eq:symmetric-threshold} specializes to
\begin{equation}
 \bh=\bp=\bs=4\pi^2<16\pi=\bc.
\end{equation}
The fourth-order coefficient in \eqref{eq:quartic-expansion} is $1/32>0$. The global conclusion here comes from the sharp inequality; a positive local quartic coefficient by itself would not exclude a finite-amplitude competitor.

\section{The balanced neutral equation and its minimizers}\label{part:analytic}

\subsection{Variational formulation and symmetry of minimizers}
Take $\nu=\tfrac12(\delta_1+\delta_{-1})$. The conditional densities
are denoted by $\rho_+,\rho_-$. The general functionals become
\begin{equation}\label{pde:density-action}
 \A_\beta(\rho_+,\rho_-)
 =\frac12[\Ent(\rho_+)+\Ent(\rho_-)]
 -\frac\beta8 Q(\rho_+-\rho_-),
 \qquad Q(f)=\langle f,G*f\rangle,
\end{equation}
where $\Ent(\rho)=\int\rho\log\rho$ and $\int\rho_\pm=1$.
Set $C(\rho,\eta)=\langle\rho,G*\eta\rangle$,
$\mathcal S=\tfrac12[\Ent(\rho_+)+\Ent(\rho_-)]$,
$\mathcal E_\pm=\tfrac18Q(\rho_+-\rho_-)$,
$p(\beta)=-\inf\A_\beta$, and
$\M_\beta=\operatorname*{argmin}\A_\beta$.
For potentials write $\E(u)=D(u)=\int|\nabla u|^2$,
$A_\pm(u)=\int e^{\pm u}$, and
$\Sfun(u)=\log A_+(u)+\log A_-(u)$.
Thus the potential action is \eqref{intro:action}, invariant under
adding constants; $\Uset_\beta$ denotes its mean-zero minimizing set.

The following records the specialization of the common variational
theory, rather than repeating its proof.
\begin{corollary}\label{pde:lem:existence}\label{pde:duality}
For $0<\beta<16\pi$, the density and potential infima agree and are
attained. Their minimizers correspond by
\begin{equation}\label{pde:correspondence}
 \rho_\pm=\frac{e^{\pm u}}{A_\pm(u)},\qquad
 u=\frac\beta2G*(\rho_+-\rho_-),
\end{equation}
and the smooth potential solves
\begin{equation}\label{pde:eq:EL}
 -\Delta u=\frac\beta2\left(\frac{e^u}{A_+(u)}
 -\frac{e^{-u}}{A_-(u)}\right).
\end{equation}
On compact subintervals of $(0,16\pi)$ the minimizing potentials and
densities are precompact in every $C^k$ topology, and the densities
are uniformly bounded away from zero.
\end{corollary}
\begin{proof}
The concentration constant is $\calC_\nu=1/2$, so $\bc=16\pi$.
Apply the general duality and subcritical compactness results to
this law. The factors $1/2$ in the strength marginal give exactly
\eqref{pde:density-action} and \eqref{pde:correspondence}.
\end{proof}

For later endpoint estimates it is useful to retain an explicit
balanced coercivity bound. The scalar inequality, after subtracting
the mean, implies the ordinary Moser--Trudinger estimate (also recorded in \cite[Eq.~(2.1)]{AJY})
\begin{equation}
 \log\int e^w\le\int w+\frac1{16\pi}\E(w)+C.
\end{equation}
Apply it to $u_+=\max(u,0)$ and $u_-=\max(-u,0)$.
The positive and negative gradient energies add, so
$\Sfun(u)\le\E(u)/(16\pi)+\int|u|+2C$.
For mean-zero $u$, Poincar\'e gives
$\int|u|\le\sqrt{\E(u)}/(2\pi)$ and therefore
\begin{equation}
 \F_\beta(u)\ge
 \left(\frac1{2\beta}-\frac1{32\pi}\right)\E(u)
 -\frac1{4\pi}\sqrt{\E(u)}-C.
\end{equation}
The entropy--energy estimate from the general duality also gives
$\Ent(\rho)\ge4\pi Q(\rho)$ and hence, since
$C(\rho_+,\rho_-)\ge\min G$,
\begin{equation}
 \A_\beta(\rho_+,\rho_-)
 \ge\frac12\left(1-\frac\beta{16\pi}\right)
 [\Ent(\rho_+)+\Ent(\rho_-)]-C_\beta.
\end{equation}
The action is extended by $+\infty$ outside the finite-entropy domain.

\begin{lemma}\label{pde:lem:circle}
For a nonconstant real $v\in H^1(\T)$,
\begin{equation*}
\log\int_\T e^v+\log\int_\T e^{-v}
<\frac1{4\pi^2}\int_\T|v'|^2.
\end{equation*}
In particular a nonconstant function of $x$ alone, or of $y$ alone,
cannot minimize $\F_{4\pi^2}$.
\end{lemma}
\begin{proof}
Subtract the mean and write
$v=\sum_{n\ne0}\widehat v(n)e^{2\pi inx}$.
The classical Lebedev--Milin inequality, in the form recalled in
\cite[Eq.~(2.1)]{CG}, gives
\begin{equation*}
\log\int e^{\pm v}\le\sum_{n\ge1}n|\widehat v(n)|^2
\le\sum_{n\ge1}n^2|\widehat v(n)|^2
=\frac1{8\pi^2}\int|v'|^2.
\end{equation*}
If any frequency $n\ge2$ is present, the second inequality is strict.
Otherwise $v=r\cos(2\pi x-\theta)$. For $r\ne0$,
\begin{equation*}
\int e^v=I_0(r)=\sum_{j=0}^\infty\frac{(r^2/4)^j}{(j!)^2}
<\exp(r^2/4).
\end{equation*}
This proves strictness also in the remaining case. Since $\F_{4\pi^2}(0)=0$,
a nonconstant stripe, whose action is positive, is not a global minimizer.
\end{proof}

\begin{lemma}\label{pde:lem:polarization}
Let $u$ be a global minimizer of $\F_\beta$ which depends on both
coordinates. After translation,
\begin{align}
 u(-x,y)&=u(x,y),&u(x,-y)&=u(x,y),\label{pde:eq:even}\\
 u_x(x,y)&<0\quad(0<x<\tfrac12,
 \ y\in\T),\\
 u_y(x,y)&<0\quad(0<y<\tfrac12,
 \ x\in\T).\label{pde:eq:mono-y}
\end{align}
The maximum at $(0,0)$ is nondegenerate. Each coordinate has fundamental
period exactly one.
\end{lemma}
\begin{proof}
For $R_a(x,y)=(2a-x,y)$ and $H_a=(a,a+1/2)\times\T$, form the
polarization $P_a u$: the maximum of $u,u\circ R_a$ on $H_a$ and their
minimum on the other half-torus. Pairing reflected points preserves
$\int\Phi(u)$ for every continuous $\Phi$. The weak-gradient formulas
for maximum and minimum also give
\begin{equation*}
\int|\nabla P_a u|^2=\int|\nabla u|^2.
\end{equation*}
Thus $P_a u$ is a global minimizer, is smooth, and solves the same local
semilinear equation as $u$:
\begin{equation*}
-\Delta w=f(w),\qquad
f(s)=\frac\beta2\left(\frac{e^s}{A_+(u)}-
\frac{e^{-s}}{A_-(u)}\right),\qquad f'(s)>0.
\end{equation*}
On $H_a$, $z=P_a u-u\ge0$ satisfies $-\Delta z=c(x,y)z$ with bounded
positive $c$. The strong minimum principle implies either $z=0$ or
$z>0$ throughout $H_a$. Applying it also to $u-u\circ R_a$ in the
ordered case yields the trichotomy
\begin{equation}\label{pde:eq:reflection-order}
u-u\circ R_a>0\text{ on }H_a,\quad
u-u\circ R_a<0\text{ on }H_a,\quad\text{or}\quad
u=u\circ R_a.
\end{equation}
In a strict case, the Hopf lemma at $x=a$ gives
$u_x(a,y)\ne0$ for every $y$. Therefore any zero $u_x(a,y_0)=0$
forces reflection symmetry about $x=a$.

For completeness, this order property implies one common maximum axis
and no smaller coordinate period. The subgroup of $x$-translations
preserving $u$ is closed. Since $u$ depends on $x$, it is a finite
subgroup, with a least positive period $1/n$. If $n\ge2$, each reflection
difference $u-u\circ R_a$ has period $1/n\le1/2$ and integral zero over
one such period on every horizontal fiber. It cannot have a strict
single sign throughout $H_a$. By \eqref{pde:eq:reflection-order} every
reflection would then preserve $u$, forcing independence of $x$, a
contradiction. Hence $n=1$.

Choose a maximum of a nonconstant horizontal fiber, at $x=a$. It gives
a reflection axis for the whole function. Two reflection axes $a,b$
produce the translation period $2(a-b)$; consequently the only axes
are $a$ and $a+1/2$ modulo one. At every other $x$, $u_x(x,y)$ is nowhere
zero, by the Hopf conclusion above. Its sign is constant on the connected
half-cylinder and is negative on $(a,a+1/2)$, since $a$ was a maximum.
Translate $a$ to zero. Repeating in $y$ proves
\eqref{pde:eq:even}--\eqref{pde:eq:mono-y}.

The function $-u_x>0$ on $(0,1/2)\times\T$ vanishes on its boundary and
solves $(-\Delta-f'(u))(-u_x)=0$. Hopf gives
$u_{xx}(0,y)<0$ and $u_{xx}(1/2,y)>0$. Likewise
$u_{yy}(x,0)<0$ and $u_{yy}(x,1/2)>0$.
At $(0,0)$, parity gives $u_{xy}=0$, proving nondegeneracy of the maximum.
\end{proof}

\subsection{Elliptic classification of minimizing profiles}

\begin{proposition}\label{pde:prop:classification}
Let $U\in C^\infty(\T^2)$ solve
\begin{equation}\label{pde:eq:sinh}
-\Delta U=\kappa\sinh U,\qquad \kappa>0,
\end{equation}
and satisfy
\begin{gather*}
 U(-x,y)=U(x,y),\qquad U(x,-y)=U(x,y),\\
 U_x(x,y)<0\quad(0<x<\tfrac12,
 \ y\in\T),\quad U_y(x,y)<0\quad(0<y<\tfrac12,
 \ x\in\T).
\end{gather*}
Then there exists $0<m<1/2$ such that
\begin{equation}\label{pde:eq:kappa}
    \kappa=16\EllK(m)^2(1-2m),\quad
    \EllK(m)=\int_0^{\pi/2}(1-m\sin^2\theta)^{-1/2}\,d\theta.
\end{equation}
and
\begin{equation}
    U(x,y)=4\tanh^{-1}\left[
\sqrt{\frac{m}{1-m}}\,
\cn(2\EllK(m)(x+y)\mid m)\,
\cn(2\EllK(m)(x-y)\mid m)
\right].\label{pde:eq:elliptic-U}
\end{equation}
\end{proposition}

The proof is divided into the following four steps.

\noindent\emph{Step 1: the third-order Jacobi field.}
Set $\partial_z=(\partial_x-i\partial_y)/2$,
$\partial_{\bar z}=(\partial_x+i\partial_y)/2$, and
$L=-\Delta-\kappa\cosh U$. Direct differentiation gives
\begin{equation*}
\Phi=U_{zzz}-\tfrac12U_z^3,\qquad L\Phi=0.
\end{equation*}
Indeed, $U_{z\bar z}=-\kappa\sinh U/4$ and
\begin{equation*}
\partial_{\bar z}\Phi
=-\frac\kappa4\cosh U\,U_{zz}
+\frac\kappa8\sinh U\,U_z^2,
\qquad
\partial_z\partial_{\bar z}\Phi
=-\frac\kappa4\cosh U\,\Phi.
\end{equation*}

The real part of $\Phi$ is odd in $x$ and even in $y$. On the
$x$ half-cylinder, $-U_x$ is a strictly positive Dirichlet eigenfunction
of $L$ at eigenvalue zero. The principal Dirichlet eigenvalue is
therefore zero and is simple. Since $\Re\Phi$ is a Dirichlet null
vector, it is a constant multiple of $U_x$. Similarly $\Im\Phi$ is a
constant multiple of $U_y$. Equivalently, there are real constants
$a,b$ such that
\begin{equation}\label{pde:eq:Jacobi-reduction}
U_{zzz}-\tfrac12U_z^3=aU_z+bU_{\bar z}.
\end{equation}
Differentiating in $\bar z$ and setting $c=4b/\kappa$ gives
$\cosh U\,U_{zz}+cU_{\bar z\bar z} =\sinh U\left(a+\tfrac12U_z^2\right).$
Its imaginary part is
\begin{equation}\label{pde:eq:mixed-c}
(\cosh U-c)U_{xy}=\tfrac12\sinh U\,U_xU_y.
\end{equation}

\noindent\emph{Step 2: determination of the separation coefficient.}
We show that necessarily $c=-1$. Work in
$Q=(0,1/2)^2$, where $U_xU_y\ne0$.
On a patch with $U\ne0$ and $\cosh U\ne c$, put
\begin{equation*}
f(U)=\frac{\sinh U}{2(\cosh U-c)},\qquad
q(U)=-\kappa\sinh U.
\end{equation*}
Then $U_{xy}=f(U)U_xU_y$ and $\Delta U=q(U)$.
The compatibility identity
$\Delta(U_{xy})=(\Delta U)_{xy}$ gives
\begin{equation}\label{pde:eq:compatibility}
(f''+2ff')|\nabla U|^2+3qf'+2qf^2+q'f-q''=0.
\end{equation}
For clarity, $\Delta(f(U)U_xU_y)$ divided by $U_xU_y$ is
$(f''+2ff')|\nabla U|^2+3qf'+2q'f+2qf^2,$
while the other side divided by $U_xU_y$ is $q''+q'f$.
The coefficients in \eqref{pde:eq:compatibility} simplify to
\begin{equation*}
f''+2ff'=\frac{(c^2-1)\sinh U}{2(\cosh U-c)^3},
\qquad
3qf'+2qf^2+q'f-q''
=\frac{\kappa(c^2-1)\sinh U}{(\cosh U-c)^2}.
\end{equation*}
If $c^2\ne1$, this yields
\begin{equation}\label{pde:eq:eikonal}
|\nabla U|^2=2\kappa(c-\cosh U).
\end{equation}
The excluded level sets have empty interior because $U_x,U_y$ are
strictly negative in $Q$. Thus \eqref{pde:eq:eikonal} extends throughout $Q$
and to its closure. Bochner's identity, compared with the Laplacian
of \eqref{pde:eq:eikonal}, gives
\begin{equation*}
|D^2U|^2=\kappa^2\sinh^2U=(\Delta U)^2,
\quad\text{hence}\quad \det D^2U=0.
\end{equation*}
Continuity contradicts the negative-definite Hessian at $(0,0)$,
which follows by Hopf exactly as in Lemma~\ref{pde:lem:polarization}.
Therefore $c=\pm1$.

Integrating \eqref{pde:eq:sinh} shows $\int\sinh U=0$. The strict
monotonicity implies that the maximum is positive, the minimum is
negative, and the diagonal through $Q$ crosses the level $U=0$ at an
interior point. If $c=1$, differentiating \eqref{pde:eq:mixed-c} in $x$
at that point gives $0=\tfrac12 U_x^2U_y$, a contradiction. Consequently
\begin{equation}\label{pde:eq:c-minus}
c=-1,\qquad b=-\kappa/4,\qquad
U_{xy}=\tfrac12\tanh(U/2)U_xU_y.
\end{equation}

\noindent\emph{Step 3: separated variables and quartic oscillators.}
Define
\begin{equation*}
v=\arctan(\sinh(U/2))\in(-\pi/2,\pi/2).
\end{equation*}
Since $dv/dU=\tfrac12\sech(U/2)$,
\eqref{pde:eq:c-minus} says $v_{xy}=0$. Thus, globally on the torus,
\begin{equation*}
v=f(x)+g(y).
\end{equation*}
The inverse is $U=2\artanh(\sin v)$, with $dU/dv=2\sec v$.
Put $p=f'$, $q=g'$. The equation for $v$ is
\begin{equation}\label{pde:eq:v-pde}
p'+q'+\tan v\,(p^2+q^2+\kappa)=0.
\end{equation}
The functions $p,q$ vanish exactly at $0,1/2$ modulo one and are
strictly negative between these points. In particular each has
fundamental period one, and $p'(0),q'(0)<0$.

To extract their ordinary differential equations without any
independence assumption on $p^2$ and $q^2$, retain the full identity
\eqref{pde:eq:Jacobi-reduction}. Substitute $U=2\artanh(\sin v)$ into its
real and imaginary parts. On $Q$ this gives
\begin{align}
\frac{p''}{p}+3\tan v(p'-q')-p^2+3q^2&=4a-\kappa,
\label{pde:eq:real-separated}\\
\frac{q''}{q}+3\tan v(q'-p')-q^2+3p^2&=-4a-\kappa.
\label{pde:eq:imag-separated}
\end{align}
For example,
\begin{equation*}
\Re\Phi=\frac{\sec v}{4}
\bigl[p''+3\tan v\,p(p'-q')-p^3+3pq^2\bigr],
\end{equation*}
which verifies \eqref{pde:eq:real-separated} directly.
Differentiating \eqref{pde:eq:v-pde} in $x$ and $y$, dividing respectively
by $p,q$, and subtracting, yields
\begin{equation*}
\frac{p''}{p}-\frac{q''}{q}=-2\tan v(p'-q').
\end{equation*}
Elimination in \eqref{pde:eq:real-separated}--\eqref{pde:eq:imag-separated}
therefore gives
\begin{equation*}
p''=c_1p-2p^3,\qquad q''=c_2q-2q^3,
\qquad c_1=-\kappa-2a,\quad c_2=-\kappa+2a.
\end{equation*}
These equations extend to the endpoints by smoothness. Their first
integrals are
\begin{equation*}
(p')^2=-p^4+c_1p^2+d_1,\qquad
(q')^2=-q^4+c_2q^2+d_2,
\quad d_1,d_2>0.
\end{equation*}

There is a second relation between the constants. Let
$P=p'(0)<0$, $Q_0=q'(0)<0$, $v_0=v(0,0)$.
At this corner \eqref{pde:eq:v-pde} gives
$P+Q_0=-\kappa\tan v_0.$
Differentiate \eqref{pde:eq:v-pde} twice in $x$, evaluate at the corner,
and divide by $P$. Using $p'''(0)=c_1P$ gives
$c_1+\kappa\sec^2v_0+2P\tan v_0=0.$
The corresponding $y$ identity has $c_2,Q_0$ in place of $c_1,P$.
Since $d_1=P^2,d_2=Q_0^2$, subtraction gives
\begin{equation*}
d_1-d_2=\frac\kappa2(c_1-c_2).
\end{equation*}
Together with $c_1+c_2=-2\kappa$, this is equivalent to
\begin{equation}\label{pde:eq:equal-omega}
d_1+c_1^2/4=d_2+c_2^2/4.
\end{equation}

\noindent\emph{Step 4: the square periods fix the elliptic family.}
A crossing periodic oscillator $h''=ch-2h^3$, with first-integral
constant $d>0$, has the parametrization
\begin{equation*}
h(t)=\omega\sqrt m\,\cn(\omega t+\theta\mid m),
\quad c=\omega^2(2m-1),\quad d=\omega^4m(1-m),\quad 0<m<1.
\end{equation*}
This follows either from the defining differential equation of $\cn$
or from the positive and negative roots of $-h^4+ch^2+d$. In particular
\begin{equation*}
d+c^2/4=\omega^4/4,
\qquad\text{fundamental period}=4\EllK(m)/\omega.
\end{equation*}
For $p,q$, \eqref{pde:eq:equal-omega} gives $\omega_1=\omega_2$.
Their fundamental periods are both one, so
$K(m_1)=K(m_2)$. Since $K$ is strictly increasing, $m_1=m_2=m$.
Consequently
$c_1=c_2=-\kappa,\qquad a=0,\qquad \omega=4\EllK(m),\qquad \kappa=16\EllK(m)^2(1-2m).$
The positivity of $\kappa$ gives $m<1/2$.
Their identical initial data give $p=q$.

Write $K=\EllK(m)$ and
\begin{equation}\label{pde:eq:Fm}
F_m(t)=-\arcsin\!\bigl(\sqrt m\,\sn(4Kt-K\mid m)\bigr)
=\arctan\!\left(\sqrt{\frac m{1-m}}\,\cn(4Kt\mid m)\right).
\end{equation}
Its derivative is $-4K\sqrt m\,\cn(4Kt-K\mid m)$, so
$v=F_m(x)+F_m(y)+C$. At $(0,1/2)$ the terms $p',q'$ cancel while
$p=q=0$. Equation \eqref{pde:eq:v-pde} gives $\kappa\tan C=0$.
Here $C=v(0,1/2)\in(-\pi/2,\pi/2)$; hence $C=0$.

The Jacobi addition identities, detailed below,
now give
\begin{equation*}
\tan\frac{F_m(x)+F_m(y)}2
=\sqrt{\frac m{1-m}}\,
\cn(2K(x+y)\mid m)\cn(2K(x-y)\mid m).
\end{equation*}
Since $\tanh(U/4)=\tan(v/2)$, this proves
\eqref{pde:eq:elliptic-U} and completes the proof of
Proposition~\ref{pde:prop:classification}.

For checking the remaining identities, we use Jacobi functions with parameter $m=k^2$. The standard addition
formulas for $\cn$ and $\dn$ are given in \cite[\S22.8(i)]{DLMF}.
Here is the algebra needed for the particular product identity in the proof.
Write $k=\sqrt m$, $k'=\sqrt{1-m}$, $a=k/k'$, and
$B(t)=\arctan(a\cn(t\mid m)).$
The identities $\dn^2t=k'^2+k^2\cn^2t$ give
\begin{equation*}
\sin B(t)=\frac{k\cn t}{\dn t},\qquad
\cos B(t)=\frac{k'}{\dn t}.
\end{equation*}
Thus
\begin{equation}\label{pde:eq:half-angle}
\tan\frac{B(2P)+B(2Q)}2
=a\frac{\cn(2P)\dn(2Q)+\cn(2Q)\dn(2P)}
{\dn(2P)+\dn(2Q)}.
\end{equation}
To simplify the fraction, set $R=P+Q$, $S=P-Q$ and
\begin{equation*}
D=1-m\sn^2R\sn^2S,\quad
A=\cn R\cn S,\quad B_1=\sn R\sn S\dn R\dn S,
\end{equation*}
$C=\dn R\dn S,\qquad D_1=m\sn R\sn S\cn R\cn S.$
The addition formulas give
\begin{equation*}
\cn(R\pm S)=\frac{A\mp B_1}{D},\qquad
\dn(R\pm S)=\frac{C\mp D_1}{D}.
\end{equation*}
The numerator of the fraction in \eqref{pde:eq:half-angle} is
$2(AC-B_1D_1)/D^2=2AC/D$, and its denominator is $2C/D$.
The fraction is therefore $\cn R\cn S$.
With $P=2Kx$, $Q=2Ky$, and $F_m(t)=B(4Kt)$, we obtain
\begin{equation*}
\tan\frac{F_m(x)+F_m(y)}2
=\sqrt{\frac m{1-m}}\cn(2K(x+y)\mid m)\cn(2K(x-y)\mid m).
\end{equation*}
All half-angle branches are unambiguous: $|F_m|\le\arcsin\sqrt m<\pi/4$
when $m<1/2$. The phase-shift identity in \eqref{pde:eq:Fm} follows from
$\sn(t-K)=-\cn t/\dn t$ and the same relations for sine and cosine.

\begin{remark}
Conversely, the formula \eqref{pde:eq:elliptic-U} defines a smooth
periodic solution of \eqref{pde:eq:sinh} for every $0<m<1/2$, with
$\kappa$ given by \eqref{pde:eq:kappa}. Here is a direct check, which
also justifies applying the normalization calculation to every member
of the family. In orthogonal coordinates
$\xi=(x+y)/\sqrt2$, $\eta=(x-y)/\sqrt2$, set
$\omega=2\sqrt2\EllK(m)$ and
$w=\sqrt{m/(1-m)}\,\cn(\omega\xi\mid m)\cn(\omega\eta\mid m)$.
The defining Jacobi identities are
\begin{equation*}
 (\cn')^2=(1-m)+(2m-1)\cn^2-m\cn^4,\qquad
 \cn''=(2m-1)\cn-2m\cn^3.
\end{equation*}
Substitution, with $\kappa=2\omega^2(1-2m)$, gives
\begin{equation*}
 (1-w^2)\Delta w+2w|\nabla w|^2+\kappa w(1+w^2)=0.
\end{equation*}
For $U=4\artanh w$, this identity is exactly
$-\Delta U=\kappa\sinh U$. The bound $|w|<1$ gives smoothness, and
the half-period signs of $\cn$ give one-periodicity in $x,y$.
\end{remark}

\subsection{The canonical parameter and the complete minimizing set}

The coefficient $\kappa$ in \eqref{pde:eq:sinh} is not the parameter $\beta$
in \eqref{pde:eq:EL}. Starting from a canonical critical point $u$, set
\begin{equation}\label{pde:eq:balance}
U=u+\tfrac12\log\frac{A_-(u)}{A_+(u)},
\qquad \kappa=\frac\beta{\sqrt{A_+(u)A_-(u)}}.
\end{equation}
Then
\begin{equation}\label{pde:eq:canonical}
-\Delta U=\kappa\sinh U,
\qquad \beta=\kappa\int\cosh U.
\end{equation}
The shift preserves all the geometry in Lemma~\ref{pde:lem:polarization}.

The half-period identity
\begin{equation}\label{ell:eq:antisym}
 U_m(x+\tfrac12,y+\tfrac12)=-U_m(x,y)
\end{equation}
shows that $\int U_m=0$ and
$A_m:=\int e^{U_m}=\int e^{-U_m}=\int\cosh U_m$.
The canonical parameter will be denoted by
$\mathfrak b(m)=\kappa_m A_m$, to distinguish it from the finite
self-interaction correction introduced in Section~\ref{part:neutral}.
We use elliptic parameter $m$, not modulus $k$; thus $m=k^2$ relative
to the convention in \cite{DLMF}. Define
\begin{equation*}
 \EllK(m)=\int_0^{\pi/2}\frac{d\theta}{\sqrt{1-m\sin^2\theta}},
 \qquad
 \EllE(m)=\int_0^{\pi/2}\sqrt{1-m\sin^2\theta}\,d\theta.
\end{equation*}
Here $K$ in the classification is the same integral $\EllK$.
\begin{proposition}\label{ell:prop:parameter}
The map $\mathfrak b:(0,1/2)\to(4\pi^2,16\pi)$ is a real-analytic
strictly increasing bijection, and
\begin{equation}\label{ell:eq:Bclosed}
 \mathfrak b(m)=16\EllK(m)
 \bigl[4\EllE(m)-(3-2m)\EllK(m)\bigr].
\end{equation}
\end{proposition}
The calculation follows from a normalization identity which is useful
independently of the explicit profile.
\begin{lemma}\label{ell:lem:normalization}
If a smooth real periodic function satisfies $-\Delta U=\kappa\sinh U$, with $\kappa>0$, define
$v=\arctan(\sinh(U/2)).$
Then
\begin{equation*}
 {\kappa\int\cosh U=\kappa+2\int|\nabla v|^2.}
\end{equation*}
\end{lemma}
\begin{proof}
The range of $v$ is contained in $(-\pi/2,\pi/2)$ and
$U=2\artanh(\sin v)$, $U_v=2\sec v$, and $\sinh U=2\sec v\tan v$.
The equation becomes
\begin{equation*}
 \Delta v+\tan v\bigl(|\nabla v|^2+\kappa\bigr)=0.
\end{equation*}
Since $U$ is bounded, $\log\cos v$ is a smooth periodic function. Direct differentiation gives
$\Delta\log\cos v =-\tan v\,\Delta v-\sec^2v\,|\nabla v|^2 =\kappa\tan^2v-|\nabla v|^2.$
Integration yields $\kappa\int\tan^2v=\int|\nabla v|^2$.
Finally $\cosh U=1+2\tan^2v$, and the torus has mass one.
\end{proof}

For $U_m$, the separated representation obtained in the rigidity proof is
\begin{equation}\label{ell:eq:separated}
 v_m=f_m(x)+f_m(y),\qquad
 f_m(t)=-\arcsin\bigl(\sqrt m\,\sn(4\EllK t-\EllK\mid m)\bigr),
 \quad \EllK=\EllK(m).
\end{equation}
Equivalently,
\begin{equation*}
f_m(t)=\arctan\!\left(\sqrt{\frac m{1-m}}\cn(4\EllK t\mid m)\right).
\end{equation*}
The Jacobi addition formulas verify that \eqref{ell:eq:separated} corresponds to \eqref{pde:eq:elliptic-U}; the branch choices are unambiguous because $|f_m|\le\arcsin\sqrt m<\pi/4$ \cite[\S22.8]{DLMF}.

Differentiating the arcsine representation, using
$1-m\sn^2=\dn^2$ and $\dn>0$ on the real axis, gives
$f_m'(t)=-4\EllK\sqrt m\,\cn(4\EllK t-\EllK\mid m).$
The standard period integral is
\begin{equation}\label{ell:eq:cnintegral}
 \int_0^{4\EllK}\cn^2(s\mid m)\,ds
 =\frac4m\bigl[\EllE(m)-(1-m)\EllK(m)\bigr].
\end{equation}
For completeness, the substitution $s=F(\theta\mid m)$ gives
$\int_0^{4\EllK}\dn^2(s\mid m)\,ds=4\EllE(m)$. Now apply
$\dn^2=1-m\sn^2$ and $\cn^2=1-\sn^2$ to obtain \eqref{ell:eq:cnintegral}.
Therefore
\begin{equation*}
 \int_0^1(f_m')^2
 =16\EllK(m)\bigl[\EllE(m)-(1-m)\EllK(m)\bigr].
\end{equation*}
Since $\int|\nabla v_m|^2=2\int_0^1(f_m')^2$, Lemma~\ref{ell:lem:normalization} gives
\begin{align*}
 \mathfrak b(m)
 &=16\EllK^2(1-2m)+64\EllK\bigl[\EllE-(1-m)\EllK\bigr]\\
 &=16\EllK\bigl[4\EllE-(3-2m)\EllK\bigr],
\end{align*}
proving \eqref{ell:eq:Bclosed}. In particular,
\begin{equation*}
 {A_m=\frac{4\EllE(m)-(3-2m)\EllK(m)}{(1-2m)\EllK(m)}.}
\end{equation*}

The derivative identities, in parameter convention, are
\begin{equation*}
 \frac{d\EllK}{dm}=\frac{\EllE-(1-m)\EllK}{2m(1-m)},
 \qquad
 \frac{d\EllE}{dm}=\frac{\EllE-\EllK}{2m}.
\end{equation*}
They follow by differentiating the defining integrals; they are also DLMF \S19.4 after $m=k^2$ \cite{DLMF}.
Differentiating \eqref{ell:eq:Bclosed} and simplifying gives the factorization
\begin{equation}\label{ell:eq:Bprime}
 {
 \mathfrak b'(m)=\frac{16}{m(1-m)}
 \bigl(2\EllE(m)-\EllK(m)\bigr)
 \bigl(\EllE(m)-(1-m)\EllK(m)\bigr)>0.
 }
\end{equation}
Both factors are strictly positive, as their integral expressions show:
\begin{align*}
 \EllE-(1-m)\EllK
 &=m\int_0^{\pi/2}\frac{\cos^2\theta}{\sqrt{1-m\sin^2\theta}}\,d\theta>0,\\
 2\EllE-\EllK
 &=\int_0^{\pi/2}\frac{1-2m\sin^2\theta}{\sqrt{1-m\sin^2\theta}}\,d\theta>0
 \qquad(0<m<1/2).
\end{align*}

At $m=0$, $\EllK(0)=\EllE(0)=\pi/2$, so $\mathfrak b(0)=4\pi^2$.
Let $\EllK_*=\EllK(1/2)$ and $\EllE_*=\EllE(1/2)$. Legendre's relation is
\begin{equation*}
\EllK(m)\EllE(1-m)+\EllE(m)\EllK(1-m)-\EllK(m)\EllK(1-m)=\frac\pi2;
\end{equation*}
see DLMF \S19.7(i) \cite{DLMF}. At the self-complementary parameter $1/2$ it gives
\begin{equation*}
2\EllK_*\EllE_*-\EllK_*^2=\frac\pi2.
\end{equation*}
Consequently,
\begin{equation}\label{ell:eq:endpoints}
 \mathfrak b(1/2)=32\EllK_*(2\EllE_*-\EllK_*)=16\pi.
\end{equation}
All these endpoint evaluations refer to the analytic expression \eqref{ell:eq:Bclosed}; the profile itself becomes unbounded at $m=1/2$. Equations \eqref{ell:eq:Bprime}--\eqref{ell:eq:endpoints} prove that $\mathfrak b$ is an increasing bijection onto the stated interval. Its inverse is real-analytic because $\mathfrak b'$ never vanishes.

This proves Proposition~\ref{ell:prop:parameter}.

\begin{theorem}\label{pde:thm:main}
For every real $u\in H^1(\T^2)$,
\begin{equation}\label{pde:eq:main}
\Sfun(u)\le\frac1{4\pi^2}\E(u).
\end{equation}
Equality holds if and only if $u$ is constant almost everywhere. The coefficient $1/(4\pi^2)$ cannot be decreased.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{pde:thm:main}]
Let $u$ minimize $\F_{4\pi^2}$. Such a smooth minimizer exists by
Corollary~\ref{pde:lem:existence}, since $4\pi^2<16\pi$.
A nonconstant coordinate stripe is excluded by Lemma~\ref{pde:lem:circle}.
If $u$ depends on both coordinates, Lemma~\ref{pde:lem:polarization}
provides its strict coordinate monotonicity after translation.
Apply the balancing shift \eqref{pde:eq:balance}. Proposition~\ref{pde:prop:classification}
then gives $U=U_m$ for some $0<m<1/2$. Equation \eqref{pde:eq:canonical}
and Proposition~\ref{ell:prop:parameter} give
\begin{equation*}
4\pi^2=\beta=\kappa_m\int\cosh U_m>4\pi^2,
\end{equation*}
a contradiction. Thus every minimizer is constant, and mean zero forces
$u=0$. Hence $\inf\F_{4\pi^2}=0$ with that unique minimizer.

It follows that \eqref{pde:eq:main} holds for every $H^1$ function.
Any equality function, after subtracting its mean, is a global
minimizer and therefore is zero. This also handles the equality
case without a separate smoothness assumption.

Finally, for $u_\varepsilon=\varepsilon\cos2\pi x$,
\begin{equation*}
\E(u_\varepsilon)=2\pi^2\varepsilon^2,
\qquad
\Sfun(u_\varepsilon)=2\log I_0(\varepsilon)
=\frac{\varepsilon^2}{2}-\frac{\varepsilon^4}{32}
+O(\varepsilon^6).
\end{equation*}
Thus $\Sfun(u_\varepsilon)/\E(u_\varepsilon)\to1/(4\pi^2)$,
proving optimality.
\end{proof}

By the entropy--energy equivalence in Lemma~\ref{lem:BH-equivalence},
the sharp inequality also has the density formulation
\begin{equation*}
 \Ent(r_+)+\Ent(r_-)\ge\pi^2\langle r_+-r_-,G(r_+-r_-)\rangle
\end{equation*}
for probability densities $r_+,r_-$ of finite entropy. Equality is
possible only for $(r_+,r_-)=(1,1)$, by the minimizing-pair correspondence.

\begin{corollary}\label{pde:cor:transition}
The flat profile is the unique minimizer of $\F_\beta$ for
$0<\beta\le4\pi^2$. For $4\pi^2<\beta<16\pi$, the minimum is
strictly negative. Hence the global transition parameter in this
canonical normalization is exactly $\beta_{\rm tr}=4\pi^2$, and
there is no nonflat global minimizer coexisting at the transition.
\end{corollary}
\begin{proof}
For $\beta\le4\pi^2$,
\begin{equation*}
\F_\beta(u)=\F_{4\pi^2}(u)
+\left(\frac1{2\beta}-\frac1{8\pi^2}\right)\E(u),
\end{equation*}
so the first claim follows from Theorem~\ref{pde:thm:main}.
For $\beta>4\pi^2$,
\begin{equation*}
\F_\beta(\varepsilon\cos2\pi x)
=\frac{\varepsilon^2}{4}\left(\frac{4\pi^2}\beta-1\right)
+O(\varepsilon^4)<0
\end{equation*}
for small nonzero $\varepsilon$.
\end{proof}

\begin{theorem}\label{ell:thm:main}
For each $4\pi^2<\beta<16\pi$, let $m_\beta$ be the unique solution
of $\mathfrak b(m_\beta)=\beta$. Then
\begin{equation*}
 \Uset_\beta=\{U_{m_\beta}(\,\cdot-a):a\in\T^2\}.
\end{equation*}
The translation action is free. The centered profile depends
real-analytically on $\beta$ locally into every $C^r$ space.
\end{theorem}
\begin{proof}
For $\beta>4\pi^2$, a minimizing profile exists and is nonflat by
Corollary~\ref{pde:cor:transition}. A coordinate stripe cannot minimize,
since for $v=v(x)$ and $w=w(y)$,
\begin{equation*}
 \F_\beta(v+w)=\F_\beta^{(1)}(v)+\F_\beta^{(1)}(w),
\end{equation*}
and a small nonzero first harmonic in $w$ has negative one-dimensional
action. Lemma~\ref{pde:lem:polarization} and
Proposition~\ref{pde:prop:classification} therefore put each minimizer,
after balancing and translation, on $U_m$ with $\mathfrak b(m)=\beta$.
Strict monotonicity forces $m=m_\beta$. The balancing shift is zero
because both the original minimizer and $U_m$ have mean zero.
Existence gives one minimizing member of the orbit, and translation
invariance makes all its members minimizing.

The argument of $4\artanh$ in \eqref{pde:eq:elliptic-U} is maximized
only when the two $\cn$ factors equal $1$ or both equal $-1$.
Equivalently $x+y$ and $x-y$ are integers of the same parity. Thus
$(0,0)$ is the unique maximum on the torus. Any stabilizing translation
must fix it, proving freeness. Analyticity follows from the explicit
profile and $\mathfrak b'(m)>0$.
\end{proof}

The profile is invariant under coordinate reflections and interchange.
By \eqref{ell:eq:antisym}, changing its sign is a translation by
$(1/2,1/2)$, so species exchange gives no extra minimizing orbit.
By Corollary~\ref{pde:duality}, the density minimizing set is
\begin{equation*}
 \M_\beta=
 \left\{\left(\frac{e^{U_{m_\beta}(\cdot-a)}}{A_{m_\beta}},
 \frac{e^{-U_{m_\beta}(\cdot-a)}}{A_{m_\beta}}\right):a\in\T^2\right\}.
\end{equation*}
For $0<\beta\le4\pi^2$ it consists only of $(1,1)$. Consequently
there is no further exchange between inequivalent globally minimizing
branches in $(4\pi^2,16\pi)$. The pressure is real-analytic in this
open interval. This conclusion by itself does not imply Hessian
nondegeneracy; that is proved in the next subsection.

\subsection{Nondegeneracy transverse to translations}
Fix $4\pi^2<\beta<16\pi$ and write $u=U_{m_\beta}$,
$A=\int e^u=\int e^{-u}$ and $\rho_\pm=e^{\pm u}/A$.
The canonical stream Hessian is
\begin{equation*}
 \begin{split}
 \mathscr H[h,h]={}&\frac1\beta\int|\nabla h|^2
 -\frac12\int(\rho_++\rho_-)h^2\\
 &+\frac12\left(\int\rho_+h\right)^2
 +\frac12\left(\int\rho_-h\right)^2,
 \qquad\int h=0.
 \end{split}
\end{equation*}
It is nonnegative at the global minimizer.

\begin{lemma}\label{fl:lem:inf-rigid}
Fix $m\in(0,1/2)$ and write $U=U_m$, $\kappa=\kappa(m)$ and
$L=-\Delta-\kappa\cosh U$. If a smooth real function $w$, even in both coordinates, and a scalar $h$ satisfy
\begin{equation*}
 Lw=h\sinh U,
\end{equation*}
then, for some real $\tau$,
\begin{equation*}
 w=\tau\partial_mU_m,\qquad h=\tau\kappa'(m).
\end{equation*}
\end{lemma}
\begin{proof}
We give the linearized argument explicitly; it does not assume that an arbitrary Jacobi field integrates to a family of nonlinear solutions. Set
$U_\varepsilon=U+\varepsilon w$, $\kappa_\varepsilon=\kappa+\varepsilon h$. Then
$-\Delta U_\varepsilon-\kappa_\varepsilon\sinh U_\varepsilon=O(\varepsilon^2)$
in every $C^r$ norm. All identities below can equivalently be read in the algebra $\R[\varepsilon]/(\varepsilon^2)$.

For $\partial_z=(\partial_x-i\partial_y)/2$, the third-order expression
$\Phi(U)=U_{zzz}-\tfrac12U_z^3$
satisfies $L\Phi(U)=0$. For the square profile the rigidity identity is
\begin{equation*}
 \Phi(U)=-\frac\kappa4U_{\bar z}.
\end{equation*}
Let $b=-\kappa/4$. Linearizing the equations for $\Phi$ and $U_{\bar z}$, their common inhomogeneous term cancels in
$\Psi=w_{zzz}-\tfrac32U_z^2w_z-bw_{\bar z},\qquad L\Psi=0.$
Its real part is odd in $x$ and even in $y$, and its imaginary part has the opposite parities. On $(0,1/2)\times\T$, $-U_x>0$ is a Dirichlet zero eigenfunction of $L$; hence zero is the simple principal Dirichlet eigenvalue. The corresponding assertion holds for $-U_y$. Thus
$\Psi=a_1U_z+b_1U_{\bar z}$
for real $a_1,b_1$. Consequently the formal profiles satisfy
\begin{equation}\label{fl:eq:formal-Jacobi}
 \Phi(U_\varepsilon)=a_\varepsilon(U_\varepsilon)_z
 +b_\varepsilon(U_\varepsilon)_{\bar z}+O(\varepsilon^2),
 \quad a_\varepsilon=\varepsilon a_1,\quad
 b_\varepsilon=-\kappa/4+\varepsilon b_1.
\end{equation}

Put $c_\varepsilon=4b_\varepsilon/\kappa_\varepsilon=-1+\varepsilon\dot c+O(\varepsilon^2)$. Differentiating \eqref{fl:eq:formal-Jacobi} in $\bar z$ and taking the imaginary part gives
\begin{equation}\label{fl:eq:formal-mixed}
 (\cosh U_\varepsilon-c_\varepsilon)(U_\varepsilon)_{xy}
 =\tfrac12\sinh U_\varepsilon (U_\varepsilon)_x(U_\varepsilon)_y
 +O(\varepsilon^2).
\end{equation}
On an interior patch where $U\ne0$, compatibility with the sinh--Gordon equation gives
\begin{equation}\label{fl:eq:formal-compat}
 \frac{(c_\varepsilon^2-1)\sinh U_\varepsilon}
 {2(\cosh U_\varepsilon-c_\varepsilon)^3}\,
 \left[|\nabla U_\varepsilon|^2
 +2\kappa_\varepsilon(\cosh U_\varepsilon-c_\varepsilon)\right]
 =O(\varepsilon^2).
\end{equation}
For completeness this is obtained from $U_{xy}=f(U)U_xU_y$, $\Delta U=q(U)$ using
\begin{equation*}
(f''+2ff')|\nabla U|^2+3qf'+2qf^2+q'f-q''=0,
 \quad f=\frac{\sinh U}{2(\cosh U-c)},\quad q=-\kappa\sinh U.
\end{equation*}
At $c=-1$ the square bracket in \eqref{fl:eq:formal-compat} is strictly positive. Its coefficient of $\varepsilon$ therefore forces $\dot c=0$.

Let $v_\varepsilon=\arctan(\sinh(U_\varepsilon/2))$. Equation \eqref{fl:eq:formal-mixed}, now with $c_\varepsilon=-1+O(\varepsilon^2)$, yields
$(v_\varepsilon)_{xy}=O(\varepsilon^2)$. Hence
$v_\varepsilon=f_\varepsilon(x)+g_\varepsilon(y)+O(\varepsilon^2)$
with periodic even $f_\varepsilon,g_\varepsilon$. Write
$p_\varepsilon=f_\varepsilon'$, $q_\varepsilon=g_\varepsilon'$. Retaining the real and imaginary parts of \eqref{fl:eq:formal-Jacobi} gives, to first order,
\begin{align}
 p_\varepsilon''&=c_{1,\varepsilon}p_\varepsilon-2p_\varepsilon^3,
 &c_{1,\varepsilon}&=-\kappa_\varepsilon-2a_\varepsilon,\label{fl:eq:lin-duff1}\\
 q_\varepsilon''&=c_{2,\varepsilon}q_\varepsilon-2q_\varepsilon^3,
 &c_{2,\varepsilon}&=-\kappa_\varepsilon+2a_\varepsilon.\label{fl:eq:lin-duff2}
\end{align}
Here and until the end of this paragraph equality means modulo $O(\varepsilon^2)$. One way to verify these equations is to use
$p'+q'+\tan v(p^2+q^2+\kappa)=0$
and
\begin{align*}
 p''/p+3\tan v(p'-q')-p^2+3q^2&=4a-\kappa,\\
 q''/q+3\tan v(q'-p')-q^2+3p^2&=-4a-\kappa.
\end{align*}
Differentiate the first equation in $x,y$, divide by $p,q$ on the interior, and subtract; the tangent terms then eliminate. The resulting equations extend to the boundary by smoothness.
Their first-integral constants $d_{1,\varepsilon},d_{2,\varepsilon}$ satisfy
\begin{equation}\label{fl:eq:lin-freq}
 d_{1,\varepsilon}+\tfrac14c_{1,\varepsilon}^2
 =d_{2,\varepsilon}+\tfrac14c_{2,\varepsilon}^2.
\end{equation}
To check this last relation, put $P_\varepsilon=p_\varepsilon'(0)$,
$Q_\varepsilon=q_\varepsilon'(0)$ and $v_{0,\varepsilon}=v_\varepsilon(0,0)$.
The separated equation and its second $x$ and $y$ derivatives at the corner give
\begin{equation*}
P+Q=-\kappa\tan v_0,\quad
 c_1+\kappa\sec^2v_0+2P\tan v_0=0,\quad
 c_2+\kappa\sec^2v_0+2Q\tan v_0=0.
\end{equation*}
Since $d_1=P^2,d_2=Q^2$, subtraction gives
$d_1-d_2=\kappa(c_1-c_2)/2$; using $c_1+c_2=-2\kappa$ proves \eqref{fl:eq:lin-freq}.

The crossing oscillator $p''=cp-2p^3$, started at $p(0)=0$, $p'(0)=-\sqrt d$, is analytic in $(c,d)$ near the present data $d>0$. Its elliptic variables obey
$c=\omega^2(2m-1),\qquad d=\omega^4m(1-m),\qquad d+c^2/4=\omega^4/4,\qquad \mathcal P(c,d)=4\EllK(m)/\omega.$
The first-order perturbations in \eqref{fl:eq:lin-duff1}--\eqref{fl:eq:lin-duff2} are derivatives of these scalar oscillator families by uniqueness of the linearized initial-value problem. Their periodicity forces $\dot{\mathcal P}_1=\dot{\mathcal P}_2=0$: differentiate the period identity and use $p'(0)\ne0$.
Equation \eqref{fl:eq:lin-freq} gives $\dot\omega_1=\dot\omega_2$, and the zero period derivatives then give $\dot m_1=\dot m_2=\tau$, because $\EllK'(m)>0$. It follows that $\dot a=0$, $h=\kappa'(m)\tau$, and both oscillator variations equal their derivatives along the square family.
The remaining additive constant in $\dot v$ vanishes by evaluating the separated equation at $(0,1/2)$, where $v=0$, $p=q=0$, and the two oscillator second-derivative contributions cancel. Therefore
$\dot v=\tau\partial_m v_m$, whence $w=\tau\partial_mU_m$.
\end{proof}

\begin{proposition}\label{fl:prop:nondeg}
The mean-zero stream Hessian has precisely the translation kernel:
\begin{equation}\label{fl:eq:stream-kernel}
 \ker\mathscr H=\operatorname{span}\{u_x,u_y\}.
\end{equation}

\end{proposition}
\begin{proof}
Regard $\mathscr H$ as a nonnegative bilinear form on mean-zero $H^1$.
If $\mathscr H[h_0,h_0]=0$, Cauchy--Schwarz for this form gives
$\mathscr H[h_0,h]=0$ for every mean-zero $h$. With
$c_\pm=\int\rho_\pm h_0$, its weak equation is
\begin{equation*}
 -\Delta h_0=\frac\beta2\bigl[(\rho_++\rho_-)h_0
 -c_+\rho_+-c_-\rho_-\bigr].
\end{equation*}
The possible constant multiplier vanishes because the right side has
integral zero. Smoothness of $\rho_\pm$ first gives $h_0\in H^2$
and then, by elliptic bootstrapping, $h_0\in C^\infty$.
Thus the smooth rigidity lemma applies to every weak kernel vector.
Reflection parity commutes with the Hessian. In the sector odd in $x$, its two nonlocal rank-one terms vanish and $\beta\mathscr H$ is $L=-\Delta-\kappa\cosh u$. Principal Dirichlet simplicity on the half-cylinder gives only $u_x$. The odd-in-$y$ sector similarly gives only $u_y$, and their odd--odd intersection contains no nonzero null vector.

Let $h_0$ be an even--even mean-zero null vector. Set
\begin{equation*}
c_\pm=\int\rho_\pm h_0,\quad c=\tfrac12(c_++c_-),\quad d=\tfrac12(c_+-c_-),
 \quad w=h_0-c,\quad \dot\kappa=-\kappa d.
\end{equation*}
Its Hessian equation becomes
\begin{equation*}
Lw=\dot\kappa\sinh u,\qquad
 \dot\kappa A+\kappa\int\sinh u\,w=0.
\end{equation*}
The second identity is the fixed-canonical-parameter condition; it follows directly from the definitions and $\int\sinh u=0$. Lemma~\ref{fl:lem:inf-rigid} gives
$w=\tau\partial_mU_m$, $\dot\kappa=\tau\kappa'(m)$. The normalization identity therefore reads $\tau\mathfrak b'(m)=0$. By \eqref{ell:eq:Bprime}, $\tau=0$, and then $h_0=c$ is zero by its mean-zero constraint. This proves \eqref{fl:eq:stream-kernel}.

\end{proof}

\subsection{Transition asymptotics and endpoint concentration}\label{sec:balanced-endpoints}
The closed parameter formula also provides precise endpoint scales.
Expanding the defining elliptic integrals at zero yields
\begin{equation*}
 \mathfrak b(m)=4\pi^2+2\pi^2m+\frac{3\pi^2}{8}m^2+O(m^3).
\end{equation*}
Thus, as $\beta\downarrow4\pi^2$,
\begin{equation*}
m_\beta=\frac{\beta-4\pi^2}{2\pi^2}+O((\beta-4\pi^2)^2).
\end{equation*}
For every fixed $r$,
\begin{equation*}
 U_{m_\beta}(x,y)
 =\sqrt{\frac{2(\beta-4\pi^2)}{\pi^2}}
 \bigl(\cos2\pi x+\cos2\pi y\bigr)
 +O_{C^r}((\beta-4\pi^2)^{3/2}).
\end{equation*}
This describes the globally minimizing, not merely stationary, small-amplitude branch.

The derivative formula extends to the endpoint and, using Legendre's relation, gives
\begin{equation*}
\mathfrak b'(1/2)=\frac{8\pi^2}{\EllK_*^2}.
\end{equation*}
Writing $\epsilon=16\pi-\beta$ and $\delta=1-2m_\beta$,
\begin{equation*}
 \delta=\frac{\EllK_*^2}{4\pi^2}\epsilon+O(\epsilon^2),
 \qquad
 A_{m_\beta}\sim\frac{\pi}{\EllK_*^2\delta}.
\end{equation*}
Only the positive maximum and the negative minimum become singular. In a fixed small coordinate neighborhood of the origin, the argument $w_m$ of $4\artanh$ satisfies
$1-w_m(x,y)=\delta+4\EllK_*^2(x^2+y^2) +o(\delta+x^2+y^2).$
With $\ell_\beta=\sqrt\delta/(2\EllK_*)$, the centered positive density satisfies, locally uniformly for $z\in\R^2$,
\begin{equation*}
 \ell_\beta^2\rho_{+,\beta}(\ell_\beta z)
 \longrightarrow\frac1{\pi(1+|z|^2)^2},
 \qquad
 \ell_\beta\sim\frac{\sqrt{16\pi-\beta}}{4\pi}.
\end{equation*}
The limit density on $\R^2$ integrates to one. Away from the origin $e^{U_m}$ stays uniformly bounded while $A_m\to\infty$; this proves weak convergence of $\rho_{+,\beta}dx$ to $\delta_{(0,0)}$. The negative density is its half-diagonal translate and converges to $\delta_{(1/2,1/2)}$.

The global sharp inequality has a stronger local form. Let $E_1$ be
the real first eigenspace and define
$\mathscr D(u)=\E(u)/(4\pi^2)-\Sfun(u)=2\F_{4\pi^2}(u)$.
\begin{lemma}
Write $u=z+w$ with $z\in E_1$ and
$w\perp(\mathbb R\oplus E_1)$. There are $c,r_0>0$ such that
\begin{equation}\label{eq:balanced-local}
 \mathscr D(u)\ge c\bigl(\norm{w}_{H^1}^2+\norm{z}_2^4\bigr)
 \quad\text{if }\norm{u}_{H^1}\le r_0.
\end{equation}
\end{lemma}
\begin{proof}
For $\int u=0$ and $\|u\|_{H^1}$ small, Taylor expansion and \eqref{eq:exp-H1-ball} give the uniform estimate
\begin{equation}\label{eq:balanced-full-Taylor}
 \mathscr D(u)=\frac{\E(u)}{4\pi^2}-\|u\|_2^2
 -\frac1{12}\left[\int u^4\dx-3\|u\|_2^4\right]
 +O(\|u\|_{H^1}^6).
\end{equation}
To justify the uniform remainder, expand each $\int e^{\pm u}$ through degree five; the error is at most $C\int|u|^6e^{|u|}\dx\le C\|u\|_{H^1}^6$ by H\"older, Sobolev embedding into every finite $L^p$, and \eqref{eq:exp-H1-ball}. The integrals are close to one, so the logarithms can also be expanded uniformly. Odd total degrees cancel exactly.

Let $u=z+w$ with $z\in E_1$, $w\perp(\mathbb R\oplus E_1)$. The next eigenvalue is $8\pi^2$. Orthogonality therefore gives
\begin{equation*}
 \frac{\E(u)}{4\pi^2}-\|u\|_2^2
 =\frac{\E(w)}{4\pi^2}-\|w\|_2^2
 \ge\frac{\E(w)}{8\pi^2}\ge c_0\|w\|_{H^1}^2.
\end{equation*}
After independent translations in the coordinates,
$z=a\cos(2\pi x)+b\cos(2\pi y)$. Direct integration yields
\begin{equation*}
 \int z^4\dx-3\|z\|_2^4=-\frac38(a^4+b^4),
\end{equation*}
so the fourth-order term of the deficit is $(a^4+b^4)/32\ge c_1\|z\|_2^4$.

Put $r=\|w\|_{H^1}$ and $s=\|z\|_{H^1}$. Sobolev embedding bounds the difference of the quartic expressions at $z+w$ and at $z$ by
\begin{equation*}
 C(s^3r+s^2r^2+sr^3+r^4).
\end{equation*}
The first term satisfies $s^3r\le\delta r^2+C_\delta s^6$; the other terms are absorbed into $\delta r^2$ by restricting $r+s$ to a small ball. The sixth-order remainder is similarly absorbed into $r^2+s^4$ with an arbitrarily small coefficient. Choosing the radius after $\delta$ proves \eqref{eq:balanced-local}. This gives quadratic control of the higher modes and quartic control of the first eigenspace, uniformly over the full small $H^1$ ball.

\end{proof}

\section{Partition control: two alternative arguments}\label{part:partition}

\subsection{Interaction splitting and Gaussian resummation}
In the first approach all strengths equal one. Write
$H_N=\sum_{i<j}G(x_i-x_j)$ and $U_N=H_N/N$.
The one-species partition function is
$Z_N(\beta)=\int e^{\beta U_N}\,dx^N$.
For $\omega_N=N^{-1/2}(\sum_i\delta_{x_i}-Ndx)$, the shared
independent-reference limit in Lemma~\ref{lem:reference-limit} gives
\begin{equation}
 (\omega_N,U_N)\Longrightarrow(\xi,Y),\qquad
 Y=\tfrac12:\!\langle\xi,G*\xi\rangle\!:,
\end{equation}
where $\xi$ is mean-zero white noise. The general change-of-measure
argument in Section~\ref{part:statistics} reduces the fluctuation theorem
to the uniform bound
\begin{equation}
 \sup_{N\ge2}Z_N(b)<\infty\qquad(0\le b<8\pi).
\end{equation}
We now prove this bound by the cluster-expansion route, independently
of the Bou\'e--Dupuis control argument that follows.

We use two established subcritical inputs:

\medskip
\noindent\textbf{(EI)} For every $b_0<8\pi$ there is $C_{b_0}<\infty$ such that,
for $0\leq b\leq b_0$ and $2\leq v\leq N$,
\begin{equation}\label{one:EI}
 \int_{(\T^2)^v}\exp\!\left(\frac bN\sum_{i<j}|G(x_i-x_j)|\right)\dd x^v
 \leq C_{b_0}^{\,v}.
\end{equation}

\medskip
\noindent\textbf{(MF)} For every $0\le\alpha<8\pi$,
\begin{equation}\label{one:MF}
 \log Z_N(\alpha)=o(N).
\end{equation}
Estimate \eqref{one:EI} is \cite[Lemma~2]{Grotto2026}.
The mean-field variational formula and flat-profile uniqueness give
\eqref{one:MF}; see \cite{Berman,GM} and the discussion in
\cite{Grotto2026}. These two previously established inputs are the
only nonperturbative one-species estimates used in this argument.
In fact the first bound also follows from the second and finite-particle
integrability. If $G\ge-M$, then $|G|\le G+2M$. Put $\alpha=bv/N$.
The integral in \eqref{one:EI} is at most
$e^{Mbv}Z_v(\alpha)$. Log-convexity, $Z_v(0)=1$, and
$0\le\alpha\le b_0$ bound $Z_v(\alpha)$ by
$\max\{1,Z_v(b_0)\}$; \eqref{one:MF} makes this at most $C^v$,
including the finitely many initial values.

For $\Lambda\geq2$, let
\begin{equation*}
 C_\Lambda=e^{\Lambda^{-2}\Delta}G,
 \qquad R_\Lambda=G-C_\Lambda.
\end{equation*}
The nonzero Fourier multipliers of $R_\Lambda$ are
\begin{equation*}
r_{\Lambda,k}
 =\frac{1-e^{-4\pi^2|k|^2/\Lambda^2}}{4\pi^2|k|^2}.
\end{equation*}
Hence, for every $s>2$,
\begin{align}
 0\leq R_\Lambda&\leq\Lambda^{-2}I\quad\text{on }L_0^2(\T^2),
                                                        \label{one:Rop}\\
 \|R_\Lambda\|_2&\leq C\Lambda^{-1},
 \qquad
 \|R_\Lambda\|_s\leq C_s\Lambda^{-2/s}.              \label{one:Rnorms}
\end{align}
Indeed $0\le r_{\Lambda,k}\le\min\{\Lambda^{-2},(4\pi^2|k|^2)^{-1}\}$.
Splitting the sum at $|k|=\Lambda$ proves the $L^2$ estimate by Parseval.
For $s>2$, Hausdorff--Young, with $s'=s/(s-1)$, gives
\begin{equation*}
 \|R_\Lambda\|_s\le
 \left(\sum_{k\ne0}\min\{\Lambda^{-2},C|k|^{-2}\}^{s'}\right)^{1/s'}
 \le C_s\Lambda^{-2/s}.
\end{equation*}
Moreover,
\begin{equation}\label{one:Rpoint}
 R_\Lambda(x)\geq-\Lambda^{-2},
 \qquad |R_\Lambda(x)|\leq G_+(x)+C.
\end{equation}
Indeed
\begin{equation*}
R_\Lambda(x)=\int_0^{\Lambda^{-2}}(p_t(x)-1)\dd t.
\end{equation*}
The lower bound follows from $p_t\geq0$.  If $d=\operatorname{dist}(x,0)$,
the nearest heat-kernel image gives
\begin{equation*}
\int_0^{\Lambda^{-2}}p_t(x)\dd t
 \leq \frac1{2\pi}\log_+\frac1{\Lambda d}+C,
\end{equation*}
Comparison with the logarithmic expansion in \eqref{eq:green-sing}
proves \eqref{one:Rpoint}, with singular coefficient exactly one.
For the nearest image one uses
\begin{equation*}
 \int_0^{\Lambda^{-2}}\frac{e^{-d^2/(4t)}}{4\pi t}\,dt
 =\frac1{4\pi}E_1(\Lambda^2d^2/4).
\end{equation*}
The other lattice images have uniformly bounded integrals.

Let $\gamma_\Lambda$ be the centered smooth Gaussian field with covariance
$C_\Lambda$.  Put
\begin{equation*}
t=\sqrt{\frac\beta N},
 \qquad A(u)=\int_{\T^2} e^{u(x)}\dd x,
 \qquad \rho_u=\frac{e^u}{A(u)}.
\end{equation*}
Gaussian integration gives the exact identity
\begin{equation*}
 Z_N(\beta)=e^{-\beta C_\Lambda(0)/2}
 \Expect_{\gamma_\Lambda}
 \left[A(t\phi)^NQ_{N,\Lambda}(\rho_{t\phi})\right],
\end{equation*}
where
\begin{equation*}
 Q_{N,\Lambda}(\rho)
 =\int_{(\T^2)^N}e^{\beta H_N^{R_\Lambda}/N}\rho^{\otimes N}(\dd x^N).
\end{equation*}
Since $\beta\|C_\Lambda\|\leq\beta/(4\pi^2)<1$, tilting by
$e^{\beta\|\phi\|_2^2/2}$ yields a centered Gaussian law
$\widehat\gamma_{\beta,\Lambda}$ with covariance
$\widehat C_{\beta,\Lambda} =C_\Lambda(I-\beta C_\Lambda)^{-1}$
and
\begin{equation}\label{one:tilted-representation}
 Z_N(\beta)=D_\Lambda(\beta)
 \widehat\Expect_{\beta,\Lambda}
 \left[e^{\mathcal L_N(\phi)}Q_{N,\Lambda}(\rho_{t\phi})\right],
\end{equation}
where
\begin{equation*}
\mathcal L_N(\phi)=N\log A(t\phi)-\frac\beta2\|\phi\|_2^2,
 \qquad
 D_\Lambda(\beta)=\Dettwo(I-\beta C_\Lambda)^{-1/2}.
\end{equation*}
For fixed $\Lambda$, $D_\Lambda(\beta)<\infty$ and
$\widehat C_{\beta,\Lambda}$ is trace class.

Fix $\eta>0$ and define
$\cG_N=\{\|t\phi\|_\infty\leq\eta\}, \qquad \cB_N=\cG_N^c.$
If $\eta$ is small, Taylor expansion, using $\int\phi=0$, gives on $\cG_N$
\begin{equation}\label{one:Lbound}
 |\mathcal L_N(\phi)|\leq C\beta\eta\|\phi\|_2^2.
\end{equation}
To see the Taylor estimate, use
$e^u=1+u+u^2/2+O(\eta u^2)$ for $\|u\|_\infty\le\eta$,
then $\int u=0$ and $\int u^2\le\eta^2$ when replacing
$A(u)-1$ by $\log A(u)$. Also $e^{-2\eta}\leq\rho_{t\phi}\leq e^{2\eta}\leq2$ and
\begin{equation}\label{one:rho-close}
 \|\rho_{t\phi}-1\|_2\leq C\|t\phi\|_2.
\end{equation}

\subsection{Stopped expansion and the one-species partition bound}

For a probability density $\rho$, set
\begin{equation*}
r_\rho=R_\Lambda*\rho,
 \quad m_\rho=\int r_\rho\rho,
 \quad h_\rho=r_\rho-m_\rho,
\end{equation*}
and
\begin{equation*}
 k_\rho(x,y)=R_\Lambda(x-y)-h_\rho(x)-h_\rho(y)-m_\rho.
\end{equation*}
Then
\begin{equation}\label{one:canonical}
 \int k_\rho(x,y)\rho(y)\dd y=0
\end{equation}
and
\begin{equation}\label{one:Hoeffding}
 H_N^{R_\Lambda}
 =\sum_{i<j}k_\rho(x_i,x_j)
 +(N-1)\sum_i h_\rho(x_i)+\binom N2m_\rho.
\end{equation}
On $\cG_N$, writing $u=t\phi$ and $f=\rho_u-1$, equations
\eqref{one:Rop}--\eqref{one:rho-close} imply
\begin{align}
 0\leq m_{\rho_u}
 &=\langle f,R_\Lambda f\rangle
 \leq C\Lambda^{-2}\|u\|_2^2,                              \label{one:mest}\\
 \|h_{\rho_u}\|_{L^2(\rho_u)}
 &\leq C\Lambda^{-2}\|u\|_2,                               \label{one:h2est}\\
 \|h_{\rho_u}\|_\infty
 &\leq C\Lambda^{-1}\|u\|_2.                               \label{one:hinfest}
\end{align}

Fix $\sigma>1$ and $q>1$ so close to one that
\begin{equation}\label{one:parameters}
 q\sigma\beta<8\pi,
 \qquad p=\frac q{q-1}>2.
\end{equation}
By \eqref{one:Rnorms}, \eqref{one:mest}--\eqref{one:hinfest}, and $\rho_u\leq2$,
\begin{align}
 \sup_x\|k_{\rho_u}(x,\cdot)\|_{L^p(\rho_u)}
 &\leq C\Lambda^{-2/p},                                      \label{one:kp}\\
 \|k_{\rho_u}\|_{L^{2p}(\rho_u\otimes\rho_u)}
 &\leq C\Lambda^{-1/p}.                                      \label{one:k2p}
\end{align}
Furthermore, by \eqref{one:Rpoint} and \eqref{one:hinfest},
\begin{equation}\label{one:kpoint}
 |k_{\rho_u}(x,y)|\leq G_+(x-y)+C.
\end{equation}

\begin{lemma}\label{one:cluster}
There are $\Lambda_0(\beta)<\infty$ and $C_\beta<\infty$ such that, for
$\Lambda\geq\Lambda_0$, every $N$, and every $\phi\in\cG_N$,
\begin{equation}\label{one:canonical-partition}
 \log\Expect_{\rho_{t\phi}^{\otimes N}}
 \exp\!\left(\frac{\sigma\beta}{N}
              \sum_{i<j}k_{\rho_{t\phi}}(X_i,X_j)\right)
 \leq C_\beta\Lambda^{-2/p}.
\end{equation}
\end{lemma}

\begin{proof}
Put $z=\sigma\beta/N$, $\mu=\rho_{t\phi}\dd x$ and $k=k_{\rho_{t\phi}}$.
By \eqref{one:kpoint}, \eqref{one:EI} and \eqref{one:parameters}, the direct power series
in the pair kernels is absolutely integrable.  Its terms are loopless
multigraphs.  By \eqref{one:canonical}, a connected component containing a vertex
of total degree one has zero amplitude.  Every nonzero connected component on
$v$ vertices therefore has at least $v$ edge copies.  Choose a spanning tree
in its support and one remaining edge copy; the latter may duplicate a tree
edge.  This gives a spanning unicyclic multigraph $U$ with exactly $v$ edge
copies.

Reserve the factors belonging to $U$ and sum every unreserved multiplicity.
Since $m!\geq(m-u)!$ for $0\leq u\leq m$, the total absolute connected
amplitude on a fixed set of $v$ labels is at most
\begin{equation*}
 \sum_U z^v\int
 \prod_{e\in U}|k_e|
 \exp\!\left(z\sum_{i<j}|k_{ij}|\right)\dd\mu^v.
\end{equation*}
Apply H\"older with exponents $p,q$.  The exponential factor is at most
$C_\beta^v$ by \eqref{one:EI}, \eqref{one:kpoint}, and $q\sigma\beta<8\pi$.  For the
skeleton, put $H=|k|^p$,
\begin{equation*}
A=\sup_x\int H(x,y)\dd\mu(y),
 \qquad B=\iint H(x,y)^2\dd\mu(x)\dd\mu(y).
\end{equation*}
Peeling all trees attached to the unique cycle gives one factor $A$ per
peeled edge.  If the cycle has length $r\geq3$, its integral is
$\trace(T_H^r)$ and
$|\trace(T_H^r)|\leq\|T_H\|_{\mathrm{HS}}^2 \|T_H\|_{\mathrm{op}}^{r-2} \leq BA^{r-2};$
for a doubled-edge cycle the integral is exactly $B$.  Thus, by
\eqref{one:kp}--\eqref{one:k2p},
\begin{equation*}
 \left(\int\prod_{e\in U}|k_e|^p\dd\mu^v\right)^{1/p}
 \leq\|k\|_{2p}^2
       \left(\sup_x\|k(x,\cdot)\|_p\right)^{v-2}
 \leq C^v\Lambda^{-2(v-1)/p}.
\end{equation*}
There are at most $v^{v-2}\binom v2\leq v^v/2$ such labeled skeletons.
After choosing the labels among $N$, the total absolute connected activity of
size $v$ is therefore bounded by
$C v^{-1/2}(C_\beta)^v\Lambda^{-2(v-1)/p}.$
For $\Lambda$ sufficiently large these activities are summable in $v$.
Factoring a multigraph into connected components, dropping the disjointness
constraint and exponentiating the sum of connected activities proves
\eqref{one:canonical-partition}.
\end{proof}

\begin{lemma}\label{one:Qgood}
For $\Lambda$ sufficiently large and $\phi\in\cG_N$,
\begin{equation}\label{one:Qgoodbound}
 Q_{N,\Lambda}(\rho_{t\phi})
 \leq\exp\!\left(C_\beta\Lambda^{-2/p}
                  +C_\beta\Lambda^{-2}\|\phi\|_2^2\right).
\end{equation}
\end{lemma}

\begin{proof}
Use \eqref{one:Hoeffding} and H\"older with conjugate exponents $\sigma$ and
$s=\sigma/(\sigma-1)$.  Lemma \ref{one:cluster} treats the canonical term.  Since
$\int h_\rho\rho=0$ and $\|h_\rho\|_\infty$ is small, the elementary centered
mgf estimate
\begin{equation*}
\log\int e^{\theta h_\rho}\rho
 \leq C\theta^2\|h_\rho\|_{L^2(\rho)}^2
\end{equation*}
applies to the fixed value $\theta=s\beta(N-1)/N$.  Equations
\eqref{one:mest}--\eqref{one:h2est} and $Nt^2=\beta$ then give
\begin{equation*}
\frac{\beta(N-1)}2m_\rho
 \leq C_\beta\Lambda^{-2}\|\phi\|_2^2,
 \qquad
 \frac Ns\log\int e^{s\beta(N-1)h_\rho/N}\rho
 \leq C_\beta\Lambda^{-4}\|\phi\|_2^2.
\end{equation*}
Combining the three terms proves \eqref{one:Qgoodbound}.
\end{proof}

Fix $0<\beta<8\pi$.  First choose $\Lambda$ so large that Lemmas
\ref{one:cluster}--\ref{one:Qgood} hold and
$C_\beta\Lambda^{-2}<(\lambda_1-\beta)/4$.
Here the constants are uniform for $\eta$ in a fixed small interval.
Since $\|\widehat C_{\beta,\Lambda}\|\le(\lambda_1-\beta)^{-1}$,
we can then choose $\eta>0$ with
$C_\beta\eta<(\lambda_1-\beta)/4$ so that
\begin{equation*}
c:=C_\beta(\eta+\Lambda^{-2})
 <\frac1{2\|\widehat C_{\beta,\Lambda}\|}.
\end{equation*}
From \eqref{one:tilted-representation}, \eqref{one:Lbound} and \eqref{one:Qgoodbound}, the
good-field contribution satisfies
\begin{equation}\label{one:good-uniform}
 Z_{N,\Lambda}^{\mathrm{good}}
 \leq D_\Lambda(\beta)e^{C_\beta\Lambda^{-2/p}}
       \widehat\Expect_{\beta,\Lambda}e^{c\|\phi\|_2^2}
 \leq C_{\beta,\Lambda,\eta},
\end{equation}
independently of $N$.

We next control the bad fields.  For the fixed smooth Gaussian field
$\gamma_\Lambda$, the Borell--TIS inequality \cite{AT} gives constants $c,C>0$ such that
\begin{equation}\label{one:bad-prob}
 \gamma_\Lambda(\cB_N)
 =\gamma_\Lambda\!\left(\|\phi\|_\infty>
                         \eta\sqrt{N/\beta}\right)
 \leq Ce^{-cN}.
\end{equation}

We need one elementary perturbative fact about the fixed smooth kernel
$C_\Lambda$.

\begin{lemma}\label{one:smooth}
For the fixed $\Lambda$ there exists $\delta_0(\Lambda)>0$ such that
\begin{equation*}
 \sup_{N\geq2}
 \int_{(\T^2)^N}\exp\!\left(\frac\delta N H_N^{C_\Lambda}\right)\dd x^N
 <\infty,
 \qquad 0\leq\delta\leq\delta_0(\Lambda).
\end{equation*}
\end{lemma}

\begin{proof}
This is the Mayer--unicyclic argument of \cite{Grotto2026}, simplified by the
boundedness of the fixed kernel $C_\Lambda$.  Normalize
\begin{equation*}
K_N(x)=I_N^{-1}e^{\delta C_\Lambda(x)/N}-1,
 \qquad I_N=\int e^{\delta C_\Lambda/N}.
\end{equation*}
Since $\int C_\Lambda=0$ and $C_\Lambda\in L^\infty$,
\begin{equation*}
|\log I_N|\leq C(\Lambda)\delta^2N^{-2},
 \qquad |K_N|\leq C(\Lambda)\delta N^{-1},
 \qquad 1+|K_N|\leq e^{C(\Lambda)\delta/N}.
\end{equation*}
A connected simple graph containing a bridge has zero amplitude because
$\int K_N=0$.  Hence every nonzero connected graph on $v$ vertices contains
a spanning unicyclic graph.  Reserving that skeleton and summing all remaining
simple edges gives, after choosing labels,
\begin{equation*}
\binom Nv\sum_{\Gamma\ \mathrm{connected}}|A_N(\Gamma)|
 \leq C v^{-1/2}(C(\Lambda)\delta)^v.
\end{equation*}
For $\delta$ sufficiently small, the connected activities are summable and
the exponential formula bounds the full graph sum.  The prefactor
$I_N^{N(N-1)/2}$ is bounded by $e^{C(\Lambda)\delta^2}$.
\end{proof}

Choose $\theta>1$ and $a>1$ so close to one that, with
$a'=a/(a-1)$,
\begin{equation*}
 \alpha=a\theta\beta<8\pi,
 \qquad
 \delta=a'\beta\theta(\theta-1)<\delta_0(\Lambda).
\end{equation*}
This is possible, for example, by taking
$\theta=1+\varepsilon$ and $a=1+\sqrt\varepsilon$.
H\"older's inequality in the Gaussian and particle variables gives
\begin{align}
 Z_{N,\Lambda}^{\mathrm{bad}}
 &\leq \gamma_\Lambda(\cB_N)^{1-1/\theta}
 e^{\beta(\theta-1)C_\Lambda(0)/2}                        \notag\\
 &\quad\times Z_N(\alpha)^{1/(a\theta)}
 \left[
 \int_{(\T^2)^N}e^{\delta H_N^{C_\Lambda}/N}\dd x^N
 \right]^{1/(a'\theta)}.                                  \label{one:bad-holder}
\end{align}
Indeed, after the first H\"older inequality, Gaussian integration produces the
mixed interaction
$\theta^2H_N^{C_\Lambda}+\theta H_N^{R_\Lambda} =\theta H_N^G+\theta(\theta-1)H_N^{C_\Lambda},$
and the second H\"older inequality separates the two terms.

By \eqref{one:bad-prob}, Lemma \ref{one:smooth}, \eqref{one:MF}, and
\eqref{one:bad-holder},
\begin{equation*}
\log Z_{N,\Lambda}^{\mathrm{bad}}
 \leq-c_{\beta,\Lambda,\eta}N+o(N)+O_{\beta,\Lambda,\eta}(1)
 \longrightarrow-\infty.
\end{equation*}
Together with \eqref{one:good-uniform}, this proves
$\sup_{N\geq2}Z_N(\beta)<\infty.$
The finitely many initial values are finite by \eqref{one:EI}.  The one-species fluctuation result is deduced from this bound in
Section~\ref{part:statistics}.

\subsection{The Bou\'e--Dupuis representation and analytic estimates}\label{app:sobolev}
The second partition-control argument applies to all prescribed bounded
strengths. Its strict version uses (H) and gives an order-one bound;
its additive version uses (B) and gives an exponential-scale bound.
The real Gaussian transform preserves the signs of the strengths.

\begin{theorem}\label{thm:partition-control}
Assume \eqref{eq:marks} and (H). For every fixed $0<b<\gamma$,
the singular partition functions are finite for all sufficiently large $N$, and
\begin{equation}\label{eq:uniform-Z}
 \sup_{N\ge N_b}Z_N(b)<\infty.
\end{equation}
All cutoff estimates below are uniform for $0<\eps\le1$; no relation
between $N$ and the cutoff is imposed.
\end{theorem}

For $0<\eps\le1$, let
\begin{equation}
 G_\eps=e^{-\eps A}A^{-1},\qquad
 E_{N,\eps}=\frac1N\sum_{i<j}\xi_i\xi_jG_\eps(x_i-x_j),\qquad
 Z_{N,\eps}(b)=\Expect_{P_N}e^{bE_{N,\eps}}.
\end{equation}
Fix $0<b<\gamma$ and set
\begin{align}
 t_i&=\sqrt{b/N}\,\xi_i,\qquad a_N=bq_N,\\
 R_{N,b}(f)&=\sum_i\log\int e^{t_if}\dx-\frac{bq_N}{2}\norm{f}_2^2,\\
 Q_{N,b,\eps}&=G_\eps(I-bq_NG_\eps)^{-1},\qquad
 Y_{N,b,\eps}\sim\mathcal N(0,Q_{N,b,\eps}).
\end{align}
The real Gaussian representation and a quadratic tilt give the exact identity
\begin{equation}\label{eq:Gaussian-identity}
 Z_{N,\eps}(b)=\dettwo(I-bq_NG_\eps)^{-1/2}
 \Expect e^{R_{N,b}(Y_{N,b,\eps})}.
\end{equation}

\begin{theorem}\label{thm:BD}
Assume (H). For any
\begin{equation}\label{eq:c-range}
 \frac{b}{2\gamma}<c<\frac12,
\end{equation}
there are $N_*$ and $C<\infty$, independent of $\eps$, and nonnegative random variables $K_{N,b,\eps}$ with
\begin{equation}
 \sup_{N\ge N_*,\,0<\eps\le1}\Expect K_{N,b,\eps}^{\,2}<\infty,
\end{equation}
such that, almost surely and simultaneously for every mean-zero $h\in H^1(\T^2)$,
\begin{equation}\label{eq:pathwise}
 R_{N,b}(Y_{N,b,\eps}+h)
 \le c\bigl(D(h)-bq_N\norm{h}_2^2\bigr)+C(1+K_{N,b,\eps}^{\,2}).
\end{equation}
Realize $Y_{N,b,\eps}=Q_{N,b,\eps}^{1/2}W_1$ using cylindrical Brownian motion on $L^2_0$. For every progressively measurable, finite-energy control $v$, set
\begin{equation}
 h(v)=Q_{N,b,\eps}^{1/2}\int_0^1v_t\,dt.
\end{equation}
Then
\begin{equation*}\tag{BD}\label{eq:BD20}
 \Expect R_{N,b}(Y_{N,b,\eps}+h(v))
 \le c\,\Expect\int_0^1\norm{v_t}_2^2\,dt+C.
\end{equation*}
There is no independence assumption between $h(v)$ and $Y_{N,b,\eps}$, and no relation between $N$ and $\eps$ is imposed.
\end{theorem}

If $X$ lies in the $k$th homogeneous Wiener chaos, then for every $m\ge2$,
\begin{equation}\label{eq:hypercontractivity}
 \norm{X}_{L^m(\Omega)}\le(m-1)^{k/2}\norm{X}_{L^2(\Omega)}.
\end{equation}
This standard Gaussian theorem can be found in \cite{Janson1997}. The covariance, stationarity, and hypercontractivity method for cutoff-uniform Wick estimates is also used in \cite[Lemma~2.8]{BGH2023}. We track the dependence on $k$ explicitly below, rather than assuming a Wick-exponential estimate from a fixed-degree result.

Let $W$ be cylindrical Brownian motion on a separable real Hilbert space. For a bounded measurable functional $\mathscr F$ of its path,
\begin{equation}\label{eq:BD-input}
 \log\Expect e^{\mathscr F(W)}
 =\sup_v\Expect\left[\mathscr F\left(W+\int_0^\cdot v_t\,dt\right)
 -\frac12\int_0^1\norm{v_t}^2\,dt\right],
\end{equation}
where $v$ ranges over progressively measurable finite-energy controls. The finite-dimensional formula is \cite{BD1998}; the infinite-dimensional extension is \cite{BudDup2000}, with an account in \cite{Budhiraja2024}. Here the functional depends only on the smooth terminal field $Q^{1/2}W_1$. We apply \eqref{eq:BD-input} only to bounded truncations; no unproved exponential integrability is required to invoke it.

Fix $c$ as in \eqref{eq:c-range}. Choose $p$ such that
\begin{equation}\label{eq:choose-p}
 1<p<2,\qquad \frac{pb}{2\gamma}<c.
\end{equation}
Choose $1<a<p$ and define $\ell$ and $P$ by
\begin{equation}\label{eq:choose-spaces}
 \frac1\ell=\frac1a-\frac1p,\qquad P=\frac{a}{a-1},\qquad
 0<s<\frac2\ell<1.
\end{equation}
Let
\begin{equation}\label{eq:spaces}
 X=H^{-s,P}(\T^2),\qquad X^*=H^{s,a}(\T^2).
\end{equation}
These are Bessel-potential spaces, with
$\norm{f}_{H^{s,a}}=\norm{(I-\Delta)^{s/2}f}_{L^a}$ and the corresponding negative norm. The constant function $1$ has norm one in $X$. Pairing $X$ with $X^*$ has norm at most the product of the two norms.

\begin{lemma}\label{lem:global-exp}
For every mean-zero $u\in H^1(\T^2)$,
\begin{equation}\label{eq:global-exp}
 \norm{e^u}_{H^{s,a}}
 \le C(1+\norm{\nabla u}_2)\left(\int e^{pu}\dx\right)^{1/p}.
\end{equation}
The constant depends on $a,p,s$, not on $u$.
\end{lemma}
\begin{proof}
Write $\delta_zf=f(\cdot+z)-f$. The inequality
$|e^x-e^y|\le|x-y|(e^x+e^y)$ and H\"older give
\begin{equation}\label{eq:increment-exp}
 \norm{\delta_ze^u}_{L^a}\le2\norm{e^u}_{L^p}\norm{\delta_zu}_{L^\ell}.
\end{equation}
On the torus, Gagliardo--Nirenberg and the translation bounds imply, for $|z|\le1$,
\begin{align*}
 \norm{\delta_zu}_{L^\ell}
 &\le C\left(\norm{\delta_zu}_2^{2/\ell}
                 \norm{\nabla\delta_zu}_2^{1-2/\ell}+\norm{\delta_zu}_2\right)\\
 &\le C|z|^{2/\ell}\norm{\nabla u}_2.
\end{align*}
For $0<s<1$, the heat-semigroup formula for $(I-\Delta)^{s/2}$ gives the bound
\begin{equation}
 \norm{f}_{H^{s,a}}
 \le C\left(\norm{f}_{L^a}
 +\int_{|z|\le1}\frac{\norm{\delta_z f}_{L^a}}{|z|^{2+s}}\,dz\right).
\end{equation}
For clarity, this is a sufficient difference-quotient bound (the $B^s_{a,1}$ bound), not an assertion that the Slobodeckij and Bessel norms are identical. It follows by writing the fractional power as an integral of $f-e^{t\Delta}f$ and using the Gaussian heat-kernel estimate. Substituting \eqref{eq:increment-exp} makes the radial integral finite because $s<2/\ell$. Also $\norm{e^u}_{L^a}\le\norm{e^u}_{L^p}$ on a probability space. Approximation by smooth functions, with \eqref{eq:exp-H1-ball}, removes any smoothness restriction.
\end{proof}

\begin{lemma}\label{lem:local-exp}
Set $\rho_u=e^u/\int e^u\dx$ for mean-zero $u$. For every $L<\infty$ there is $C_L$ such that, when $\norm{\nabla u}_2\le L$,
\begin{align}
 \norm{\rho_u}_{H^{s,a}}&\le C_L,\label{eq:rho0}\\
 \norm{\rho_u-1}_{H^{s,a}}&\le C_L\norm{\nabla u}_2,\\
 \norm{\rho_u-1-u}_{H^{s,a}}&\le C_L\norm{\nabla u}_2^2.\label{eq:rho2}
\end{align}
\end{lemma}
\begin{proof}
Put $r=\norm{\nabla u}_2$. The Sobolev embeddings on the two-dimensional compact torus and \eqref{eq:exp-H1-ball} imply, for every fixed $j\in\N$ and finite exponents needed below,
\begin{equation*}
 \norm{|u|^j e^{\theta|u|}}_{L^a}\le C_{L,j,\theta,a}r^j.
\end{equation*}
Taylor's formula therefore gives
$\norm{e^u-1-u}_{L^a}\le C_Lr^2$. Since $a<2$, choose finite $q$ with $1/a=1/2+1/q$. Then
\begin{equation*}
 \norm{\nabla(e^u-1-u)}_{L^a}
 =\norm{(e^u-1)\nabla u}_{L^a}
 \le\norm{e^u-1}_{L^q}r\le C_Lr^2.
\end{equation*}
The analogous first-order estimates and the embedding $W^{1,a}\hookrightarrow H^{s,a}$ give the unnormalized versions of the assertions.

Let $Z(u)=\int e^u\dx$. Jensen gives $Z(u)\ge1$, and mean zero plus the Taylor estimate gives $|Z(u)-1|\le C_Lr^2$. Dividing by $Z(u)$ proves the result; for the second-order assertion use the exact identity
\begin{equation*}
 \rho_u-1-u=\frac{e^u-1-u}{Z(u)}
 +\left(\frac1{Z(u)}-1\right)(1+u).
\end{equation*}
The $H^{s,a}$ norm of $1+u$ is bounded on the chosen $H^1$ ball.
\end{proof}

\begin{lemma}
For all sufficiently large $N$, \eqref{eq:Gaussian-identity} holds for every $0<\eps\le1$.
\end{lemma}
\begin{proof}
Let $\Phi_\eps\sim\mathcal N(0,G_\eps)$. For fixed positions, the Gaussian exponential identity yields
\begin{equation*}
 \Expect\exp\left\{\sqrt{b/N}\sum_i\xi_i\Phi_\eps(x_i)\right\}
 =\exp\left\{bE_{N,\eps}+\frac{bq_N}{2}G_\eps(0)\right\}.
\end{equation*}
The diagonal is spatially constant and $G_\eps(0)=\Tr G_\eps$. Tonelli's theorem gives
\begin{equation}\label{eq:HS-exact}
 Z_{N,\eps}(b)=e^{-bq_N\Tr G_\eps/2}
 \Expect\exp\left\{\sum_i\log\int e^{t_i\Phi_\eps}\dx\right\}.
\end{equation}
The quadratic factor $\exp(bq_N\norm{\Phi_\eps}_2^2/2)$ is integrable by \eqref{eq:finite-gap}. It changes the covariance to $Q_{N,b,\eps}$ and contributes $\det(I-bq_NG_\eps)^{-1/2}$. Combining this factor with the explicit diagonal subtraction gives precisely $\dettwo(I-bq_NG_\eps)^{-1/2}$, proving the identity. This calculation uses the signed $\xi_i$ without taking their absolute values.
\end{proof}

\begin{lemma}\label{lem:log-cov}
For fixed $0<b<\gamma$ and $Y=Y_{N,b,\eps}$, the stationary covariance kernel satisfies
\begin{equation}\label{eq:log-cov}
 |Q_{N,b,\eps}(x,y)|\le C\left(1+\log_+\frac1{\dist(x,y)}\right),\qquad x\ne y,
\end{equation}
uniformly for all sufficiently large $N$ and all $0<\eps\le1$.
\end{lemma}
\begin{proof}
The heat-kernel representation on the mean-zero space is
\begin{equation*}
 G_\eps(x)=\int_\eps^\infty(p_t(x)-1)\,dt.
\end{equation*}
For $t\le1$, the torus heat kernel is bounded by
$C t^{-1}\exp(-\dist(x,0)^2/(Ct))+C$; for $t\ge1$, $p_t-1$ decays exponentially. Splitting the integral at $t=\dist(x,0)^2$ proves the claimed logarithmic bound for $G_\eps$.

The remaining covariance is
\begin{equation*}
 Q_{N,b,\eps}-G_\eps
 =bq_NG_\eps^2(I-bq_NG_\eps)^{-1}.
\end{equation*}
Its Fourier coefficients are absolutely summable, uniformly in $N,\eps$, because $q_N\le M^2$, \eqref{eq:finite-gap} bounds the denominator away from zero, and $\sum_{k\ne0}\lambda_k^{-2}<\infty$. Its kernel is therefore uniformly bounded. This proves \eqref{eq:log-cov}.
\end{proof}

\begin{lemma}\label{lem:Wick-powers}
Fix the spaces in \eqref{eq:spaces}, and let $m\ge\max\{P,4\}$ be finite. Wick ordering is with respect to $Q=Q_{N,b,\eps}$. There is $C_m<\infty$, independent of $k,N,\eps$, such that for every integer $k\ge1$,
\begin{equation}
 \norm{Y^{:k:}}_{L^m(\Omega;X)}\le k!\,C_m^k.
\end{equation}
\end{lemma}
\begin{proof}
Let $j_s$ be the positive, normalized kernel of $(I-\Delta)^{-s/2}$ on the full torus, including constants. Stationarity and Wick's formula give
\begin{equation}
 \Expect\left|(j_s*Y^{:k:})(x)\right|^2
 =k!\int j_{2s}(z)Q(z)^k\,dz.
\end{equation}
The integral is nonnegative as written; we bound it by inserting absolute values. Since $0<s<1$,
$j_{2s}(z)\le C_s\dist(z,0)^{2s-2}+C_s$. By \cref{lem:log-cov},
\begin{equation*}
 \Expect\left|(j_s*Y^{:k:})(x)\right|^2
 \le k!\,C^k\left(1+\int_0^1r^{2s-1}(1+|\log r|)^k\,dr\right)
 \le(k!)^2 C_s^{2k}.
\end{equation*}
For the last inequality one may expand the polynomial and use
$\int_0^1r^{2s-1}|\log r|^j\,dr=j!/(2s)^{j+1}$.

The smoothed Wick power is still in the $k$th homogeneous chaos. Apply \eqref{eq:hypercontractivity} pointwise in $x$, and then use Minkowski, since $m\ge P$:
\begin{equation*}
 \norm{Y^{:k:}}_{L^m(\Omega;X)}
 \le\left(\int\norm{(j_s*Y^{:k:})(x)}_{L^m(\Omega)}^P\dx\right)^{1/P}
 \le k!\,C_m^k.
\end{equation*}
All constants are independent of the cutoff.
\end{proof}

\begin{lemma}\label{lem:Wick-exp}
There exist $t_0\in(0,1]$ and random variables $K=K_{N,b,\eps}\ge1$ such that $\sup_{N,\eps}\Expect K^m<\infty$ and, simultaneously for $|t|\le t_0$,
\begin{align}
 \norm{Y}_X+\norm{Y^{:2:}}_X&\le K,\\
 \norm{M_t-1}_X&\le|t|K,\\
 \norm{M_t-1-tY-\tfrac12t^2Y^{:2:}}_X&\le|t|^3K,
\end{align}
where
\begin{equation}
 \sigma=Q(x,x),\qquad M_t=e^{tY-t^2\sigma/2}.
\end{equation}
\end{lemma}
\begin{proof}
For each positive cutoff, $Y$ is smooth almost surely, so the Wick generating series is
\begin{equation*}
 M_t=\sum_{k=0}^\infty\frac{t^k}{k!}Y^{:k:}.
\end{equation*}
Choose $t_0$ so that $t_0C_m<1/2$. By \cref{lem:Wick-powers}, after multiplying by a harmless deterministic constant if needed,
\begin{equation*}
 K=1+\norm{Y}_X+\norm{Y^{:2:}}_X
 +\sum_{k=3}^\infty\frac{t_0^{k-3}}{k!}\norm{Y^{:k:}}_X
\end{equation*}
has uniformly bounded $L^m(\Omega)$ norm. Absolute convergence in $L^m(\Omega;X)$ and the same random majorant for every $|t|\le t_0$ give all the asserted inequalities. The identity agrees with the pointwise smooth exponential, and the bounds extend simultaneously in $t$ by continuity. Importantly, $t_0$ may be small; it is made compatible with all $t_i$ by increasing $N_*$, not by restricting the cutoff.
\end{proof}

\subsection{Stochastic coercivity and cutoff removal}

\begin{proof}[Proof of \cref{thm:BD}]
Keep $0<b<\gamma$ and the exponents from Subsection~\ref{app:sobolev}. In this proof abbreviate
\begin{equation*}
 Y=Y_{N,b,\eps},\quad Q=Q_{N,b,\eps},\quad a_N=bq_N,
 \quad R_N=R_{N,b},\quad r=\norm{\nabla h}_2.
\end{equation*}
All Wick products use the tilted covariance $Q$, not $G_\eps$. Increase $N_*$ so that
\begin{equation}
 \max_i|t_i|\le\sqrt{b/N}\,M\le t_0.
\end{equation}
The bound $\sup\Expect K^2<\infty$ now follows from \cref{lem:Wick-exp}.

\noindent\emph{The exact cancellation of the divergent variance.}
Since $\sum_i t_i^2=a_N$ and $\norm{Y}_2^2=\ip{Y^{:2:}}1+\sigma$,
\begin{align}
 R_N(Y+h)
 ={}&\sum_i\log\int M_{t_i}e^{t_ih}\dx
 -\frac{a_N}{2}\norm{h}_2^2-a_N\ip{Y}{h}
 -\frac{a_N}{2}\ip{Y^{:2:}}1.\label{eq:renormalized-identity}
\end{align}
The terms proportional to $\sigma$ cancel exactly. No bound involving $\sigma$ is used subsequently. This is the source of true cutoff uniformity.

\noindent\emph{Shifts with \texorpdfstring{$r\le R\sqrt N$}{r <= R sqrt(N)}.}
Fix $R\ge1$, to be chosen after the small loss parameter. Put
\begin{equation*}
 u_i=t_ih,\qquad Z_i=\int e^{u_i}\dx,\qquad \rho_i=e^{u_i}/Z_i.
\end{equation*}
Then $\norm{\nabla u_i}_2\le\sqrt bMR$, so \cref{lem:local-exp} applies with a constant denoted $C_R$. Since $M_{t_i}>0$ and $\rho_i$ is a probability density,
\begin{align}
 \log\int M_{t_i}e^{u_i}\dx
 &=\log Z_i+\log\ip{M_{t_i}}{\rho_i}\nonumber\\
 &\le\log Z_i+\ip{M_{t_i}-1}{\rho_i}.
\end{align}
Write
\begin{equation}\label{eq:T-remainder}
 M_{t_i}-1=t_iY+\frac{t_i^2}{2}Y^{:2:}+t_i^3T_i,
 \qquad\norm{T_i}_X\le K.
\end{equation}
If $t_i=0$, choose $T_i$ arbitrarily, since its coefficient is zero.

Substituting \eqref{eq:T-remainder} in \eqref{eq:renormalized-identity}, using $\ip{Y}1=0$ and $\sum_i t_i^2=a_N$, gives
\begin{align}
 R_N(Y+h)\le R_N(h)
 &+\sum_i t_i\ip{Y}{\rho_i-1-t_ih}\nonumber\\
 &+\frac12\sum_i t_i^2\ip{Y^{:2:}}{\rho_i-1}
 +\sum_i t_i^3\ip{T_i}{\rho_i}.
\end{align}
This displays both cancellations: $\sum_i t_i^2\ip{Y}h$ removes the mixed quadratic term, while the constants in $\rho_i$ remove the Wick-square term. No independence is involved.

By duality and \eqref{eq:rho0}--\eqref{eq:rho2},
\begin{align}
 R_N(Y+h)
 &\le R_N(h)+C_RK\left(\sum_i|t_i|^3\right)(r^2+r+1)\nonumber\\
 &\le R_N(h)+\frac{C_RK}{\sqrt N}(r^2+r+1),
\end{align}
since $\sum_i|t_i|^3\le b^{3/2}M^3/\sqrt N$. In the present regime,
$r^2/\sqrt N\le Rr$. Consequently, for every $\delta>0$, Young's inequality yields
\begin{equation}
 R_N(Y+h)\le R_N(h)+\delta r^2+C_{R,\delta}(1+K^2).
\end{equation}
Applying (H) to $\sqrt{b/N}\,h$ gives
\begin{equation}
 R_N(h)\le\frac{b}{2\gamma}r^2-\frac{bq_N}{2}\norm{h}_2^2.
\end{equation}
Thus, for $r\le R\sqrt N$,
\begin{equation}\label{eq:local-final}
 R_N(Y+h)\le\left(\frac{b}{2\gamma}+\delta\right)r^2
 -\frac{bq_N}{2}\norm{h}_2^2+C_{R,\delta}(1+K^2).
\end{equation}
Large constants depending on $R$ are harmless: $R$ is fixed before $N$ and $\eps$ vary.

\noindent\emph{Shifts with \texorpdfstring{$r\ge R\sqrt N$}{r >= R sqrt(N)}.}
Here we use the global bound rather than a Taylor expansion of $\rho_i$. By \cref{lem:Wick-exp}, $\norm{M_{t_i}}_X\le1+|t_i|K$. Duality and \cref{lem:global-exp} imply
\begin{equation}
 \int M_{t_i}e^{t_ih}\dx
 \le C(1+|t_i|K)(1+|t_i|r)
 \left(\int e^{pt_ih}\dx\right)^{1/p}.
\end{equation}
The left-hand side is positive. Taking logarithms and using $\log(1+x)\le x$ for the factor involving $K$,
\begin{align}
 \sum_i\log\int M_{t_i}e^{t_ih}\dx
 \le{}&\frac1p\sum_i\log\int e^{pt_ih}\dx+N\log C
 +K\sum_i|t_i|+\sum_i\log(1+|t_i|r)\nonumber\\
 \le{}&\frac{pb}{2\gamma}r^2+N\log C+B\sqrt N K
 +N\log\left(1+\frac{Br}{\sqrt N}\right),\label{eq:large-sum}
\end{align}
where $B=\sqrt bM$ and (H) was applied to $p\sqrt{b/N}\,h$.

The mean-zero Sobolev and Poincar\'e embeddings give
$\norm{h}_{H^{s,a}}\le Cr$. Hence
\begin{equation}\label{eq:large-Wick-errors}
 a_N|\ip{Y}{h}|+\frac{a_N}{2}|\ip{Y^{:2:}}1|
 \le CK(r+1).
\end{equation}
Inserting \eqref{eq:large-sum} and \eqref{eq:large-Wick-errors} into \eqref{eq:renormalized-identity},
\begin{align}
 R_N(Y+h)\le{}&\frac{pb}{2\gamma}r^2-\frac{bq_N}{2}\norm{h}_2^2\nonumber\\
 &+N\left[\log C+\log\left(1+\frac{Br}{\sqrt N}\right)\right]
 +B\sqrt NK+CK(r+1).\label{eq:large-preabsorb}
\end{align}
Given $\delta>0$, choose $R\ge1$ so large that
\begin{equation*}
 \log C+\log(1+Bz)\le\delta z^2\qquad(z\ge R).
\end{equation*}
The deterministic logarithmic term in \eqref{eq:large-preabsorb} is then at most $\delta r^2$. Also $\sqrt N\le r/R$, so Young's inequality bounds all remaining random terms by $\delta r^2+C_\delta(1+K^2)$. We obtain
\begin{equation}\label{eq:large-final}
 R_N(Y+h)\le\left(\frac{pb}{2\gamma}+2\delta\right)r^2
 -\frac{bq_N}{2}\norm{h}_2^2+C_\delta(1+K^2).
\end{equation}
The near-one estimate $\norm{M_t}_X\le1+|t|K$ is important: replacing it by a crude $CK$ bound would introduce $N\log K$, which this argument would not absorb uniformly.

\noindent\emph{Choice of constants and adapted controls.}
First choose $p$ by \eqref{eq:choose-p}, then choose $\delta>0$ so that
$pb/(2\gamma)+2\delta<c$, and then choose $R$ as above. Combining \eqref{eq:local-final} and \eqref{eq:large-final} yields
\begin{equation*}
 R_N(Y+h)\le cD(h)-\frac{bq_N}{2}\norm{h}_2^2+C(1+K^2).
\end{equation*}
Because $c<1/2$ and $q_N\ge0$,
\begin{equation*}
 cD(h)-\frac{bq_N}{2}\norm{h}_2^2
 \le c\bigl(D(h)-bq_N\norm{h}_2^2\bigr).
\end{equation*}
This proves \eqref{eq:pathwise}, simultaneously for every mean-zero $h\in H^1$ on the full-probability event where the Wick bounds hold. The approximation argument used in Subsection~\ref{app:sobolev} also extends the estimates from smooth shifts to all such shifts.

For a Cameron--Martin shift,
\begin{equation}\label{eq:CM-bound}
 D(h)-bq_N\norm{h}_2^2
 \le\ip{h}{(G_\eps^{-1}-bq_NI)h}
 =\norm{h}_{\mathrm{CM}(Q)}^2,
\end{equation}
since $G_\eps^{-1}=Ae^{\eps A}\ge A$. For $h=h(v)$,
\begin{equation}\label{eq:CM-cost}
 \norm{h(v)}_{\mathrm{CM}(Q)}^2
 =\norm{\int_0^1v_t\,dt}_2^2
 \le\int_0^1\norm{v_t}_2^2\,dt.
\end{equation}
Taking expectations proves \eqref{eq:BD20}, by the uniform second moment of $K$. The derivation never conditions on or decouples $h$ from $Y$. This completes the proof of \cref{thm:BD}.
\end{proof}

\begin{corollary}\label{cor:remainder}
For some $\alpha>1$,
\begin{equation}\label{eq:Rexp}
 \sup_{N\ge N_*,\,0<\eps\le1}\Expect
 \exp\{\alpha R_{N,b}(Y_{N,b,\eps})^+\}<\infty.
\end{equation}
Furthermore,
\begin{equation}\label{eq:Rto1}
 \sup_{0<\eps\le1}\left|\Expect e^{R_{N,b}(Y_{N,b,\eps})}-1\right|
 \longrightarrow0.
\end{equation}
\end{corollary}

\begin{proof}[Proof of \cref{cor:remainder}: exponential integrability]
Choose $1<\alpha<1/(2c)$ and set
\begin{equation*}
 F_L(f)=\alpha\min\{R_{N,b}(f)^+,L\}.
\end{equation*}
This is a bounded measurable functional of the smooth terminal Gaussian field. From \eqref{eq:pathwise}, \eqref{eq:CM-bound}, and \eqref{eq:CM-cost}, its value on a controlled field satisfies
\begin{equation*}
 F_L(Y+h(v))\le\alpha c\int_0^1\norm{v_t}_2^2\,dt
 +\alpha C(1+K^2).
\end{equation*}
The right side is nonnegative; thus it also bounds the positive part before truncation. Apply the bounded formula \eqref{eq:BD-input}:
\begin{equation*}
 \log\Expect e^{F_L(Y)}\le\alpha C\Expect(1+K^2)
 +\sup_v\left(\alpha c-\frac12\right)\Expect\int_0^1\norm{v_t}_2^2\,dt
 \le C_\alpha.
\end{equation*}
The constants are uniform in $L,N,\eps$. Monotone convergence as $L\to\infty$ proves \eqref{eq:Rexp}. This argument is not an invocation of an unbounded-functional formula with unverified hypotheses.
\end{proof}

\begin{proof}[Proof of \cref{cor:remainder}: convergence of the remainder]
At $h=0$, \eqref{eq:renormalized-identity} becomes
\begin{equation*}
 R_{N,b}(Y)=\sum_i\log\int M_{t_i}\dx-\frac{bq_N}{2}\ip{Y^{:2:}}1.
\end{equation*}
Since $\ip{Y}1=0$, write
\begin{equation*}
 \int M_{t_i}\dx=1+z_i,\qquad
 z_i=\frac{t_i^2}{2}\ip{Y^{:2:}}1+t_i^3\ip{T_i}1.
\end{equation*}
Uniformly in $i$, $|z_i|\le CK/N$. On the event $CK/N\le1/2$, the elementary bound
$|\log(1+z)-z|\le Cz^2$ gives
\begin{equation}
 |R_{N,b}(Y)|\le C\left(\frac K{\sqrt N}+\frac{K^2}{N}\right).
\end{equation}
The complement has probability tending to zero uniformly in $\eps$, by the uniform second moment of $K$. Therefore $R_{N,b}(Y)\to0$ in probability uniformly in $\eps$. Equation \eqref{eq:Rexp} gives uniform integrability of $e^{R_{N,b}(Y)}$, with an exponent $\alpha>1$. Splitting according to $|R_{N,b}(Y)|\le\delta$ and then using H\"older on the complement proves, in fact,
\begin{equation*}
 \sup_{0<\eps\le1}\Expect|e^{R_{N,b}(Y_{N,b,\eps})}-1|\longrightarrow0.
\end{equation*}
This implies \eqref{eq:Rto1}.
\end{proof}

\begin{lemma}\label{lem:Zregularized}
For every fixed $b<\gamma$,
\begin{equation}\label{eq:Zreg-uniform}
 \sup_{N\ge N_b,\,0<\eps\le1}Z_{N,\eps}(b)<\infty.
\end{equation}
Moreover, the determinant in \eqref{eq:Gaussian-identity} converges as $\eps\downarrow0$ for each $N$, and then as $N\to\infty$ after replacing $q_N$ by $q_2$.
\end{lemma}
\begin{proof}
Write $g_{k,\eps}=e^{-\eps\lambda_k}/\lambda_k$. The spectral gap gives $0\le bq_Ng_{k,\eps}\le1-\kappa$, with $\kappa=1-b/\gamma>0$. Since
\begin{equation*}
 0\le-\log(1-x)-x\le C_\kappa x^2\qquad(0\le x\le1-\kappa),
\end{equation*}
we have
\begin{equation*}
 0\le\log\dettwo(I-bq_NG_\eps)^{-1/2}
 \le C_{b,M,\kappa}\sum_{k\ne0}\lambda_k^{-2}<\infty.
\end{equation*}
The identity \eqref{eq:Gaussian-identity} and \eqref{eq:Rexp} now prove \eqref{eq:Zreg-uniform}. Dominated convergence of the logarithmic products gives the determinant limits.
\end{proof}

\begin{proof}[Completion of the proof of \cref{thm:partition-control}]
For each fixed sufficiently large $N$, the kernels
$G_\eps(x_i-x_j)$ converge to $G(x_i-x_j)$ away from collisions,
a set of full $P_N$ measure. Hence $E_{N,\eps}\to E_N$ almost surely.
Fatou's lemma and \cref{lem:Zregularized} give
$Z_N(b)\le C_b$ for every fixed $b<\gamma$ and sufficiently large $N$.
This proves finiteness and \eqref{eq:uniform-Z} without assuming
monotonicity of the signed interaction.

For later use, if $0<\beta<b<\gamma$, the same bound at $b$ makes
$e^{\beta E_{N,\eps}}$ uniformly integrable as $\eps\downarrow0$
for every such $N$. Consequently
\begin{equation}
 Z_{N,\eps}(\beta)\longrightarrow Z_N(\beta).
\end{equation}
The determinant asymptotics and the Gibbs fluctuation law will be
identified together in \cref{sec:statistics}, using one common change
of measure from the independent reference ensemble.
\end{proof}

\subsection{Exponential-scale bounds below collapse}\label{app:exp-scale}
\begin{proposition}\label{prop:additive-partition}
Assume \eqref{eq:marks} and (B). For every fixed $\beta<b<\gamma$,
\begin{equation}
 \sup_{N\ge N_b,\,0<\eps\le1}\frac1N\log Z_{N,\eps}(b)<\infty,
 \qquad
 \sup_{N\ge N_b}\frac1N\log Z_N(b)<\infty.
\end{equation}
In particular, (P) holds. Neither uniqueness nor homogeneous spectral
stability is assumed.
\end{proposition}

\begin{proof}
We prove (B) $\Rightarrow$ (P) using the \emph{untilted} Gaussian field. This proof is not an invocation of the strict-(H) estimate outside its range.

Fix $\beta<b<\gamma$ as in (B). Let $Y_\eps\sim\mathcal N(0,G_\eps)$, $t_i=\sqrt{b/N}\,\xi_i$, and
\begin{equation*}
 M_{t,\eps}=\exp\{tY_\eps-t^2G_\eps(0)/2\}.
\end{equation*}
By the same Gaussian calculation as \eqref{eq:HS-exact},
\begin{equation}
 Z_{N,\eps}(b)=\Expect e^{\mathcal V_{N,b,\eps}(Y_\eps)},\qquad
 \mathcal V_{N,b,\eps}(Y_\eps+h)
 =\sum_i\log\int M_{t_i,\eps}e^{t_ih}\dx.
\end{equation}
Wick ordering in this subsection is with respect to $G_\eps$, not the tilted covariance. Its kernel satisfies the same uniform logarithmic estimate. The proofs of \cref{lem:Wick-powers,lem:Wick-exp} therefore apply verbatim after deleting the bounded covariance correction. In particular, for sufficiently large $N$,
\begin{equation}
 \norm{M_{t_i,\eps}}_{H^{-s,P}}\le1+|t_i|K_\eps,
 \qquad \sup_\eps\Expect K_\eps^2<\infty.
\end{equation}

Choose $1<p<2$ with $pb<\gamma$, and choose $1<a<p$, $s>0$ as in \eqref{eq:choose-spaces}. The deterministic exponential estimate \eqref{eq:global-exp} and duality give, with $r=\norm{\nabla h}_2$,
\begin{equation*}
 \int M_{t_i,\eps}e^{t_ih}\dx
 \le C(1+|t_i|K_\eps)(1+|t_i|r)
 \left(\int e^{pt_ih}\dx\right)^{1/p}.
\end{equation*}
The estimate is pathwise for every shift. Summing logarithms, using $|\xi_i|\le M$ and \eqref{eq:B}, gives
\begin{align}
 \mathcal V_{N,b,\eps}(Y_\eps+h)
 &\le\frac Np L_{\nu_N}(p\sqrt{b/N}\,h)
   +N\log C+B\sqrt N K_\eps
   +N\log(1+Br/\sqrt N)\nonumber\\
 &\le\frac{pb}{2\gamma}r^2+\frac{NA_\gamma}{p}
   +N\log C+B\sqrt N K_\eps
   +N\log(1+Br/\sqrt N),
\end{align}
where $B=\sqrt bM$. For any $\delta>0$,
\begin{equation*}
 N\log(1+Br/\sqrt N)\le\delta r^2+C_\delta N,
 \qquad B\sqrt N K_\eps\le CN+CK_\eps^2.
\end{equation*}
Choose $\delta$ small enough to obtain
\begin{equation}\label{eq:Vpath}
 \mathcal V_{N,b,\eps}(Y_\eps+h)
 \le cD(h)+C(N+K_\eps^2),\qquad c<\tfrac12.
\end{equation}
All constants are independent of $N,\eps$ once $N$ is sufficiently large.

For $h(v)=G_\eps^{1/2}\int_0^1v_t\,dt$, spectral calculus and Jensen give
\begin{equation*}
 D(h(v))\le\left\|\int_0^1v_t\,dt\right\|_2^2
 \le\int_0^1\norm{v_t}_2^2\,dt.
\end{equation*}
Choose $1<\alpha<1/(2c)$ and apply the bounded BD formula to
$\alpha\min\{\mathcal V_{N,b,\eps}^+,L\}$. The bound \eqref{eq:Vpath} makes the controlled contribution at most
\begin{equation*}
 \alpha c\int_0^1\norm{v_t}_2^2\,dt+\alpha C(N+K_\eps^2).
\end{equation*}
After subtracting the control cost and taking the supremum, its logarithmic exponential moment is at most $C_\alpha N+C_\alpha$. Monotone convergence in $L$ proves the same bound for $e^{\alpha\mathcal V^+}$. In particular
\begin{equation*}
 Z_{N,\eps}(b)\le e^{C_bN}.
\end{equation*}
For each fixed such $N$, the regularized off-diagonal energy converges almost surely to the singular one. Fatou gives $Z_N(b)\le e^{C_bN}$, proving (P). No condition on $I-bq_NG$ was used.
\end{proof}

\addtocontents{toc}{\protect\newpage}
\section{Marked large deviations and macroscopic laws}\label{part:ldp}

\subsection{The free energy and the large deviation principle}
The partition bounds now yield a large-deviation principle for the whole
marked empirical measure. Only an exponential-scale bound with a strict
temperature margin is needed; homogeneous uniqueness and positivity of the
homogeneous Hessian play no role.

Set $K=[-M,M]$, $E=\T^2\times K$, and $\mathcal X=\mathcal P(E)$, with weak convergence. The law of the empirical measure under the Gibbs ensemble is
\begin{equation}
 \Pi_{N,\beta}=(\widehat\rho_N)_\#\mu_{N,\beta}\in\mathcal P(\mathcal X).
\end{equation}
For $\rho\in\mathcal X$, define
\begin{equation}
 \mathsf H_\nu(\rho)=
 \begin{cases}
 \Ent(\rho\mid dx\,\nu(d\xi)),&\rho(\T^2,d\xi)=\nu(d\xi),\\
 +\infty,&\text{otherwise}.
 \end{cases}
\end{equation}
For finite entropy, $\rho(dx,d\xi)=r_\xi(x)\,dx\,\nu(d\xi)$, and $\mathsf H_\nu(\rho)=H_\nu(r)$. Extend $F_{\beta,\nu}$ from \eqref{eq:freeenergy} to $\mathcal X$ by $+\infty$ when $\mathsf H_\nu=+\infty$. The extension is not a convention for subtracting two infinities: the energy is finite on the finite-entropy domain, and the subcritical estimates below force infinite cost at its complement.

\noindent\emph{Energy normalization.}
For the large-deviation scale we use the additional notation
\begin{equation}
 e_N=\frac{E_N}{N}=\frac1{N^2}\sum_{i<j}\xi_i\xi_jG(x_i-x_j),\qquad
 \mathfrak e(\rho)=\frac12\calE_\nu(r),\qquad
 F_{\beta,\nu}(\rho)=\mathsf H_\nu(\rho)-\beta\mathfrak e(\rho).
\end{equation}
Thus the Gibbs exponent is $N\beta e_N=\beta E_N$. The quadratic quantity $\calE_\nu$ in \eqref{eq:w} has \emph{no} factor $1/2$, whereas $\mathfrak e$ does. The singular continuum energy must never be evaluated on an atomic empirical measure without the off-diagonal convention.

\begin{theorem}\label{thm:ldp}
Assume \eqref{eq:marks} and (P). Let
\begin{equation}
 m_{\beta,\nu}=\min_{\rho\in\mathcal X}F_{\beta,\nu}(\rho),\qquad
 I_{\beta,\nu}=F_{\beta,\nu}-m_{\beta,\nu}.
\end{equation}
Then $I_{\beta,\nu}$ is a good rate function and
\begin{equation}
 p_N(\beta):=\frac1N\log Z_N(\beta)\longrightarrow -m_{\beta,\nu}=:p(\beta).
\end{equation}
On the compact space $\mathcal P(\mathcal X)$, with weak convergence,
\begin{equation}\label{eq:entropy-Gamma}
 \Theta\longmapsto\frac1N\Ent(\Theta\mid\Pi_{N,\beta})
 \quad\xrightarrow{\ \Gamma\ }\quad
 \Theta\longmapsto\int_{\mathcal X}I_{\beta,\nu}(\rho)\,\Theta(d\rho).
\end{equation}
Equivalently, $\Pi_{N,\beta}$ satisfies the speed-$N$ large deviation principle: for every Borel $A\subset\mathcal X$,
\begin{align}
 -\inf_{A^\circ}I_{\beta,\nu}
 &\le \liminf_N\frac1N\log\Pi_{N,\beta}(A),\\
 \limsup_N\frac1N\log\Pi_{N,\beta}(A)
 &\le-\inf_{\overline A}I_{\beta,\nu}.
\end{align}
The equivalent Laplace principle is, for every $\Psi\in C(\mathcal X)$,
\begin{equation}\label{eq:laplace-principle}
 -\frac1N\log\int e^{-N\Psi(\rho)}\,\Pi_{N,\beta}(d\rho)
 \longrightarrow\inf_{\rho\in\mathcal X}\{\Psi(\rho)+I_{\beta,\nu}(\rho)\}.
\end{equation}
In particular all these conclusions hold throughout $0<\beta<\bc$ by \cref{thm:subcollapse}.
\end{theorem}

\begin{remark}
The limit in \eqref{eq:entropy-Gamma} is $\int I_{\beta,\nu}\,d\Theta$, not $I_{\beta,\nu}(\int\rho\,d\Theta)$. It is a statement on \emph{laws of marked empirical measures}. Ordinary $\Gamma$-convergence of regularized continuum free energies on $\mathcal X$ does not by itself imply it. The correspondence with the LDP is Mariani's entropy characterization \cite[Theorems~3.3--3.5]{Mariani2018}; related distinctions between levels of free-energy convergence are discussed in \cite{Berman}. Our proof first establishes an unnormalized lifted free-energy limit and then derives the pressure, avoiding circular normalization.
\end{remark}

\subsection{Entropy compactness and exact-mark recovery}\label{app:continuum-tails}
We first control the singular continuum energy on entropy sublevels.
This product-energy estimate will be used in recovery and lower
semicontinuity. It does not concern arbitrary correlated configuration laws.

Let $\ell=1/m$ with integer $m\ge4$, and partition the torus into half-open squares $Q$ of side $\ell$. Put
\begin{equation}
 k_\ell(x,y)=\left(\log\frac\ell{d_{\T^2}(x,y)}\right)_+.
\end{equation}
Only equal or neighboring squares can contribute. Each square has at most nine such neighbors, including itself. If $U_Q,U_R$ are independent uniform points in prescribed squares, then
\begin{equation}\label{eq:cell-moment}
 \Expect e^{a k_\ell(U_Q,U_R)}\le e^{Ca}\qquad(0\le a\le1),
\end{equation}
uniformly in $\ell,Q,R$. Indeed, for fixed $x$,
\begin{equation*}
 \ell^{-2}\int_R e^{k_\ell(x,y)}\,dy
 \le1+\ell^{-2}\int_{d(x,y)<\ell}\frac\ell{d(x,y)}\,dy\le C_0.
\end{equation*}
The last integral is bounded after rescaling. Convexity of $a\mapsto\log\Expect e^{a k_\ell}$ between $0$ and $1$ gives \eqref{eq:cell-moment} with $C=\log C_0$.

\begin{lemma}\label{lem:continuum-tail}
For every probability density $f$ on $\T^2$ with $H(f)=\int f\log f\dx<\infty$, put $p_Q=\int_Qf\dx$. Then
\begin{equation}\label{eq:continuum-tail-bound}
 \iint k_\ell(x,y)f(x)f(y)\dx\,dy
 \le C\left(\max_Qp_Q\right)\bigl(H(f)+1\bigr).
\end{equation}
In particular, for every $L<\infty$ the left side tends to zero as $\ell\downarrow0$, uniformly over $H(f)\le L$.
\end{lemma}
\begin{proof}
If $p_Q>0$, write $\sigma_Q=p_Q^{-1}f\mathbf1_Q\,dx$ and let $u_Q$ denote normalized Lebesgue measure on $Q$. Set $h_Q=\Ent(\sigma_Q\mid u_Q)\ge0$. The entropy chain rule gives
\begin{equation}
 \sum_Qp_Qh_Q
 =H(f)-\sum_Qp_Q\log\frac{p_Q}{\ell^2}\le H(f).
\end{equation}
The finite sum on the right is nonnegative, being a discrete relative entropy. For neighboring squares, the entropy variational inequality and \eqref{eq:cell-moment} with $a=1$ imply
\begin{equation*}
 \iint k_\ell\,d\sigma_Qd\sigma_R\le h_Q+h_R+C.
\end{equation*}
This is also valid when $Q=R$, because the two samples in the product measure are independent. Multiplying by $p_Qp_R$ and summing over neighbors bounds the result by
\begin{equation*}
 18\left(\max_Qp_Q\right)\sum_Qp_Qh_Q
 +9C\max_Qp_Q,
\end{equation*}
which proves \eqref{eq:continuum-tail-bound}.

By contraction to the event $Q$,
\begin{equation*}
 H(f)\ge p_Q\log\frac1{|Q|}-\log2.
\end{equation*}
Indeed this is the binary relative-entropy bound, with binary entropy at most $\log2$ and the complementary contribution $-(1-p_Q)\log(1-|Q|)\ge0$. Consequently
\begin{equation*}
 \max_Qp_Q\le\frac{H(f)+\log2}{\log(1/\ell^2)}.
\end{equation*}
Insert this in \eqref{eq:continuum-tail-bound} to obtain uniform vanishing on every entropy sublevel. Terms with zero mass contribute zero throughout.
\end{proof}

\begin{corollary}\label{cor:energy-entropy-cont}
Suppose $\rho_n\Rightarrow\rho$ and $\sup_n\mathsf H_\nu(\rho_n)<\infty$. Then $\mathsf H_\nu(\rho)<\infty$ and
\begin{equation}\label{eq:marked-energy-cont}
 \mathfrak e(\rho_n)\longrightarrow\mathfrak e(\rho).
\end{equation}
For every finite-entropy marked measure the logarithmic interaction is absolutely integrable.
\end{corollary}
\begin{proof}
The spatial marginal has density $f_n$ with $H(f_n)\le\mathsf H_\nu(\rho_n)$ by entropy contraction. Set $v_n(dx)=\int\xi\,\rho_n(dx,d\xi)$, so
$|v_n|\le Mf_n\,dx$. These are the uncentered vorticity measures;
their centered versions are $w_n=v_n-q_1dx$. Since $G$ annihilates
constants, $\mathfrak e(\rho_n)=\tfrac12\iint G\,dv_n\,dv_n$.
The domination is used for $v_n$, not for $w_n$. Define
\begin{equation}\label{eq:continuous-Gell}
 G_\ell(x,y)=G(x-y)-\frac1{2\pi}k_\ell(x,y).
\end{equation}
This kernel extends continuously across the diagonal: the logarithmic singularities cancel, leaving $-(2\pi)^{-1}\log\ell$ plus the continuous regular part. Away from the diagonal it is continuous as well. For fixed $\ell$, the marked product integral with kernel $\xi\zeta G_\ell(x,y)$ is weakly continuous. The absolute tail is at most
$M^2\iint k_\ell f_nf_n/(4\pi)$, uniformly small by \cref{lem:continuum-tail}. Relative-entropy lower semicontinuity gives the same entropy bound for the limit. First let $n\to\infty$ with $\ell$ fixed and then let $\ell\downarrow0$ to prove \eqref{eq:marked-energy-cont}. The same estimates at one finite-entropy density prove absolute integrability.
\end{proof}

We give one explicit construction, avoiding a separate unproved approximation assumption. It will be used at both $\beta$ and the larger parameter $b$ in (P).

\begin{lemma}\label{lem:quenched-recovery}
Let $\mathsf H_\nu(\rho)<\infty$. There are configuration laws $R_N\ll P_N$ such that
\begin{align}
 (\widehat\rho_N)_\#R_N&\Rightarrow\delta_\rho,\label{eq:recover-law}\\
 \frac1N\Ent(R_N\mid P_N)&\longrightarrow\mathsf H_\nu(\rho),\\
 \Expect_{R_N}e_N&\longrightarrow\mathfrak e(\rho).\label{eq:recover-e}
\end{align}
The laws can be chosen as products of smooth strictly positive spatial densities, one for each prescribed mark.
\end{lemma}
\begin{proof}
Disintegrate $\rho(dx,d\xi)=r_\xi(x)\,dx\,\nu(d\xi)$. Let $P_t=e^{t\Delta}$ and set $r_\xi^t=P_t r_\xi$. For each fixed $t>0$, the positive heat kernel gives deterministic bounds
\begin{equation*}
 0<c_t\le r_\xi^t(x)\le C_t<\infty,
\end{equation*}
uniformly in $\xi,x$, and bounds for all spatial derivatives. Write $\rho^t=r_\xi^t\,dx\,\nu$. The common heat-approximation
argument in Subsection~\ref{par:heat-regularization} gives
$\mathsf H_\nu(\rho^t)\to\mathsf H_\nu(\rho)$ and
$\mathfrak e(\rho^t)\to\mathfrak e(\rho)$ as $t\downarrow0$.

Choose couplings $\pi_N(d\xi,d\zeta)$ of $\nu$ and $\nu_N$ with
$\int|\xi-\zeta|\,d\pi_N=W_1(\nu,\nu_N)\to0$. By disintegration, define
\begin{equation}
 r_{N,\zeta}^t(x)=\int r_\xi^t(x)\,\pi_N(d\xi\mid\zeta),\qquad
 \rho_{N,t}=r_{N,\zeta}^t(x)\,dx\,\nu_N(d\zeta).
\end{equation}
These are normalized densities with the same bounds $c_t,C_t$. Uniform continuity of test functions in the mark variable and the coupling estimate show $\rho_{N,t}\Rightarrow\rho^t$ for fixed $t$. Jensen gives
\begin{equation*}
 \Ent(\rho_{N,t}\mid dx\,\nu_N)\le\mathsf H_\nu(\rho^t).
\end{equation*}
Relative entropy is jointly lower semicontinuous under weak convergence of both arguments (by its continuous-test variational formula). Since $dx\,\nu_N\Rightarrow dx\,\nu$, the reverse limit inequality holds. Thus these entropies converge.

The vorticity densities satisfy the uniform estimate
\begin{equation*}
 \left\|\int\zeta r_{N,\zeta}^t\,\nu_N(d\zeta)
       -\int\xi r_\xi^t\,\nu(d\xi)\right\|_\infty
 \le C_tW_1(\nu_N,\nu).
\end{equation*}
The same holds for the centered densities with $C_t+1$ in place of $C_t$. Hence their quadratic energies converge.

Now set
\begin{equation}
 R_{N,t}=\bigotimes_{i=1}^Nr_{N,\xi_i}^t(x_i)\,dx_i.
\end{equation}
For each bounded test function, the empirical average has variance $O(N^{-1})$, uniformly in the marks. Its expectation is the integral against $\rho_{N,t}$. A countable dense family of tests proves
$(\widehat\rho_N)_\#R_{N,t}\Rightarrow\delta_{\rho^t}$. Entropy additivity gives
\begin{equation*}
 \frac1N\Ent(R_{N,t}\mid P_N)=\Ent(\rho_{N,t}\mid dx\,\nu_N).
\end{equation*}
Independence gives, writing $\mathfrak e(\rho_{N,t})$ for the same centered quadratic formula with marginal $\nu_N$,
\begin{equation*}
 \Expect_{R_{N,t}}e_N
 =\mathfrak e(\rho_{N,t})
 -\frac1{2N^2}\sum_i\xi_i^2\iint G(x-y)r_{N,\xi_i}^t(x)r_{N,\xi_i}^t(y)\dx\,dy.
\end{equation*}
The second term is $O_t(N^{-1})$, since $G\in L^1$ and the densities are bounded. This proves all three limits at fixed $t$ with target $\rho^t$. Choose $t_j\downarrow0$ and then increasing $N_j$ making all fixed-$t_j$ errors at most $1/j$ for $N\ge N_j$. Taking $t=t_{j(N)}$ proves \eqref{eq:recover-law}--\eqref{eq:recover-e}. The mark marginal remains exactly $\nu_N$ at every step.
\end{proof}

\begin{lemma}\label{lem:P-coercive}
Assume (P). Then $F_{b,\nu}(\rho)\ge-C_b$ on the finite-entropy domain, and
\begin{equation}\label{eq:P-coercivity}
 F_{\beta,\nu}(\rho)\ge
 (1-\beta/b)\mathsf H_\nu(\rho)-\beta C_b/b.
\end{equation}
The extension $F_{\beta,\nu}=+\infty$ off that domain is lower semicontinuous, bounded below, and has compact sublevels.
\end{lemma}
\begin{proof}
The Gibbs entropy inequality at $b$, applied to the smooth product recovery laws of \cref{lem:quenched-recovery}, gives
\begin{equation*}
 \frac1N\log Z_N(b)
 \ge b\Expect_{R_N}e_N-\frac1N\Ent(R_N\mid P_N).
\end{equation*}
The energies are integrable under these smooth product laws, so this variational inequality can also be obtained by truncating the energy before passage to the limit. By (P) and recovery, $b\mathfrak e(\rho)-\mathsf H_\nu(\rho)\le C_b$. Use
\begin{equation*}
 F_{\beta,\nu}=(1-\beta/b)\mathsf H_\nu+(\beta/b)F_{b,\nu}
\end{equation*}
to obtain \eqref{eq:P-coercivity}.

For a sequence with bounded $F_{\beta,\nu}$, this estimate bounds the entropies. The mark marginal condition is closed under weak convergence, entropy is lower semicontinuous, and energy is continuous on the resulting entropy sublevel by \cref{cor:energy-entropy-cont}. This proves lower semicontinuity, including at infinite-entropy limits. Compactness of $\mathcal X$ gives compact sublevels and attainment of the minimum.
\end{proof}

\begin{corollary}\label{thm:subcollapse}
Assume \eqref{eq:marks}. For every $0<\beta<\bc$, the extended free energy
$F_{\beta,\nu}$ is bounded below and lower semicontinuous on $\mathcal X$,
with compact sublevel sets. Its minimum is attained, and every minimizer
has the conditional exponential form \eqref{eq:mf-equation}, with a smooth
spatial potential. Moreover,
\begin{equation}\label{eq:chain}
 \beta<\bc\ \Longrightarrow\ \text{(B)}\ \Longrightarrow\ \text{(P)}.
\end{equation}
More precisely, if $\beta<b<\gamma$ in (B), then
\begin{equation}\label{eq:exponential-Z}
 \sup_{N\ge N_b,\,0<\eps\le1}\frac1N\log Z_{N,\eps}(b)<\infty,
 \qquad \sup_{N\ge N_b}\frac1N\log Z_N(b)<\infty.
\end{equation}
No homogeneous uniqueness or spectral stability is required.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:additive-transfer} transfers the strict-subcritical
Ricciardi--Suzuki bound to the empirical intensity laws, giving (B).
The untilted Gaussian argument in Subsection~\ref{app:exp-scale} proves
\eqref{eq:exponential-Z} and hence (P). Lemma~\ref{lem:P-coercive}
then gives lower semicontinuity, coercivity, and attainment on
$\mathcal X$. The minimizing-pair correspondence and
Lemma~\ref{lem:subcritical-min} identify every minimizing conditional
density and give its smooth potential. These are the same variational
and partition arguments used above; no second proof is needed here.
\end{proof}

\subsection{Microscopic collision control}
The argument here is a direct torus proof of the logarithmic quasi-continuity mechanism used in \cite[equation~(20), Lemma~3.3]{BG1999}. In particular, the topology and the off-diagonal convention are explicit, and no bounded-domain adaptation is left implicit.

Put
\begin{equation}
 T_{N,\ell}=\frac1{N^2}\sum_{i<j}k_\ell(x_i,x_j).
\end{equation}
Use the same grid as in Subsection~\ref{app:continuum-tails} and write $n_Q=\#\{i:x_i\in Q\}$. Let
$\mathcal O_{N,\ell,\alpha}=\{\max_Q n_Q\le\alpha N\}$.

\begin{lemma}
There is a universal $C$ such that for every $t>0$, $\alpha>0$ with $20t\alpha<1$, all sufficiently large $N$, and every $\ell=1/m$ with $m\ge4$,
\begin{equation}\label{eq:collision-expmoment}
 \Expect_{P_N}\left[e^{tNT_{N,\ell}}\mathbf1_{\mathcal O_{N,\ell,\alpha}}\right]
 \le e^{Ct\alpha N}.
\end{equation}
Consequently,
\begin{equation}\label{eq:collision-prob}
 P_N(T_{N,\ell}>\delta,\mathcal O_{N,\ell,\alpha})
 \le\exp\{-N(t\delta-Ct\alpha)\}.
\end{equation}
\end{lemma}
\begin{proof}
Condition on the square containing each labeled point. Under this conditioning the positions remain independent, each uniform in its prescribed square. Form a simple graph on the labels, joining two labels whenever their assigned squares are equal or neighbors. All nonzero $k_\ell$ terms are edges of this graph. On $\mathcal O_{N,\ell,\alpha}$, its maximum degree is at most $9\alpha N$ and its number of edges is at most $(9/2)\alpha N^2$.

A greedy edge coloring uses at most $2\Delta-1$ colors for a graph of maximum degree $\Delta\ge1$: when an edge is colored, at most $2\Delta-2$ colors are forbidden by its incident edges. Hence the edge set is the union of $q\le18\alpha N+1$ matchings. If there are no edges, the assertion is immediate. Let $\mathcal M_1,\ldots,\mathcal M_q$ be those matchings. H\"older's inequality gives
\begin{equation*}
 \Expect\exp\left\{\frac tN\sum_{e}k_\ell(e)\right\}
 \le\prod_{j=1}^q
 \left(\Expect\exp\left\{\frac{qt}{N}\sum_{e\in\mathcal M_j}k_\ell(e)\right\}\right)^{1/q},
\end{equation*}
where expectations are conditional on the square assignments. Edges within one matching use disjoint labels and are therefore independent. For large $N$, $qt/N\le1$ by the assumed margin, so \eqref{eq:cell-moment} bounds the right side by
\begin{equation*}
 \exp\{Ct|\mathcal E_{\rm graph}|/N\}\le e^{Ct\alpha N}.
\end{equation*}
This bound is uniform over all admissible assignments. Summing with their conditional probabilities proves \eqref{eq:collision-expmoment}, without a combinatorial factor for the number of assignments. Markov's inequality proves \eqref{eq:collision-prob}.
\end{proof}

\begin{lemma}\label{lem:QC}
Let $d$ be any metric inducing weak convergence on $\mathcal X$. For each $\rho$ with $\mathsf H_\nu(\rho)<\infty$ and each $\delta>0$,
\begin{equation*}\tag{QC}\label{eq:QC}
 \lim_{r\downarrow0}\limsup_{N\to\infty}\frac1N\log
 P_N\bigl(d(\widehat\rho_N,\rho)<r,
          |e_N-\mathfrak e(\rho)|>\delta\bigr)=-\infty.
\end{equation*}
\end{lemma}
\begin{proof}
The spatial marginal $f\,dx$ of $\rho$ is absolutely continuous. Given $\alpha>0$, choose the grid fine enough that $\max_Q\int_Qf\dx<\alpha/2$. Every boundary has zero limiting mass. Therefore there is a weak neighborhood of $\rho$ such that empirical measures in that neighborhood have $n_Q/N\le\alpha$ for every square.

Let $G_\ell$ be the continuous truncated kernel \eqref{eq:continuous-Gell}. The corresponding discrete energy satisfies
\begin{equation}\label{eq:truncated-empirical}
 e_{N,\ell}=\mathfrak e_\ell(\widehat\rho_N)
 -\frac1{2N^2}\sum_i\xi_i^2G_\ell(0),
\end{equation}
where $\mathfrak e_\ell(\sigma)=\tfrac12\iint\xi\zeta G_\ell(x,y)\,d\sigma\,d\sigma$ is weakly continuous. The diagonal correction is $O_\ell(N^{-1})$. Moreover
\begin{equation*}
 |e_N-e_{N,\ell}|\le\frac{M^2}{2\pi}T_{N,\ell},
 \qquad \mathfrak e_\ell(\rho)\longrightarrow\mathfrak e(\rho)
\end{equation*}
by \cref{lem:continuum-tail}.

Fix a requested exponential rate $L<\infty$. Choose $t$ large enough that $t\delta'$ exceeds $2L$, where $\delta'>0$ is $\pi\delta/(2M^2)$. Then choose $\alpha$ small enough that $20t\alpha<1$ and $Ct\alpha<L$. Take $\ell$ sufficiently small for the occupancy and continuum-tail requirements, and finally shrink the weak neighborhood so that the continuous truncated energies differ by less than $\delta/4$. Choose the continuum tail smaller than $\delta/4$ as well. For large $N$, \eqref{eq:truncated-empirical} also makes the diagonal error less than $\delta/4$. The event in \eqref{eq:QC} is then contained in $\{T_{N,\ell}>\delta',\mathcal O_{N,\ell,\alpha}\}$. Equation \eqref{eq:collision-prob} bounds its limsup logarithmic probability by $-L$. Since $L$ is arbitrary, \eqref{eq:QC} follows. The signs of the marks were used only through $|\xi_i\xi_j|\le M^2$.
\end{proof}

\subsection{Lifted free energies and pressure}

Let $X$ be compact metric, $a_N\to\infty$, and $Q_N\in\mathcal P(X)$. For a lower semicontinuous $I:X\to[0,\infty]$, Mariani \cite[Theorems~3.3--3.5]{Mariani2018} identifies the LDP with the entropy variational limits. In this compact case,
\begin{equation}\label{eq:Mariani-input}
 Q_N\text{ satisfies the speed-}a_N\text{ LDP with rate }I
 \quad\Longleftrightarrow\quad
 a_N^{-1}\Ent(\,\cdot\mid Q_N)\xrightarrow{\Gamma}
 \left[\Theta\mapsto\int_X I\,d\Theta\right]
\end{equation}
on $\mathcal P(X)$. The lower probability bound corresponds to entropy recovery (it is enough to recover Dirac laws, then mix); the weak upper probability bound corresponds to the entropy $\Gamma$-liminf. Compactness supplies exponential tightness and hence the full upper bound. We apply this with $X=\mathcal X=\mathcal P(\T^2\times K)$, not with $X=\T^2\times K$. The $\Gamma$-convergence is established below; \eqref{eq:Mariani-input} is used only to identify it with the LDP.

We prove \cref{thm:ldp} under (P), deriving the normalization rather than assuming it. Set
\begin{equation}
 W_N(A)=\Expect_{P_N}\left[e^{N\beta e_N}\mathbf1_{\{\widehat\rho_N\in A\}}\right],
 \qquad W_N(\mathcal X)=Z_N(\beta),
\end{equation}
and define
\begin{equation}
 \mathscr F_N(\Theta)=\frac1N\Ent(\Theta\mid\Pi_{N,\beta})-p_N(\beta).
\end{equation}
This uses ordinary relative entropy with a probability reference and subtracts a finite constant. There is no ambiguous convention for entropy relative to an unnormalized measure. Jensen gives $Z_N(\beta)\ge1$ since $\Expect_{P_N}e_N=0$, while H\"older and (P) give $p_N(\beta)\le\beta C_b/b$. Thus $\mathscr F_N$ is bounded below uniformly in $N$.

For $V\in C(E)$, independence gives
\begin{equation}
 \Lambda_N(V):=\frac1N\log\Expect_{P_N}e^{N\langle V,\widehat\rho_N\rangle}
 =\int\log\int e^{V(x,\xi)}\dx\,\nu_N(d\xi)
 \longrightarrow\Lambda_\nu(V).
\end{equation}
The integrand is continuous in $\xi$. Its convex dual is
\begin{equation}
 \sup_{V\in C(E)}\{\langle V,\rho\rangle-\Lambda_\nu(V)\}
 =\mathsf H_\nu(\rho).
\end{equation}
For the correct mark marginal, the upper bound follows by applying the entropy inequality separately for each mark. The reverse follows from the ordinary joint entropy variational formula and
$\Lambda_\nu(V)\le\log\int e^V\,dx\,\nu$ by Jensen. For a wrong mark marginal, tests depending only on $\xi$ and multiplication by arbitrary constants make the supremum infinite.

Exponential Chebyshev, followed by continuity of $\langle V,\cdot\rangle$ and the supremum over $V$, gives
\begin{equation}\label{eq:reference-local-upper}
 \lim_{r\downarrow0}\limsup_N\frac1N\log
 P_N(d(\widehat\rho_N,\rho)<r)\le-\mathsf H_\nu(\rho).
\end{equation}
No reference LDP is assumed here. Its lower bound could also be obtained from the product recovery construction, but only this local upper bound is needed for the following $\Gamma$-liminf.

If $\mathsf H_\nu(\rho)<\infty$, split a small ball into the good event $|e_N-\mathfrak e(\rho)|\le\delta$ and its complement $A_N$. On the good part the weight is at most $e^{N\beta(\mathfrak e(\rho)+\delta)}$. On the bad part, H\"older gives
\begin{equation}\label{eq:Holder-bad-LDP}
 \Expect_{P_N}[e^{N\beta e_N}\mathbf1_{A_N}]
 \le Z_N(b)^{\beta/b}P_N(A_N)^{1-\beta/b}
 \le e^{C_b\beta N/b}P_N(A_N)^{1-\beta/b}.
\end{equation}
By \cref{lem:QC}, its local rate is $-\infty$. Equations \eqref{eq:reference-local-upper} and \eqref{eq:Holder-bad-LDP}, followed by $\delta\downarrow0$, give
\begin{equation}\label{eq:weighted-local-upper}
 \lim_{r\downarrow0}\limsup_N\frac1N\log W_N(B_r(\rho))
 \le-F_{\beta,\nu}(\rho).
\end{equation}
If $\mathsf H_\nu(\rho)=\infty$, apply H\"older to the whole ball and use \eqref{eq:reference-local-upper}; the resulting bound is $-\infty$. This also handles wrong mark marginals.

\noindent\emph{The $\Gamma$-liminf.}
Let $f\in C(\mathcal X)$ satisfy $f\le F_{\beta,\nu}$. For any $\delta>0$ and each center $\rho$ of finite $F_{\beta,\nu}$, \eqref{eq:weighted-local-upper} and continuity of $f$ provide a small neighborhood on which $f\le f(\rho)+\delta$ and whose eventual logarithmic $W_N$ mass is at most $-F_{\beta,\nu}(\rho)+\delta$. At a center of infinite $F$, use any finite rate exceeding $\|f\|_\infty+1$. Compactness of $\mathcal X$ gives a finite subcover. Summing the integrals over it yields
\begin{equation}
 \limsup_N\frac1N\log\int e^{Nf}\,dW_N\le0,
\end{equation}
after $\delta\downarrow0$.

For $\Theta_N\Rightarrow\Theta$, the entropy variational inequality gives
\begin{equation*}
 \mathscr F_N(\Theta_N)\ge
 \int f\,d\Theta_N-\frac1N\log\int e^{Nf}\,dW_N.
\end{equation*}
Consequently $\liminf_N\mathscr F_N(\Theta_N)\ge\int f\,d\Theta$. By \cref{lem:P-coercive}, $F_{\beta,\nu}$ is lower semicontinuous and bounded below, so on the compact metric space it is the increasing pointwise limit of continuous minorants. Monotone convergence after shifting by a constant proves
\begin{equation}\label{eq:Gamma-liminf-full}
 \liminf_N\mathscr F_N(\Theta_N)\ge
 \int F_{\beta,\nu}(\rho)\,\Theta(d\rho).
\end{equation}

\noindent\emph{The $\Gamma$-limsup at Dirac laws and mixtures.}
Take $\rho$ with finite $F_{\beta,\nu}$ and product recovery laws $R_N$ from \cref{lem:quenched-recovery}. At each $N$, their smooth densities make the microscopic logarithmic energy integrable. The Gibbs identity and contraction of relative entropy under $\widehat\rho_N$ imply
\begin{align}
 \mathscr F_N((\widehat\rho_N)_\#R_N)
 &\le\frac1N\Ent(R_N\mid\mu_{N,\beta})-p_N(\beta)\nonumber\\
 &=\frac1N\Ent(R_N\mid P_N)-\beta\Expect_{R_N}e_N.
\end{align}
The right side converges to $F_{\beta,\nu}(\rho)$, while the empirical law tends to $\delta_\rho$. This proves recovery at every Dirac law of finite cost. At infinite cost, the upper-bound requirement is vacuous and any convergent sequence suffices.

For a finitely supported law $\Theta=\sum_j a_j\delta_{\rho_j}$ of finite cost, mix the corresponding empirical recovery laws with the same weights. Convexity of relative entropy gives the required upper bound $\sum_j a_jF_{\beta,\nu}(\rho_j)$. For arbitrary $\Theta$ with finite $\int F\,d\Theta$, partition the compact space into finitely many sets of diameter tending to zero, and in each positive-mass cell choose a finite-cost point with $F$ no larger than the conditional average plus a vanishing error. The resulting finitely supported laws converge weakly to $\Theta$ and have limsup costs at most $\int F\,d\Theta$. A second diagonal choice over $N$ yields
\begin{equation}\label{eq:Gamma-limsup-full}
 (\Gamma\hbox{-}\limsup_N\mathscr F_N)(\Theta)
 \le\int F_{\beta,\nu}\,d\Theta.
\end{equation}
For infinite integral the assertion is again vacuous. Equations \eqref{eq:Gamma-liminf-full}--\eqref{eq:Gamma-limsup-full} prove
\begin{equation}\label{eq:unnormalized-Gamma}
 \mathscr F_N\xrightarrow{\Gamma}
 \mathscr F(\Theta):=\int F_{\beta,\nu}\,d\Theta.
\end{equation}

\noindent\emph{Pressure and normalization.}
The minimum of $\mathscr F_N$ is $-p_N(\beta)$, attained at $\Pi_{N,\beta}$. Compactness of $\mathcal P(\mathcal X)$ makes this family equicoercive. The lower bound along minimizers and a recovery sequence at a minimizer of $\mathscr F$ therefore give convergence of minima:
\begin{equation*}
 -p_N(\beta)\longrightarrow
 \min_\Theta\int F_{\beta,\nu}\,d\Theta
 =\min_\rho F_{\beta,\nu}(\rho)=m_{\beta,\nu}.
\end{equation*}
Adding the convergent constants $p_N(\beta)$ to \eqref{eq:unnormalized-Gamma} proves \eqref{eq:entropy-Gamma}. Mariani's entropy characterization \eqref{eq:Mariani-input} gives the full LDP, because $\mathcal X$ is compact. The Laplace principle follows by the compact-space Laplace--Varadhan equivalence. This completes the proof of \cref{thm:ldp} without assuming the pressure limit in advance.

\noindent\emph{Why microscopic entropy alone is insufficient.}
Take all marks equal to one. Let $C_N$ be the product of uniform laws on a fixed ball of radius $e^{-N}$, and set
\begin{equation*}
 Q_N=(1-N^{-1})P_N+N^{-1}C_N.
\end{equation*}
Then $(\widehat\rho_N)_\#Q_N\Rightarrow\delta_{dx\otimes\delta_1}$, because the exceptional component has probability $N^{-1}$. Convexity gives
\begin{equation*}
 \Ent(Q_N\mid P_N)\le N^{-1}\Ent(C_N\mid P_N)=2N+O(1).
\end{equation*}
But scaling the logarithmic kernel gives $\Expect_{C_N}G(x_i-x_j)=N/(2\pi)+O(1)$, and therefore
\begin{equation*}
 \Expect_{Q_N}e_N
 =\frac1N\frac{N(N-1)}{2N^2}
 \left(\frac N{2\pi}+O(1)\right)\longrightarrow\frac1{4\pi},
\end{equation*}
whereas the continuum energy of the weak limiting profile is zero. Thus a direct passage of the mean energy under arbitrary entropy-bounded configuration laws would be invalid. The local singular estimate and the strict margin $b>\beta$ in \eqref{eq:Holder-bad-LDP} avoid precisely this defect.

\subsection{Equilibrium mixtures and the balanced empirical law}
The LDP identifies the equilibrium set. Its distribution within that set
requires more information whenever several phases coexist.

\begin{corollary}\label{cor:ldp-chaos}
Let $\mathcal M_\beta=\operatorname*{argmin}F_{\beta,\nu}$. For every open neighborhood $U$ of $\mathcal M_\beta$,
\begin{equation}\label{eq:concentration-set}
 \limsup_N\frac1N\log\Pi_{N,\beta}(U^c)
 \le-\inf_{U^c}I_{\beta,\nu}<0
\end{equation}
when $U^c\ne\varnothing$ and the infimum is finite, with the evident superexponential interpretation if it is infinite. Every subsequential weak limit $\Pi$ of $\Pi_{N,\beta}$ is supported on $\mathcal M_\beta$.

For $k$ uniformly sampled distinct labels, the corresponding marked marginal converges along that subsequence to
\begin{equation}\label{eq:mixture-chaos}
 \int_{\mathcal M_\beta}\rho^{\otimes k}\,\Pi(d\rho).
\end{equation}
If the minimizer is unique, this is ordinary marked propagation of chaos. In general it is a mixture of product laws, and the LDP does not determine the mixing weights. More precisely, fix $\rho_*\in\mathcal M_\beta$, let $d$ metrize
weak convergence, and let $\Phi\in C(E^k)$. If $Y_{N,1},\ldots,Y_{N,k}$
are the uniformly sampled distinct marked labels, then
\begin{equation}\label{eq:phase-conditioned-chaos}
 \lim_{r\downarrow0}\limsup_{N\to\infty}
 \left|\Expect_{\mu_{N,\beta}}\left[
 \Phi(Y_{N,1},\ldots,Y_{N,k})\mid d(\widehat\rho_N,\rho_*)<r\right]
 -\int\Phi\,d\rho_*^{\otimes k}\right|=0.
\end{equation}
The conditioning events have positive probability for every sufficiently
large $N$. No convergence for a fixed radius, and no unconditioned phase
weight, is asserted.
\end{corollary}

\begin{proof}[Proof of \cref{cor:ldp-chaos}]
The good rate has zero set $\mathcal M_\beta$. On the compact closed complement of an open neighborhood of that set, lower semicontinuity gives a strictly positive minimum, unless the cost is infinite. The LDP upper bound proves \eqref{eq:concentration-set}. It also implies that every subsequential empirical-law limit is supported on $\mathcal M_\beta$.

Given a marked configuration, sampling $k$ labels with replacement has conditional law $\widehat\rho_N^{\otimes k}$. The probability of a repeated label is at most $k(k-1)/(2N)$. The map $\rho\mapsto\rho^{\otimes k}$ is weakly continuous on the compact space, so convergence of the empirical laws gives \eqref{eq:mixture-chaos}. With a unique minimizer the mixing law is its Dirac mass. For a fixed ball around $\rho_*$, the LDP lower bound and
$I(\rho_*)=0$ show that its probability has zero exponential rate and
is eventually positive. Conditional sampling differs from
$\widehat\rho_N^{\otimes k}$ by at most $k(k-1)/(2N)$ in total variation.
Consequently the absolute difference in \eqref{eq:phase-conditioned-chaos}
is bounded by
\begin{equation*}
 \sup_{d(\rho,\rho_*)<r}
 \left|\int\Phi\,d\rho^{\otimes k}-\int\Phi\,d\rho_*^{\otimes k}\right|
 +\frac{k(k-1)}N\|\Phi\|_\infty.
\end{equation*}
Continuity on the compact empirical-measure space proves the stated
double-limit conclusion without a fixed-radius convergence assumption.
\end{proof}

\noindent\emph{Contraction to signed vorticity.}
The continuous map $T\rho=\int_K\xi\,\rho(\cdot,d\xi)$ gives a contracted LDP for the empirical signed vorticity, in the weak topology on signed measures with total variation at most $M$, with rate
\begin{equation}\label{eq:vorticity-rate}
 I^{\rm vort}_{\beta,\nu}(w)=\inf\{I_{\beta,\nu}(\rho):T\rho=w\}.
\end{equation}
The marked LDP contains more information: cancellation in $T\rho$ can hide different distributions of positive and negative species. The LDP is an equilibrium result, not a theorem about dynamical transition times, and does not imply a CLT at a degenerate minimum.

The contraction statement \eqref{eq:vorticity-rate} follows because $(x,\xi)\mapsto\xi\varphi(x)$ is continuous for every continuous spatial test $\varphi$. The image lies in a weakly compact set of signed measures with uniformly bounded total variation. Applying the LDP to preimages of closed and open sets, or the compact-space contraction principle, yields the displayed infimum rate.

The LDP adds a probabilistic interpretation of the threshold comparison but does not calculate the minimizing set. Throughout the subcollapse interval,
\begin{equation}\label{eq:pressure-threshold}
 p(\beta)=\begin{cases}0,&\beta\le\bh,\\>0,&\bh<\beta<\bc.\end{cases}
\end{equation}
For $\rho_0=dx\,\nu(d\xi)$,
\begin{equation}\label{eq:homogeneous-cost}
 I_{\beta,\nu}(\rho_0)=p(\beta).
\end{equation}
Thus, between a genuine phase transition and homogeneous spectral instability, the homogeneous profile can have a strictly positive Hessian and still have strictly positive equilibrium large-deviation cost. At coexistence all minimizers have zero rate, but their relative probabilities can differ on subexponential scales. Linear-source logarithmic moment-generating functions alone may recover only a convex envelope; \eqref{eq:laplace-principle} retains the full, possibly nonconvex rate.

To prove \eqref{eq:pressure-threshold}, use the entropy--energy characterization of $\bh$: $F_{\beta,\nu}\ge0$ for $\beta\le\bh$, and the homogeneous state has value zero. For $\beta>\bh$, the defining quotient supplies a state of negative free energy. Within the subcollapse interval pressure convergence therefore gives exactly \eqref{eq:pressure-threshold}. Since $F_{\beta,\nu}(\rho_0)=0$, its rate is $-m_{\beta,\nu}=p(\beta)$, proving \eqref{eq:homogeneous-cost}. Convexity of $p$ also follows directly from $p(\beta)=\sup_\rho\{\beta\mathfrak e(\rho)-\mathsf H_\nu(\rho)\}$.

Neither the LDP nor the entropy $\Gamma$-limit determines coexistence weights. For example, the two-atom laws $(1-e^{-\sqrt N})\delta_{\rho_1}+e^{-\sqrt N}\delta_{\rho_2}$ have zero speed-$N$ rate at both points, but converge weakly to $\delta_{\rho_1}$. This simple example explains why zero exponential cost is weaker than a positive limiting phase weight.

For $N=2n$, prescribe $n$ signs $+1$ and $n$ signs $-1$, write their
positions as $y_1,\ldots,y_n$ and $z_1,\ldots,z_n$, and put
\begin{equation*}
 L_n^+=\frac1n\sum_i\delta_{y_i},\qquad
 L_n^-=\frac1n\sum_i\delta_{z_i},\qquad
 \mathfrak q_N=\tfrac12(L_n^+-L_n^-),\qquad\omega_N^\pm=\sqrt N\mathfrak q_N.
\end{equation*}
Write $H_N^\pm=\sum_{i<j}\sigma_i\sigma_jG(X_i-X_j)$,
$Z_N^\pm(\beta)=\int e^{\beta H_N^\pm/N}\,dX^N$, and
$\nu^\pm_{N,\beta}$ for the corresponding Gibbs law.
\begin{corollary}\label{mf:thm:ldp}
For $0<\beta<16\pi$,
\begin{equation}
 \lim_{N=2n\to\infty}\frac1N\log Z_N^\pm(\beta)=p(\beta).
\end{equation}
The empirical pair has a speed-$N$ LDP with good rate
\begin{equation}
 I_\beta(\rho_+,\rho_-)=\A_\beta(\rho_+,\rho_-)+p(\beta).
\end{equation}
For every weak neighborhood $\mathcal V$ of $\M_\beta$, some
$c_\mathcal V>0$ satisfies
\begin{equation}\label{mf:eq:localization}
 \nu^\pm_{N,\beta}((L_n^+,L_n^-)\notin\mathcal V)
 \le e^{-c_\mathcal V N}
\end{equation}
for all sufficiently large even $N$.
\end{corollary}
\begin{proof}
The map
$(\rho_+,\rho_-)\mapsto\tfrac12\rho_+\otimes\delta_1+
\tfrac12\rho_-\otimes\delta_{-1}$ is a homeomorphism onto the
marked measures with the prescribed balanced marginal. Under this
map $F_{\beta,\nu}=\A_\beta$ and $\bc=16\pi$.
The assertions are exactly the specialization of Theorem~\ref{thm:ldp}
and its equilibrium-set concentration consequence.
\end{proof}

The elementary finiteness estimate is worth recording separately. If $G\ge-B$, then
\begin{equation*}
Z_{2n}^\pm(\beta)\le e^{\beta Bn/2}Z_n(\beta/2)^2<\infty
\quad(\beta<16\pi).
\end{equation*}
For $n\ge2$, collapse the positive particles at one scale while keeping the negative particles separated. The relative radial integral is proportional, up to nonsingular factors, to
\begin{equation*}
\int_0^\varepsilon r^{2(n-1)-1-\beta(n-1)/(8\pi)}\,dr.
\end{equation*}
It diverges for $\beta\ge16\pi$. This is the collapse threshold, not the symmetry-breaking transition.

\begin{corollary}\label{mf:cor:orbit}
For $0<\beta\le4\pi^2$, $(L_n^+,L_n^-)$ converges in probability to
$(dx,dx)$. For $4\pi^2<\beta<16\pi$, it converges in distribution to
\begin{equation*}
 (\rho_{+,\beta}(\,\cdot-a)dx,\rho_{-,\beta}(\,\cdot-a)dx),
 \qquad a\sim\operatorname{Haar}(\T^2),
\end{equation*}
where $\rho_{\pm,\beta}=e^{\pm U_{m_\beta}}/A_{m_\beta}$.
\end{corollary}
\begin{proof}
The large-deviation principle concentrates every subsequential law on
the minimizing set. Below and at $4\pi^2$ that set is a singleton.
Above $4\pi^2$ it is one free translation orbit by
Theorem~\ref{ell:thm:main}. Every subsequential law is invariant under
translations, and the unique invariant probability on a compact
transitive orbit is the pushforward of Haar probability. Compactness
of the empirical-measure space therefore gives full-sequence
convergence.
\end{proof}
For fixed numbers $k,\ell$ of observed positive and negative labels,
the corresponding marginals converge to the mixture of
$\rho_+^{\otimes k}\otimes\rho_-^{\otimes\ell}$ under this orbit law.
Indeed, sampling distinct labels differs from independent sampling
from the empirical measures by at most $O((k^2+\ell^2)/n)$.
In the supercritical interval the original field $\omega_N^\pm$ is
not tight: the compact family of nonzero charges
$\frac12(\rho_{+,\beta}(\cdot-a)-\rho_{-,\beta}(\cdot-a))$ is
uniformly separated from zero by finitely many smooth tests, and
\eqref{mf:eq:localization} makes the squared norm of the corresponding
finite-dimensional projection of $\omega_N^\pm$ at least $cN$ with
probability tending to one exponentially.

\section{Homogeneous statistics and the common Gaussian limit}\label{part:statistics}

\subsection{Partition asymptotics and Gaussian limits}\label{sec:statistics}
The partition bound is the only model-specific input in the following
change of measure. The cluster argument provides it for one species,
and \cref{thm:partition-control} provides it for arbitrary bounded
strengths under (H). We first state the consequences under (H), then
give the common independent-reference argument. All finite-particle
assertions concern sufficiently large $N$; an exceptional finite initial
segment is allowed for a general triangular array of strengths.

\begin{theorem}\label{thm:partition}
Assume \eqref{eq:marks} and (H). At the chosen $0<\beta<\gamma$,
\begin{equation}\label{eq:partition-limit}
 Z_N(\beta)\longrightarrow
 Z_\infty(\beta):=\dettwo(I-\beta q_2G)^{-1/2},
 \qquad \frac1N\log Z_N(\beta)\longrightarrow0.
\end{equation}
If $\beta<b<\gamma$ and $p=b/\beta$, then
\begin{equation}\label{eq:Lp-density}
 \sup_{N\ge N_b}\Expect_{P_N}\left(\frac{d\mu_{N,\beta}}{dP_N}\right)^p<\infty.
\end{equation}
In particular $\Ent(\mu_{N,\beta}\mid P_N)$ is uniformly bounded, and its value divided by $N$ tends to zero.
\end{theorem}

\begin{theorem}\label{thm:clt}
Under the same hypotheses, for every $s>1$, under $\mu_{N,\beta}$,
\begin{equation}\label{eq:CLT}
 \eta_N\Rightarrow\eta_\beta\quad\text{in }H^{-s}_0(\T^2),\qquad
 \eta_\beta\sim\mathcal N(0,C_\beta),\qquad
 C_\beta=q_2(I-\beta q_2G)^{-1}.
\end{equation}
The covariance acts on mean-zero spatial test functions. Explicitly,
\begin{equation}\label{eq:CLT-cov}
 \Expect\ip{\eta_\beta}{\varphi}\ip{\eta_\beta}{\psi}
 =q_2\ip{\varphi}{(I-\beta q_2G)^{-1}\psi}.
\end{equation}
No convergence rate for $\nu_N\Rightarrow\nu$ is required with the centering in \eqref{eq:empirical}. If $q_2=1$, the covariance is $(I-\beta G)^{-1}$.
\end{theorem}

\noindent\emph{Interpretation.}
The mean vorticity may be nonzero, but it is spatially constant in the homogeneous phase. Signed cancellations alone would not establish species-wise chaos; this is why \cref{thm:chaos} treats the full marked empirical measure. The auxiliary Gaussian field used in the partition representation has covariance asymptotic to $G$, whereas the limiting vorticity has covariance asymptotic to the identity. These two Gaussian fields must not be confused.

\begin{lemma}\label{lem:reference-limit}
The following two independent-reference limits hold, jointly with every
fixed finite collection of empirical test-function coordinates.

\smallskip
\noindent\emph{Weighted homogeneous reference.}
Under $P_N=dx^{\otimes N}$ and \eqref{eq:marks}, for every $s>1$,
\begin{equation}
 (\eta_N,E_N)\Rightarrow
 \left(\sqrt{q_2}W_0,\frac{q_2}{2}\sum_{j=1}^\infty
 g_j(Z_j^2-1)\right)
 \quad\text{in }H^{-s}_0(\T^2)\times\R.
\end{equation}
Here $(e_j)$ is a real orthonormal Laplacian eigenbasis of $L^2_0$,
$g_j=\lambda_j^{-1}$, the $Z_j$ are independent standard real normal
variables, and $W_0=\sum_jZ_je_j$. The energy series converges in
$L^2$ and is denoted by $\frac{q_2}{2}\wick{\ip{W_0}{GW_0}}$.

\smallskip
\noindent\emph{Fixed-species reference.}
Let $\Sigma$ be a fixed finite set of types, let $n_{N,\sigma}/N\to
p_\sigma>0$ with $\sum_\sigma p_\sigma=1$, and prescribe exactly
$n_{N,\sigma}$ independent positions with law
$\mu_\sigma(dx)=\rho_\sigma(x)dx$, where $\rho_\sigma$ is smooth
and strictly positive. Set
\begin{equation*}
 \mathcal H=\bigoplus_{\sigma\in\Sigma}L^2_0(\mu_\sigma),
 \qquad
 \ip{f}{g}_{\mathcal H}
 =\sum_\sigma p_\sigma\int f_\sigma g_\sigma\,d\mu_\sigma.
\end{equation*}
Let $K_{\sigma\tau}(x,y)=K_{\tau\sigma}(y,x)$ be square-integrable
and separately canonical, that is,
$\int K_{\sigma\tau}(x,y)\mu_\tau(dy)=0$ for every type pair and
almost every $x$. Its self-adjoint Hilbert--Schmidt operator is
\begin{equation*}
 (T_Kf)_\sigma(x)=\sum_\tau p_\tau
 \int K_{\sigma\tau}(x,y)f_\tau(y)\,\mu_\tau(dy).
\end{equation*}
Define the species fluctuation measures by their exact finite populations,
\begin{equation*}
 \zeta_N^\sigma=\frac1{\sqrt N}
 \left(\sum_{\sigma_i=\sigma}\delta_{X_i}-n_{N,\sigma}\mu_\sigma\right).
\end{equation*}
Thus each component has zero mass. Centering by $Np_\sigma\mu_\sigma$
would require an additional rate for $n_{N,\sigma}/N\to p_\sigma$ and
is not used. For separately centered test functions put
\begin{equation}
 W_N(f)=\sum_\sigma\zeta_N^\sigma(f_\sigma)
 =\frac1{\sqrt N}\sum_i f_{\sigma_i}(X_i),\qquad
 U_N(K)=\frac1N\sum_{i<j}K_{\sigma_i\sigma_j}(X_i,X_j).
\end{equation}
Then
\begin{equation}
 (W_N,U_N(K))\Longrightarrow
 \left(W,\frac12I_2(T_K)\right),
\end{equation}
where $W$ is isonormal over $\mathcal H$. The first component is
interpreted as the species empirical fluctuation distributions in
$H^{-s}(\T^2)^{\Sigma}$. For a self-adjoint Hilbert--Schmidt operator
$B$ on the reference Hilbert space,
$I_2(B)=\sum_j b_j(W(v_j)^2-1)$ in a real orthonormal eigenbasis;
this series converges in $L^2$.
\end{lemma}
\begin{proof}
Both assertions follow from the same finite-rank identity and
canonical-kernel approximation. First consider a fixed finite set of
smooth centered test functions. In the homogeneous case their
coordinates are weighted sums
\begin{equation*}
 S_{N,j}=\ip{\eta_N}{e_j}
 =\frac1{\sqrt N}\sum_i\xi_i e_j(x_i),
\end{equation*}
whose independent summands are bounded by a constant times $N^{-1/2}$,
with zero means and covariance $q_NI\to q_2I$. In the fixed-species
case the same triangular-array central limit theorem applies to
$N^{-1/2}f_{\sigma_i}(X_i)$, with limiting covariance
$\sum_\sigma p_\sigma\int f_\sigma g_\sigma\,d\mu_\sigma$.
Smooth separately centered functions are dense in $\mathcal H$;
approximation in $L^2$ therefore includes any fixed collection of
$\mathcal H$ coordinates.

The distribution-valued empirical fields are tight. For the weighted
homogeneous field the exact bound is
\begin{equation*}
 \Expect_{P_N}\sum_{j>m}(1+\lambda_j)^{-s}|S_{N,j}|^2
 =q_N\sum_{j>m}(1+\lambda_j)^{-s}\longrightarrow0
\end{equation*}
uniformly in $N$, since $s>1$. For a species fluctuation
$N^{-1/2}\sum_{\sigma_i=\sigma}(\delta_{X_i}-\mu_\sigma)$,
its Fourier-coordinate variance is at most
$C n_{N,\sigma}/N$, since the reference density is bounded.
The corresponding $H^{-s}$ tail is therefore bounded by the same
summable Fourier tail, uniformly in $N$. The finite collection of
species causes no further tightness issue. These estimates combine
with finite-dimensional convergence to give the asserted
Hilbert-space convergence.

For the finite-rank energy step, choose symmetric approximants whose
ranges are spanned by finitely many smooth separately centered functions.
To do so, take increasing finite-dimensional subspaces of this dense
class and compress the Hilbert--Schmidt operator to them. These
compressions preserve separate centering and converge in
Hilbert--Schmidt norm. Each approximant can then be diagonalized within
its smooth finite-dimensional range. For any such representation
$K^{(m)}_{ij}(x,y)=\sum_{r\le m}\theta_r a_r(i,x)a_r(j,y)$,
the off-diagonal convention gives the exact identity
\begin{equation}
 \frac1N\sum_{i<j}K^{(m)}_{ij}(X_i,X_j)
 =\frac12\sum_{r\le m}\theta_r
 \left[
 \left(\frac1{\sqrt N}\sum_i a_r(i,X_i)\right)^2
 -\frac1N\sum_i a_r(i,X_i)^2
 \right].
\end{equation}
The preceding central limit theorem treats the first term; the law
of large numbers treats the diagonal correction, jointly with any
fixed collection of other empirical coordinates. In particular,
for the spatial spectral truncation
$G^{(m)}(x,y)=\sum_{j\le m}g_je_j(x)e_j(y)$,
\begin{equation}
 E_N^{(m)}=\frac12\sum_{j\le m}g_j
 \left[S_{N,j}^2-\frac1N\sum_i\xi_i^2e_j(x_i)^2\right].
\end{equation}
The subtracted average has mean $q_N$ and variance $O(N^{-1})$,
so its limit is $q_2$. In the fixed-species case an orthonormal
finite-rank representation in $\mathcal H$ has limiting diagonal
averages one. This yields the corresponding finite-rank limits in
both assertions.

Finally, if $L_{ij}$ is any separately canonical residual kernel,
independence shows that distinct unordered edges have zero covariance,
even when they share one vertex. Thus
\begin{equation}
 \Expect\left|\frac1N\sum_{i<j}L_{ij}(X_i,X_j)\right|^2
 =\frac1{N^2}\sum_{i<j}\int|L_{ij}|^2
 \,d\mu_i\,d\mu_j.
\end{equation}
For weighted homogeneous kernels this specializes to
\begin{equation}\label{eq:Ustat-L2}
 \Expect_{P_N}\left|\frac1N\sum_{i<j}\xi_i\xi_j
 L(x_i,x_j)\right|^2
 =\frac1{N^2}\sum_{i<j}\xi_i^2\xi_j^2\norm L_2^2
 \le\frac{M^4}{2}\norm L_2^2.
\end{equation}
For the fixed-species reference it is bounded by a constant times
$\sum_{\sigma,\tau}p_\sigma p_\tau\norm{L_{\sigma\tau}}_{L^2(\mu_\sigma\otimes\mu_\tau)}^2$,
since the finite set of ratios $n_{N,\sigma}/(Np_\sigma)$ is bounded
for large $N$. The corresponding limiting chaos tail has variance
$\frac12\norm{T_L}_{\mathrm{HS}}^2$; in the homogeneous case it is
$q_2^2\sum_{j>m}g_j^2/2$. Square-integrable kernels can be approximated
by symmetric finite-rank kernels made from smooth separately centered
functions. In the homogeneous case take $L=G-G^{(m)}$.
All these residual bounds vanish with the approximation, proving
both joint limits by the usual bounded-Lipschitz approximation argument.
\end{proof}

\begin{lemma}\label{lem:Gaussian-tilt}
Let $W$ be isonormal over a real separable Hilbert space $\mathcal K$,
and let $B$ be a positive self-adjoint Hilbert--Schmidt operator with
$\norm B<1$. Then
\begin{equation}\label{eq:general-Gaussian-tilt}
 \Expect e^{I_2(B)/2}=\dettwo(I-B)^{-1/2}.
\end{equation}
Under this normalized weight the Gaussian coordinates have covariance
$(I-B)^{-1}$: for $f,g\in\mathcal K$ their covariance is
$\ip{f}{(I-B)^{-1}g}_{\mathcal K}$.
In particular, if $0<\beta<\lambda_1/q_2$, the weight
\begin{equation*}
 \exp\left\{\frac{\beta q_2}{2}
 \sum_jg_j(Z_j^2-1)\right\}
\end{equation*}
has mean $\dettwo(I-\beta q_2G)^{-1/2}$, and the covariance of
$\sqrt{q_2}W_0$ under it is $q_2(I-\beta q_2G)^{-1}$.
\end{lemma}
\begin{proof}
For the first $m$ eigen-coordinates of $B$, with eigenvalues $b_j$,
the expectation factors as
\begin{equation*}
 \prod_{j\le m}e^{-b_j/2}(1-b_j)^{-1/2}.
\end{equation*}
Its logarithm converges absolutely because $\sum_jb_j^2<\infty$
and $\sup_jb_j<1$. Choose $a>1$ with $a\norm B<1$; the same
product estimate for $aB$ supplies a uniform $L^a$ bound for the
finite-rank weights. Their exponents converge in $L^2$, so uniform
integrability proves \eqref{eq:general-Gaussian-tilt}.
For any fixed number of eigen-coordinates, independence integrates
out the tail factor, and completing the square changes the variance
of each coordinate from one to $(1-b_j)^{-1}$. The finite-dimensional
marginals determine the Gaussian law and, by $L^2$ approximation,
the covariance identity holds for all $f,g\in\mathcal K$.
The homogeneous specialization follows by taking $B=\beta q_2G$;
the variances of $\sqrt{q_2}Z_j$ become
$q_2/(1-\beta q_2g_j)$. They are uniformly bounded, so this field
belongs to $H^{-s}_0$ for every $s>1$.
\end{proof}

\begin{proof}[Common proof of \cref{thm:partition,thm:clt}]
Choose $\beta<b<\gamma$. By \cref{thm:partition-control},
\begin{equation*}
 \sup_{N\ge N_b}\Expect_{P_N}(e^{\beta E_N})^{b/\beta}
 =\sup_{N\ge N_b}Z_N(b)<\infty.
\end{equation*}
Thus the Gibbs weights at $\beta$ are uniformly integrable. The same
argument applies whenever the bound is supplied by the cluster
expansion instead of \cref{thm:partition-control}.
For bounded continuous $F$ on $H^{-s}_0(\T^2)$, truncate the exponential
as a function of the energy and use \cref{lem:reference-limit};
the displayed moment bound then removes the truncation. This yields
\begin{equation*}
 \Expect_{P_N}[F(\eta_N)e^{\beta E_N}]
 \longrightarrow
 \Expect\left[F(\sqrt{q_2}W_0)
 e^{\frac{\beta q_2}{2}\wick{\ip{W_0}{GW_0}}}\right].
\end{equation*}
Taking $F=1$ and applying \cref{lem:Gaussian-tilt} proves
\eqref{eq:partition-limit}. Dividing the same identity by the
converging normalizations proves \eqref{eq:CLT} and
\eqref{eq:CLT-cov}. This proves convergence as probability measures
on $H^{-s}_0$, and not only finite-dimensional convergence. No
source-dependent Bou\'e--Dupuis estimate is required. The determinant
limit is positive and finite, so the logarithm of the partition
function is $O(1)$ and its value divided by $N$ tends to zero.

Since $\Expect_{P_N}E_N=0$, Jensen gives $Z_N(\beta)\ge1$.
For $p=b/\beta>1$,
\begin{equation}\label{eq:density-p-proof}
 \Expect_{P_N}\left(\frac{d\mu_{N,\beta}}{dP_N}\right)^p
 =\frac{Z_N(b)}{Z_N(\beta)^p}\le C_b,
\end{equation}
which proves \eqref{eq:Lp-density}. Finally, for a probability density
$f=d\mu/dP$, Jensen's inequality under $\mu$ gives
\begin{equation*}
 \Ent(\mu\mid P)=\Expect_\mu\log f
 \le\frac1{p-1}\log\Expect_\mu f^{p-1}
 =\frac1{p-1}\log\Expect_Pf^p.
\end{equation*}
This proves the uniform relative-entropy bound and the vanishing
specific entropy.
\end{proof}

\subsection{Propagation of chaos and species specializations}

\begin{theorem}\label{thm:chaos}
Assume \eqref{eq:marks} and (H), as in Theorem~\ref{thm:partition}.
Under $\mu_{N,\beta}$,
\begin{equation}
 \widehat\rho_N\longrightarrow dx\,\nu(d\xi)
 \quad\text{in probability for the weak topology.}
\end{equation}
If $k$ distinct labels are sampled uniformly, independently of the configuration, their marked positions converge weakly to $(dx\,\nu(d\xi))^{\otimes k}$. In addition, for any deterministic sequence of $k$ distinct labels $i_1(N),\ldots,i_k(N)$,
\begin{equation}\label{eq:tag-PC}
 \left\|\Law_{\mu_{N,\beta}}(x_{i_1(N)},\ldots,x_{i_k(N)})-dx^{\otimes k}\right\|_{\mathrm{TV}}
 \longrightarrow0.
\end{equation}
Fixed-label intensities remain deterministic; they are not independent samples from $\nu$. No total-variation convergence of empirical intensity laws is assumed.
\end{theorem}

\begin{proof}[Proof of \cref{thm:chaos}: empirical measures and random labels]
Let $p=b/\beta>1$ as in \eqref{eq:density-p-proof}. For any event $A_N$, H\"older gives
\begin{equation}\label{eq:event-transfer}
 \mu_{N,\beta}(A_N)\le C_b^{1/p}P_N(A_N)^{1-1/p}.
\end{equation}
For a continuous test function $\Phi$ on the compact marked space $\T^2\times[-M,M]$,
\begin{equation*}
 \Expect_{P_N}\ip{\widehat\rho_N}{\Phi}=\int\Phi(x,\xi)\dx\,\nu_N(d\xi)
 \longrightarrow\int\Phi(x,\xi)\dx\,\nu(d\xi),
\end{equation*}
and the variance is at most $\norm{\Phi}_\infty^2/N$. A countable uniformly dense family of tests proves convergence in probability of the empirical measure under $P_N$; \eqref{eq:event-transfer} transfers it to $\mu_{N,\beta}$.

Conditionally on the marked configuration, independent uniform sampling of $k$ labels with replacement has law $\widehat\rho_N^{\otimes k}$. The collision probability for the sampled labels is at most $k(k-1)/(2N)$. Thus sampling without replacement has the same weak limit, namely $(dx\,\nu(d\xi))^{\otimes k}$. This is a statement about random labels, and does not use exchangeability of the full quenched ensemble.
\end{proof}

\begin{proof}[Proof of \cref{thm:chaos}: fixed tagged positions]
Let $I_N$ be the set of $k$ tagged labels, and define the bulk energy by deleting all pairs meeting $I_N$ while retaining the denominator $N$:
\begin{equation*}
 E_N^{\rm bulk}=\frac1N\sum_{\substack{i<j\\i,j\notin I_N}}\xi_i\xi_jG(x_i-x_j).
\end{equation*}
The degeneracy calculation in \eqref{eq:Ustat-L2} gives
\begin{equation}\label{eq:deletion-L2}
 \Expect_{P_N}|E_N-E_N^{\rm bulk}|^2\le C\frac{k}{N}.
\end{equation}
Both energies are also uniformly tight, since their second moments are uniformly bounded.

Conditionally on the untagged positions, integration in the tagged uniform positions gives $\Expect[E_N\mid(x_i)_{i\notin I_N}]=E_N^{\rm bulk}$. Conditional Jensen therefore yields
\begin{equation}
 \Expect_{P_N}e^{bE_N^{\rm bulk}}\le\Expect_{P_N}e^{bE_N}\le C_b.
\end{equation}
Equations \eqref{eq:deletion-L2}, tightness, and continuity of the exponential show that $e^{\beta E_N}-e^{\beta E_N^{\rm bulk}}\to0$ in probability. The bounds at $b>\beta$ imply uniform integrability of both weights, so
\begin{equation}
 \Expect_{P_N}|e^{\beta E_N}-e^{\beta E_N^{\rm bulk}}|\longrightarrow0.
\end{equation}
Let $Z_N^{\rm bulk}=\Expect e^{\beta E_N^{\rm bulk}}$. Both normalizations are at least one by Jensen. Elementary algebra gives
\begin{equation*}
 \Expect_{P_N}\left|\frac{e^{\beta E_N}}{Z_N(\beta)}
 -\frac{e^{\beta E_N^{\rm bulk}}}{Z_N^{\rm bulk}}\right|
 \le2\Expect_{P_N}|e^{\beta E_N}-e^{\beta E_N^{\rm bulk}}|.
\end{equation*}
The normalized bulk measure has tagged marginal exactly $dx^{\otimes k}$. Total variation decreases under taking marginals, so \eqref{eq:tag-PC} follows. The estimates depend on $k,M,b$ but not on the chosen labels.
\end{proof}

\noindent\emph{The one-species fluctuation corollary.}
\begin{theorem}
For every $0\leq\beta<8\pi$,
$\sup_{N\geq2}Z_N(\beta)<\infty, \qquad Z_N(\beta)\longrightarrow\Dettwo(I-\beta G)^{-1/2}.$
Moreover the centered empirical vorticity under the Gibbs measure converges
weakly in $H^{-s}(\T^2)$, $s>1$, to the energy--enstrophy Gaussian measure with Radon--Nikodym density
$\Dettwo(I-\beta G)^{1/2}e^{\beta Y}$ with respect to zero-average white
noise.
\end{theorem}

\begin{proof}
The scalar inequality gives (H) for $\nu=\delta_1$ at every
$\beta<8\pi$. Either the splitting-and-cluster proof or the
Bou\'e--Dupuis proof supplies the uniform partition bound.
The finitely many initial partition functions are finite by (EI); at $\beta=0$ the assertions are the independent product limits.
The shared Gaussian change of measure gives the stated determinant
and covariance $(I-\beta G)^{-1}$, without a second limit argument.
\end{proof}

The sharp balanced inequality makes the general homogeneous theorem
explicit up to the transition. At $\beta=0$ the assertions are the independent product limits.
\begin{theorem}\label{fl:thm:flat}
For every $0\le\beta<4\pi^2$,
\begin{equation}
 Z_N^\pm(\beta)\longrightarrow\Dettwo(I-\beta G)^{-1/2}.
\end{equation}
Under the neutral Gibbs law, the signed field $\omega_N^\pm$ converges
in $H^{-s}(\T^2)$, $s>1$, to $\mu_\beta$. The total-density field
\begin{equation*}
 \zeta_N=\frac1{\sqrt N}\left(\sum_{i=1}^N\delta_{X_i}-Ndx\right)
\end{equation*}
converges jointly to independent zero-mean white noise.
\end{theorem}

\begin{proof}
For the balanced law $q_2=1$ and the sharp inequality gives (H) with
any $\beta<\gamma<4\pi^2$. Apply the common partition and
fluctuation theorem. For the joint statement use the finite-species
reference limit of Lemma~\ref{lem:reference-limit}: the charge and
total-density sectors are orthogonal. The interaction operator is
$G$ on the charge sector and zero on the total-density sector.
The Gaussian change of measure of Lemma~\ref{lem:Gaussian-tilt}
therefore tilts only the charge field, leaving independent white
noise in the total-density sector.
\end{proof}

\section{Balanced phase-centered fluctuations and critical information}\label{part:neutral}

\subsection{The phase-centered limit and its Gaussian covariance}
Fix $4\pi^2<\beta<16\pi$. In this section write
\begin{equation*}
 u=U_{m_\beta},\qquad A=\int e^u=\int e^{-u},\qquad
 \rho_\pm=\frac{e^{\pm u}}A,\qquad q=\frac12(\rho_+-\rho_-).
\end{equation*}
Then $u=\beta G*q$ and
\begin{equation}\label{fl:eq:pressure}
 p(\beta)=\log A-\frac1{2\beta}\int|\nabla u|^2
 =\log A-\frac\beta2Q(q)>0.
\end{equation}
The neutral Gibbs law is denoted by $\nu^\pm_{N,\beta}$.

Let
\begin{equation*}
\HH=L^2_0(\rho_+dx)\oplus L^2_0(\rho_-dx),\qquad
 \ip fg_\HH=\tfrac12\sum_{\sigma=\pm1}\int f_\sigma g_\sigma\rho_\sigma.
\end{equation*}
Thus each component has zero mean under its own species density. Put
\begin{equation*}
r_\sigma=G*\rho_\sigma,\qquad
 b_{\sigma\tau}=\ip{\rho_\sigma}{G*\rho_\tau},\qquad
 B=\frac\beta4(b_{++}+b_{--}).
\end{equation*}
The separately canonical kernel and its operator on $\HH$ are
\begin{align}
 k_{\sigma\tau}(x,y)
 &=\sigma\tau\,[G(x-y)-r_\tau(x)-r_\sigma(y)+b_{\sigma\tau}],\label{fl:eq:kernel}\\
 (Tf)_\sigma(x)
 &=\frac12\sum_\tau\int k_{\sigma\tau}(x,y)f_\tau(y)\rho_\tau(y)dy.
 \label{fl:eq:T}
\end{align}
The operator $T$ is self-adjoint, positive, and Hilbert--Schmidt. Indeed, if
$g_f=\tfrac12(\rho_+f_+-\rho_-f_-)$, then
\begin{equation*}
 \ip f{Tf}_\HH=Q(g_f)\ge0,
\end{equation*}
and its kernel is square integrable because $G\in L^2$ and the densities are bounded.

Define the two translation scores, their Fisher matrix, and the orthogonal projection onto their span:
\begin{align}
 (t_j)_\sigma(x)&=-\sigma\partial_j u(x),\qquad j=1,2,\\
 J_{ij}&=\ip{t_i}{t_j}_\HH
 =\tfrac12\int(\rho_++\rho_-)\partial_i u\,\partial_j u,\\
 Pf&=\sum_{i,j=1}^2 t_i(J^{-1})_{ij}\ip{t_j}f_\HH,
 \qquad \Pi=I-P.\label{fl:eq:P}
\end{align}
The scores belong to $\HH$, $J$ is positive definite, and $Tt_j=\beta^{-1}t_j$. On the square $J$ is a scalar multiple of the identity, but no such simplification is needed below. Proposition~\ref{fl:prop:nondeg} and its density-space counterpart below give
\begin{equation}\label{fl:eq:gap}
 \ker(I-\beta T)=\operatorname{Ran}P,
 \qquad
 \ip f{(I-\beta T)f}_\HH\ge\gamma_\beta\norm f_\HH^2
 \quad(f\in\Pi\HH)
\end{equation}
for a positive $\gamma_\beta$.
Let $S=\beta T-P$. Then $S$ is positive and Hilbert--Schmidt, $S=0$ on $P\HH$, and $\norm S<1$. Define
\begin{equation*}
 D_\beta=\det\nolimits_2(I-S)^{-1/2}
 =\prod_{\lambda_j(T)\ne\beta^{-1}}
 [(1-\beta\lambda_j(T))e^{\beta\lambda_j(T)}]^{-1/2}.
\end{equation*}
The two translation eigenvalues, and only those two, are omitted from the product.

For an empirical pair, define its phase, on a fixed small neighborhood of the minimizing orbit, by the unique maximum-likelihood estimator
\begin{equation*}
 a_N=\argmax_{a\in\T^2}\left\{
 \tfrac12\int\log\rho_+(x-a)\,dL_n^+(x)
 +\tfrac12\int\log\rho_-(x-a)\,dL_n^-(x)\right\}.
\end{equation*}
Existence and uniqueness on that neighborhood are proved in Subsection~\ref{fl:sec:pinning}. Define $a_N$ arbitrarily outside it, an event of exponentially small Gibbs probability. The phase-centered fluctuation measures are
\begin{equation*}
 \eta_N^\sigma=\frac1{\sqrt N}
 \left(\sum_{\sigma_i=\sigma}\delta_{X_i-a_N}
 -\frac N2\rho_\sigma\,dx\right).
\end{equation*}
For a test pair $f$, let $f^0_\sigma=f_\sigma-\int f_\sigma\rho_\sigma$.

\begin{theorem}\label{fl:thm:main}
For every fixed $4\pi^2<\beta<16\pi$ and every $s>1$,
\begin{equation}\label{fl:eq:CLT}
 (a_N,\eta_N^+,\eta_N^-)
 \ \Longrightarrow\ (a,\eta_\beta^+,\eta_\beta^-)
 \quad\text{in }\T^2\times H^{-s}(\T^2)^2,
\end{equation}
where $a$ is Haar-uniform, independent of the centered Gaussian pair $\eta_\beta$. Its covariance is
\begin{equation}\label{fl:eq:covariance}
 {\quad
 \operatorname{Cov}(\eta_\beta(f),\eta_\beta(g))
 =\ip{\Pi f^0}{(I-\beta T)^{-1}_{\Pi\HH}\Pi g^0}_\HH.
 \quad}
\end{equation}
The signed fluctuation $\eta_\beta^+-\eta_\beta^-$ is supported on
$\ip{\eta_\beta^+-\eta_\beta^-}{\partial_j u}=0$, $j=1,2$.
The partition function satisfies
\begin{equation}\label{fl:eq:Zasymp}
 {\quad
 Z_N^\pm(\beta)=
 \frac{\sqrt{\det J}}{2\pi}\,e^{-B-1}D_\beta\,
 N e^{Np(\beta)}(1+o(1)).\quad}
\end{equation}
No uniformity as $\beta\downarrow4\pi^2$ or $\beta\uparrow16\pi$ is claimed.
\end{theorem}

\begin{proposition}
For the operator and score projection in \eqref{fl:eq:T} and
\eqref{fl:eq:P}, the kernel and gap assertions \eqref{fl:eq:gap} hold.
\end{proposition}
\begin{proof}
For the density Hessian, perturb $\rho_\sigma$ by $\rho_\sigma(1+\varepsilon f_\sigma)$ with bounded $f\in\HH$. Its second variation is
$\norm f_\HH^2-\beta Q(g_f)=\ip f{(I-\beta T)f}_\HH.$
Global minimality makes this form nonnegative, first on bounded functions and then on $\HH$ by density. If $f=\beta Tf$, let $h_0=\beta G*g_f$, which has mean zero. Then
$f_\sigma=\sigma(h_0-\int\rho_\sigma h_0)$, and the equation for $h_0$ is the stream Hessian equation. Elliptic regularity makes it smooth. Thus $f$ is a linear combination of the scores. Conversely, differentiating the mean-field equation gives $Tt_j=\beta^{-1}t_j$. Finally compactness of $T$ makes the rest of its spectrum strictly smaller than $\beta^{-1}$, proving the positive gap on $\Pi\HH$.

\end{proof}

\subsection{Localized exponential integrability}
Let $P_N=\rho_+^{\otimes n}\otimes\rho_-^{\otimes n}$. For any convolution kernel $R$, use superscripts to denote its separately canonical version $k^R$ as in \eqref{fl:eq:kernel}, and put
\begin{equation*}
Y_N(R)=\frac1N\sum_{i<j}k^R_{\sigma_i\sigma_j}(X_i,X_j).
\end{equation*}
The unrestricted absolute multigraph expansion is not sufficient at the present temperatures: it removes the opposite-sign cancellation and has a smaller global integrability range. We instead localize spatial occupancies before taking absolute values.

For $0<a<1$, first let $C_a^{\rm heat}=e^{a\Delta}G$. Choose a real finite Fourier truncation $C_a$ of $C_a^{\rm heat}$ such that
$0\le \widehat C_a(k)\le\widehat G(k),\qquad \norm{C_a-C_a^{\rm heat}}_\infty\le a,$
and put $R_a=G-C_a$. This is possible by absolute convergence of the heat-smoothed Fourier series. Uniformly as $a\downarrow0$,
\begin{align}
 \norm{R_a}_1&\le3a,\qquad
 \norm{R_a}_2\le C\sqrt a,\qquad
 \norm{R_a}_r\le C_r a^{1/r}\quad(r>2),\label{fl:eq:tail-norms}\\
 |R_a(x)|&\le G_+(x)+C,\qquad R_a(x)\ge-2a.
\end{align}
Indeed $G-e^{a\Delta}G=\int_0^a(p_t-1)dt$, giving the $L^1$ bound and the lower bound. Since $e^{a\Delta}G\ge\min G$, its upper bound has coefficient one in front of $G_+$. The Fourier coefficients are bounded by $C\min(a,|k|^{-2})$; Parseval and Hausdorff--Young give the remaining estimates. The finite Fourier truncation error does not change their orders.

\begin{lemma}\label{fl:lem:local-tail}
Fix $T_0<\infty$. There is a partition into sufficiently small square cells $Q_c$ of side $h$, and a constant $M_0$, such that the event
\begin{equation}\label{fl:eq:cell-event}
 E_{N,h}=\left\{\#\{i:X_i\in Q_c\}\le M_0Nh^2\ \text{for every physical cell }c\right\}
\end{equation}
contains a fixed weak neighborhood of $(\rho_+dx,\rho_-dx)$, and
\begin{equation}\label{fl:eq:local-tail}
 \sup_{\substack{N\ge2\\N\ \mathrm{even}}}\ \sup_{|t|\le T_0}
 \Expect_{P_N}\left[\mathbf1_{E_{N,h}}e^{tY_N(R_a)}\right]
 \le 1+C a^{1/4}
\end{equation}
for sufficiently small $a>0$. Constants may depend on $h,T_0,\rho_+,\rho_-$, but not on $N,a$.
\end{lemma}
\begin{proof}
Take $h=1/L$, with $L$ a sufficiently large multiple of three. A class $c$ in the proof records both a species and a physical cell. Its reference probability is
$p_c=\tfrac12\int_{Q_c}\rho_{\sigma(c)}$, and its conditional law is
$\mu_c(dx)=\mathbf1_{Q_c}(x)\rho_{\sigma(c)}(x)dx/\int_{Q_c}\rho_{\sigma(c)}$.
All these conditional densities are bounded by a finite $M_h$. Conditional on class counts $n_c$ and an assignment of labels to cells, the variables are independent with these conditional laws. Symmetry within species makes the choice of assignment immaterial. Write
$D_c=n_c-Np_c.$

\noindent\emph{Exponential stability with a local count cap.}
For any selected set of $v$ labels whose class counts obey the cap in \eqref{fl:eq:cell-event}, and any pair kernels satisfying
$|\ell_{ij}(x,y)|\le G_+(x-y)+C_h$, we claim
\begin{equation}\label{fl:eq:local-stability}
 \int\exp\left(\frac{q_0|t|}{N}\sum_{i<j}|\ell_{ij}|\right)
 \prod_{i=1}^v\mu_{c_i}(dx_i)\le C_h^v,
 \qquad |t|\le 2T_0,
\end{equation}
where $q_0=4/3$ and $C_h$ can also depend on $T_0$. Pairs at distance at least $h$ contribute at most $C_hv^2/N\le C_hv$. A closer pair belongs to a block consisting of a $3\times3$ group of cells. Color the blocks by their center coordinates modulo three. There are nine colors, and blocks of the same color are disjoint on the torus. Overcounting nonnegative short-range interactions by all such blocks and applying H\"older over the nine colors reduces the claim to blocks containing $v_B\le9M_0Nh^2$ selected labels.

In one block the coefficient in front of the pair sum is $9q_0|t|/N$. Edge-color the complete graph on its $v_B$ labels into at most $v_B$ matchings, and apply H\"older once more. Each matching consists of disjoint pairs, whose two-variable integrals are bounded by
$M_h^2\iint e^{b_0G_+(x-y)}dxdy<\infty$
provided $b_0<4\pi$. Choose $h$ so small that
$81q_0(2T_0)M_0h^2<b_0<4\pi$; then every edge exponent after the matching H\"older bound is at most $b_0$. The resulting block bound is $C_h^{v_B}$, and the block-color bound is $C_h^v$. This proves \eqref{fl:eq:local-stability}. The only singularity used here is $G(x)=(2\pi)^{-1}\log(1/|x|)+O(1)$.

\noindent\emph{Recentering within cells.}
Let $K=k^{R_a}$ on the tagged space and set, for $x$ in class $c$,
\begin{equation*}
r_d(x)=\int K(x,y)\mu_d(dy),\quad
 k_{cd}=\iint K(x,y)\mu_c(dx)\mu_d(dy),\quad
 h_{cd}(x)=r_d(x)-k_{cd},
\end{equation*}
$\ell_{cd}(x,y)=K(x,y)-r_d(x)-r_c(y)+k_{cd}.$
The kernel $\ell_{cd}$ is canonical under each of its conditional measures. The original kernel is canonical under the reference mixture, so
\begin{equation}\label{fl:eq:cell-centering}
 \sum_dp_dr_d(x)=0,\qquad
 \sum_dp_dk_{cd}=0,\qquad
 \sum_dp_dh_{cd}(x)=0.
\end{equation}
Because the reference and conditional densities are bounded, \eqref{fl:eq:tail-norms} gives
\begin{equation}\label{fl:eq:cell-small}
 \sup_{c,d}\bigl(\norm{r_d}_\infty+|k_{cd}|+\norm{h_{cd}}_\infty\bigr)
 \le C_h a.
\end{equation}
It also gives the uniform row and pair estimates
\begin{equation}\label{fl:eq:cell-Lp}
 \sup_{c,d,x}\norm{\ell_{cd}(x,\cdot)}_{L^4(\mu_d)}\le C_h a^{1/4},
 \qquad
 \sup_{c,d}\norm{\ell_{cd}}_{L^8(\mu_c\otimes\mu_d)}^2\le C_h a^{1/4}.
\end{equation}
Moreover $|\ell_{cd}|\le G_++C_h$, uniformly in $a$, so \eqref{fl:eq:local-stability} applies.

\noindent\emph{Stopped multigraph expansion.}
Expand the conditional exponential in powers of the pair kernels
$\ell_{c_ic_j}$, with coupling $t/N$. Absolute convergence follows from \eqref{fl:eq:local-stability}. A total-degree-one vertex vanishes by conditional canonicality. Every nonzero connected component on $v$ vertices therefore contains a spanning unicyclic multigraph with $v$ edge copies; a doubled edge is allowed. Reserve the skeleton factors and sum all remaining multiplicities using $m!\ge u!(m-u)!$. H\"older with exponents $4,4/3$ separates the skeleton from the residual exponential.

Peel trees from the skeleton. For a cycle with possibly different vertex measures, each kernel $|\ell_{cd}|^4$ defines an operator between the corresponding $L^2$ spaces. Schur bounds control its operator norm by the fourth power of the row bound in \eqref{fl:eq:cell-Lp}; two Hilbert--Schmidt bounds close the cycle. Thus the skeleton integral to the power $1/4$ is at most
$C_h^v(a^{1/4})^{v-1}.$
The length-two cycle is exactly the $L^8$ integral. There are at most $v^v/2$ labeled unicyclic skeletons. Choosing their labels and using Stirling's bound gives total connected absolute activity
$B_{N,v}\le C v^{-1/2}(C_h|t|)^v(a^{1/4})^{v-1}.$
For sufficiently small $a$, summing in $v\ge2$ and factoring into connected components yields
\begin{equation}\label{fl:eq:cell-canonical-bound}
 1\le\Expect\left[\left.
 e^{tN^{-1}\sum_{i<j}\ell_{c_ic_j}(X_i,X_j)}\right|(n_c)\right]
 \le e^{C_h a^{1/4}},\qquad |t|\le2T_0.
\end{equation}
This proof does not require identical conditional vertex laws.

\noindent\emph{Restoring scalar and one-body terms.}
Exactly,
\begin{align}\label{fl:eq:cell-decomp}
 \sum_{i<j}K_{ij}
 ={}&\sum_{i<j}\ell_{c_ic_j}(X_i,X_j)
 +\sum_i\sum_d(n_d-\mathbf1_{d=c_i})h_{c_id}(X_i)\nonumber\\
 &+\tfrac12\sum_{c,d}(n_cn_d-\mathbf1_{c=d}n_c)k_{cd}.
\end{align}
By \eqref{fl:eq:cell-centering}, the one-body coefficient can replace $n_d$ by $D_d$, while the quadratic scalar term replaces $n_cn_d$ by $D_cD_d$. Equations \eqref{fl:eq:cell-small}--\eqref{fl:eq:cell-decomp} show that the scalar term after division by $N$ has absolute value at most
$C_h a(1+|D|^2/N)$.
Each one-body summand is conditionally centered, with absolute value at most
$C_h a(1+|D|)/N$ after division by $N$. Hoeffding's elementary bounded-variable moment estimate bounds its product exponential by
$\exp[C_h a^2(1+|D|^2)/N]$.
Applying H\"older to this factor and the canonical factor, using \eqref{fl:eq:cell-canonical-bound} at $2t$, gives
\begin{equation}\label{fl:eq:conditional-tail}
 \Expect[ e^{tY_N(R_a)}\mid(n_c)]
 \le \exp\left(C_h a^{1/4}+C_h a\frac{|D|^2}{N}\right)
\end{equation}
whenever the counts obey the cap.

Under $P_N$ the count vectors are multinomial within each species. Since the number of cells is fixed, coordinatewise Hoeffding bounds imply
$\sup_N\Expect e^{\eta|D|^2/N}<\infty$ for some $\eta>0$. In particular,
$\Expect e^{C_ha|D|^2/N}\le1+C'_ha$ for small $a$, uniformly in $N$. Averaging \eqref{fl:eq:conditional-tail} over the capped counts proves \eqref{fl:eq:local-tail}.

Finally take $M_0$ larger than a fixed multiple of $\norm{\rho_++\rho_-}_\infty$. Continuous functions dominating the cell indicators and supported on slightly enlarged cells have reference integrals $O(h^2)$. Finitely many weak inequalities on their empirical integrals give a fixed weak neighborhood contained in \eqref{fl:eq:cell-event}. This also avoids any issue from the cell boundaries.
\end{proof}

Let
\begin{equation*}
Q_N=Y_N(G),\qquad
 Z_{N,j}=\frac1{\sqrt N}\sum_i(t_j)_{\sigma_i}(X_i),\qquad
 |Z_N|_{J^{-1}}^2=Z_N^TJ^{-1}Z_N.
\end{equation*}

\begin{lemma}\label{fl:lem:UI}
If $0<c\le1$ and $\lambda_{\max}(\beta T-cP)<1$, there are $r>1$ and a weak neighborhood $W$ of $(\rho_+dx,\rho_-dx)$ such that
\begin{equation*}
 \sup_{\substack{N\ge2\\N\ \mathrm{even}}}\Expect_{P_N}\left[
 \mathbf1_{\{(L_n^+,L_n^-)\in W\}}
 \exp\left(r\left[\beta Q_N-\tfrac c2|Z_N|_{J^{-1}}^2\right]\right)
 \right]<\infty.
\end{equation*}
The same assertion holds with $P=0$, with the score term omitted,
whenever $\lambda_{\max}(\beta T)<1$; it requires only smooth
strictly positive reference densities, not a nonflat profile.
\end{lemma}
\begin{proof}
Choose $r,r_1>1$ so close to one that
$rr_1\lambda_{\max}(\beta T-cP)<1$, and let $r_2=r_1/(r_1-1)$. Choose the cell partition in Lemma~\ref{fl:lem:local-tail} for $T_0=rr_2\beta$, then fix a sufficiently small $a$ in that lemma. The cutoff $C_a$ is finite rank. Its canonical operator $T_a$ satisfies $0\le T_a\le T$, by positivity of $G-C_a$. Thus the finite-rank operator $M_a=\beta T_a-cP$ has largest eigenvalue below $(rr_1)^{-1}$.

Let $e_1,\ldots,e_d$ be an orthonormal basis in $\HH$ containing its finite-dimensional range. These functions are smooth and bounded. Under $P_N$ the vector
$S_N=N^{-1/2}\sum_i(e_j)_{\sigma_i}(X_i)$ has mean zero and covariance $I_d$. For every $\varepsilon>0$, Taylor expansion of its independent summand moment generating functions gives
\begin{equation}\label{fl:eq:finite-mgf}
 \log\Expect e^{t\cdot S_N}\le\tfrac12(1+\varepsilon)|t|^2,
 \qquad |t|\le\delta\sqrt N,
\end{equation}
for a sufficiently small fixed $\delta>0$. A finite net of unit vectors and Chernoff's bound then show that for any fixed $b<1$, after decreasing $\delta$,
\begin{equation}\label{fl:eq:finite-local}
 \sup_N\Expect\left[\mathbf1_{\{|S_N|\le\delta\sqrt N\}}
 e^{b|S_N|^2/2}\right]<\infty.
\end{equation}
Indeed the net and \eqref{fl:eq:finite-mgf} give a tail bound $Ce^{-b'R^2/2}$ for $R\le\delta\sqrt N$, with $b<b'<1$; integrate this bound over the truncated radius.

The finite-rank off-diagonal identity gives
\begin{equation*}
\beta Y_N(C_a)-\tfrac c2|Z_N|_{J^{-1}}^2
 =\tfrac12S_N^TM_aS_N
 -\frac\beta{2N}\sum_i k^{C_a}_{\sigma_i\sigma_i}(X_i,X_i).
\end{equation*}
The last term is bounded for the fixed cutoff. Choose a weak neighborhood $W$ so that its empirical pairs imply both $|S_N|\le\delta\sqrt N$ and the cell cap. H\"older yields
\begin{align*}
 &\Expect\mathbf1_W e^{r[\beta Q_N-c|Z_N|_{J^{-1}}^2/2]}\\
 &\quad\le
 \left(\Expect\mathbf1_W
 e^{rr_1[\beta Y_N(C_a)-c|Z_N|_{J^{-1}}^2/2]}\right)^{1/r_1}
 \left(\Expect\mathbf1_{E_{N,h}}e^{rr_2\beta Y_N(R_a)}\right)^{1/r_2}.
\end{align*}
The first factor is bounded by \eqref{fl:eq:finite-local} and the second by Lemma~\ref{fl:lem:local-tail}. All choices are fixed before $N\to\infty$. With $P=0$ and no
score variables the identical proof gives the last assertion.
\end{proof}

\begin{remark}
Spatial localization is essential. The moment exponent $rr_2\beta$ in the last factor can be much larger than $16\pi$, yet the capped local moment is finite and controlled: no microscopic cluster contains a fixed large fraction of all $N$ labels. This does not assert existence of an unrestricted Gibbs measure at that enlarged parameter.
\end{remark}

\subsection{Phase alignment and the change of measure}\label{fl:sec:pinning}
For $f\in\HH$ let
\begin{equation*}
W_N(f)=\frac1{\sqrt N}\sum_i f_{\sigma_i}(X_i).
\end{equation*}
The fixed-species case of Lemma~\ref{lem:reference-limit}, with
$p_+=p_-=1/2$, gives the isonormal process $W$ over $\HH$ and joint
empirical convergence in $H^{-s}(\T^2)^2$ for every $s>1$.
For general test pairs use their separate centerings $f^0$.
Their reference covariances are
\begin{equation*}
\Expect[W_\sigma(f)W_\tau(g)]
 =\frac{\mathbf1_{\sigma=\tau}}2
 \left[\int fg\rho_\sigma-\int f\rho_\sigma\int g\rho_\sigma\right].
\end{equation*}

Use the centered second-chaos notation $I_2(K)$ of
Lemma~\ref{lem:reference-limit}.
The separately canonical statistic satisfies the joint limit
\begin{equation}\label{fl:eq:Ustat-limit}
 (W_N,Q_N,Z_N)\Longrightarrow
 \left(W,\tfrac12I_2(T),(W(t_1),W(t_2))\right).
\end{equation}
Here $W_N$ in the first component can be interpreted as the empirical distribution pair in $H^{-s}$.

This is the finite-species, separately canonical case of
Lemma~\ref{lem:reference-limit}; its common finite-rank and
degenerate-kernel proof applies with the present $\HH$ and $T$.

Set
\begin{equation}\label{fl:eq:BN}
 B_N=\frac\beta N\sum_i r_{\sigma_i}(X_i)-B,
 \qquad B=\frac\beta4(b_{++}+b_{--}).
\end{equation}
The functions $r_\sigma$ are smooth and bounded, so $B_N$ is uniformly bounded and $B_N\to B$ in $P_N$ probability.

\begin{lemma}
The unnormalized Gibbs measure has the exact density
\begin{equation}\label{fl:eq:RN}
 e^{\beta H_N^\pm/N}\,dX^N
 =e^{Np(\beta)}e^{\beta Q_N-B_N}\,dP_N.
\end{equation}
\end{lemma}
\begin{proof}
Pair counting and $u=\beta G*q$ give
\begin{equation*}
\sum_{i<j}k_{\sigma_i\sigma_j}(X_i,X_j)
 =H_N^\pm-\frac N\beta\sum_i\sigma_i u(X_i)
 +\sum_i r_{\sigma_i}(X_i)
 +\frac{N^2}{2}Q(q)-\frac N4(b_{++}+b_{--}).
\end{equation*}
On the other hand,
$\log(dP_N/dX^N)=\sum_i\sigma_i u(X_i)-N\log A$.
Combining these identities with \eqref{fl:eq:pressure} proves \eqref{fl:eq:RN}.
\end{proof}

For a pair of probability measures $\nu=(\nu_+,\nu_-)$ define
\begin{equation*}
\ell_\nu(a)=\tfrac12\sum_{\sigma=\pm1}\int\log\rho_\sigma(x-a)\,d\nu_\sigma(x).
\end{equation*}
At the reference pair $\rho=(\rho_+dx,\rho_-dx)$,
\begin{align}
 \ell_\rho(0)-\ell_\rho(a)
 &=\tfrac12\sum_\sigma \Ent(\rho_\sigma\,\|\,\rho_\sigma(\cdot-a))\ge0,\label{fl:eq:likelihood-gap}\\
 D_a^2\ell_\rho(0)&=-J.\label{fl:eq:likelihood-Hess}
\end{align}
Equality in \eqref{fl:eq:likelihood-gap} occurs only for $a=0$, because the orbit is free. The functions $\log\rho_\sigma=\sigma u-\log A$ are smooth, and their translates form compact sets in every $C^r$. Thus weak convergence of $\nu$ controls $\ell_\nu$ and its first finitely many $a$-derivatives uniformly in $a$.
Compactness of the orbit, the strict gap away from the maximizing phase, and \eqref{fl:eq:likelihood-Hess} imply that in a fixed translation-invariant weak neighborhood $\V$ of the orbit, $\ell_\nu$ has a unique maximizer $a(\nu)$, depending continuously on $\nu$. Its Hessian is uniformly negative definite in the relevant local chart. Apply the implicit-function theorem to the score equation with the
likelihood as a parameter in $C^2(\T^2)$ and the phase in a local
Euclidean chart. The score derivative is the invertible matrix $-J$,
so the phase depends continuously differentiably on that likelihood
near the reference pair. The empirical score and Hessian estimates
below use only integrals of smooth translates; no differentiability
with respect to the weak topology on measures is assumed. In particular,
\begin{equation}\label{fl:eq:equivariant}
 a(\tau_b\nu)=a(\nu)+b\pmod{\mathbb Z^2}.
\end{equation}
Set $a_N=a(L_n^+,L_n^-)$ on $\V$.

Under $P_N$, $a_N\to0$, and the score equation at its maximum gives
\begin{equation}\label{fl:eq:phase-linear}
 \sqrt N\,a_N=J^{-1}Z_N+o_{P_N}(1).
\end{equation}
More precisely, on a sufficiently small local neighborhood,
\begin{equation}\label{fl:eq:phase-exact-linear}
 Z_N=\sqrt N\,J_Na_N,\qquad
 J_N=-\int_0^1D_a^2\ell_{(L_n^+,L_n^-)}(ta_N)\,dt,
\end{equation}
and $J_N\to J$ under $P_N$. Both the phase and $a_N$ in these formulas use its representative near zero.

For a test pair $f$, integration by parts yields
\begin{equation*}
\tfrac12\sum_\sigma\int\partial_jf_\sigma\,\rho_\sigma
 =\ip{t_j}{f^0}_\HH.
\end{equation*}
Combining the phase expansion with translation of the empirical measures gives
\begin{equation}\label{fl:eq:phase-projection}
 \eta_N(f)=W_N(f^0)
 -\sum_{i,j}\ip{t_i}{f^0}_\HH(J^{-1})_{ij}Z_{N,j}
 +o_{P_N}(1)
 \Longrightarrow W(\Pi f^0).
\end{equation}
This holds jointly in $H^{-s}(\T^2)^2$: the reference empirical measures are tight there, small translations converge uniformly on compact subsets of that Hilbert space, and the translation expansion of the smooth deterministic densities has remainder $O(\sqrt N|a_N|^2)=o_{P_N}(1)$.

\noindent\emph{Exact group averaging.}
Let $\chi$ be any integrable function on $\T^2$, and let $F_N$ be a bounded function of the phase-centered configuration. On $\V$, $F_N$ and $\mathbf1_\V$ are invariant under simultaneous translations, whereas $a_N$ transforms by \eqref{fl:eq:equivariant}. Translation invariance of the Gibbs law therefore gives the exact identity
\begin{equation}\label{fl:eq:group-average}
 \int\mathbf1_\V F_N\chi(a_N)\,d\nu^\pm_{N,\beta}
 =\left(\int_{\T^2}\chi(a)da\right)
 \int\mathbf1_\V F_N\,d\nu^\pm_{N,\beta}.
\end{equation}
This also proves that, conditional on $\V$, the phase is exactly Haar-uniform and independent of the aligned configuration at every $N$.

Choose a small Euclidean ball $D_\delta$ in the phase chart about zero and put
\begin{equation}\label{fl:eq:pin}
 \chi_N(a)=\mathbf1_{D_\delta}(a)e^{-Na^TJa/2},\qquad
 c_N=\int\chi_N(a)da
 =\frac{2\pi}{N\sqrt{\det J}}(1+o(1)).
\end{equation}
Let $\Gamma_N=\{(L_n^+,L_n^-)\in\V,\ a_N\in D_\delta\}$ and define the pinned product weight
\begin{equation*}
 \mathcal W_N=\mathbf1_{\Gamma_N}
 \exp\left(\beta Q_N-B_N-\frac N2a_N^TJa_N\right).
\end{equation*}
Equations \eqref{fl:eq:RN} and \eqref{fl:eq:group-average} give, exactly,
\begin{equation}\label{fl:eq:pinning-exact}
 \Expect_{P_N}[\mathcal W_N F_N]
 =e^{-Np(\beta)}Z_N^\pm(\beta)c_N
 \Expect_{\nu^\pm_{N,\beta}}[\mathbf1_\V F_N].
\end{equation}
In particular,
\begin{equation}\label{fl:eq:pinning-Z}
 Z_N^\pm(\beta)\nu^\pm_{N,\beta}(\V)
 =\frac{e^{Np(\beta)}}{c_N}\Expect_{P_N}\mathcal W_N.
\end{equation}
There is no coordinate Jacobian approximation in this identity.

First choose a small $\varepsilon>0$ and put $c=(1+\varepsilon)^{-2}>0$. By \eqref{fl:eq:gap},
$\lambda_{\max}(\beta T-cP) =\max\{1-c,\lambda_{\max}(\beta T|_{\Pi\HH})\}<1.$
Choose the neighborhood $W$ and exponent $r>1$ from Lemma~\ref{fl:lem:UI}. Shrink the orbit neighborhood $\V$ and the phase ball $D_\delta$ so that $\Gamma_N$ implies $(L_n^+,L_n^-)\in W$, and so that throughout the segments in \eqref{fl:eq:phase-exact-linear},
$\norm{J^{-1/2}J_NJ^{-1/2}-I}\le\varepsilon.$
This is possible by the continuity properties of the phase map and the smooth likelihood derivatives. Equation \eqref{fl:eq:phase-exact-linear} then gives the deterministic bound on $\Gamma_N$
\begin{equation*}
 Na_N^TJa_N\ge (1+\varepsilon)^{-2}Z_N^TJ^{-1}Z_N
 =c|Z_N|_{J^{-1}}^2.
\end{equation*}
Since $B_N$ is uniformly bounded, Lemma~\ref{fl:lem:UI} proves
\begin{equation}\label{fl:eq:weight-UI}
 \sup_N\Expect_{P_N}\mathcal W_N^r<\infty.
\end{equation}
This is the required uniform integrability; it is a localized statement, not an unrestricted higher-temperature partition-function bound.

The product-law probability of $\Gamma_N$ tends to one. From \eqref{fl:eq:Ustat-limit}, \eqref{fl:eq:BN}, and \eqref{fl:eq:phase-linear},
\begin{align}
 \mathcal W_N&\Longrightarrow
 \exp\left[-B+\tfrac12I_2(\beta T)
 -\tfrac12\sum_{i,j}W(t_i)(J^{-1})_{ij}W(t_j)\right]\nonumber\\
 &=e^{-B-1}\exp\left[\tfrac12I_2(\beta T-P)\right].\label{fl:eq:weight-limit}
\end{align}
The final constant is $e^{-1}$ because $P$ has rank two:
$I_2(P)=\sum_{i,j}W(t_i)(J^{-1})_{ij}W(t_j)-2$.
Since $S=\beta T-P$ is positive, self-adjoint and Hilbert--Schmidt with $\norm S<1$, Lemma~\ref{lem:Gaussian-tilt} gives
\begin{equation}\label{fl:eq:gaussian-weight}
 \Expect\exp[\tfrac12I_2(S)]=\det\nolimits_2(I-S)^{-1/2}=D_\beta<\infty.
\end{equation}

By \eqref{fl:eq:weight-UI}--\eqref{fl:eq:gaussian-weight},
\begin{equation}\label{fl:eq:weight-mean}
 \Expect_{P_N}\mathcal W_N\longrightarrow e^{-B-1}D_\beta.
\end{equation}
The empirical-pair large-deviation principle gives $\nu^\pm_{N,\beta}(\V)\to1$, with exponentially small complement. Equations \eqref{fl:eq:pinning-Z}, \eqref{fl:eq:pin}, and \eqref{fl:eq:weight-mean} prove \eqref{fl:eq:Zasymp}.

For bounded continuous $F$ on $H^{-s}(\T^2)^2$, use $F_N=F(\eta_N)$ in \eqref{fl:eq:pinning-exact}. Joint product convergence \eqref{fl:eq:phase-projection} and \eqref{fl:eq:weight-limit}, together with \eqref{fl:eq:weight-UI}, gives the phase-centered limit as the Gaussian reference law $f\mapsto W(\Pi f^0)$ tilted by
\begin{equation*}
\frac{\exp[\tfrac12 I_2(S)]}{D_\beta}.
\end{equation*}
The covariance assertion of Lemma~\ref{lem:Gaussian-tilt} identifies this centered Gaussian law. On $\Pi\HH$ the operator is $S=\beta T$, which gives exactly \eqref{fl:eq:covariance}. The component on $P\HH$ has vanished from the aligned empirical field. Thus the limiting pair has the two stated signed constraints. They also hold exactly for $\eta_N$ on $\V$, by the maximum-likelihood score equation.
The exact independence assertion following \eqref{fl:eq:group-average} and the exponentially small complement of $\V$ now give the joint Haar-independent limit \eqref{fl:eq:CLT}. This completes the proof of Theorem~\ref{fl:thm:main}.

\noindent\emph{Laboratory-frame vorticity.}
Let $\eta_N^{\rm ch}=\eta_N^+-\eta_N^-$, and write $\tau_a$ for translation by $a$. On the phase neighborhood,
\begin{equation*}
 \omega_N:=\frac1{\sqrt N}\sum_i\sigma_i\delta_{X_i}
 =\sqrt N\,q(\cdot-a_N)dx+\tau_{a_N}\eta_N^{\rm ch}.
\end{equation*}
The theorem describes the order-one remainder after subtracting the random macroscopic dipole. Keeping the laboratory frame gives a Gaussian law conditional on the phase, with covariance translated by that phase. Moving into the phase frame gives a fixed Gaussian law independent of the uniform phase.

\noindent\emph{Why the reduced determinant has the stated constant.}
For a smooth finite-rank translation-invariant interaction, the canonical operator is trace class and
$\trace T=G(0)-\tfrac12(b_{++}+b_{--}),\qquad \trace(\beta T-P)=\beta\trace T-2.$
Consequently the factor in \eqref{fl:eq:Zasymp} can be rewritten as
$e^{-B-1}\det\nolimits_2(I-\beta T+P)^{-1/2} =e^{-\beta G(0)/2}\det{}'(I-\beta T)^{-1/2}.$
This is the ordinary finite-rank Laplace constant, with the two zero directions omitted. For the logarithmic kernel $G(0)$ is infinite and the ordinary determinant is not defined; the combined expression on the left is the finite, correctly renormalized form. In particular, neither the finite diagonal correction $B$ nor the factor $e^{-1}$ should be discarded.

\noindent\emph{Precision form and fixed populations.}
For a relative density fluctuation $f\in\HH$, the precision is the density Hessian
\begin{equation*}
\ip f{(I-\beta T)f}_\HH
 =\frac12\sum_\sigma\int\rho_\sigma f_\sigma^2
 -\frac\beta4 Q(\rho_+f_+-\rho_-f_-),
\end{equation*}
restricted to $\Pi\HH$. The two species mass constraints are built into $\HH$; this is the quenched equal-population ensemble. Randomizing the populations would introduce additional finite-dimensional modes and is not covered by this covariance formula without modification.

\subsection{Critical behavior}
The preceding Gaussian theorem is for fixed $4\pi^2<\beta<16\pi$.
Its proof is not uniform at either endpoint. At $4\pi^2$, the unique
global minimizer is still flat, but the first Laplacian eigenspace is
four-dimensional and the quadratic precision vanishes there.
The following statement records what can be concluded at that
parameter from the arguments included here.
\begin{proposition}\label{critical:prop}
At $\beta=4\pi^2$,
\begin{equation*}
 (L_n^+,L_n^-)\longrightarrow(dx,dx)\quad\hbox{in probability},
 \qquad \frac1N\log Z_N^\pm(4\pi^2)\longrightarrow0,
 \qquad Z_N^\pm(4\pi^2)\ge cN
\end{equation*}
for all sufficiently large even $N$, with $c>0$ independent of $N$.
\end{proposition}
The first two assertions follow from the sharp inequality and
Corollary~\ref{mf:thm:ldp}. We prove the last one using a finite mixture
of product trial measures.
The key observation is an exact finite-particle identity. Let $\rho^{(j)}=(\rho_+^{(j)},\rho_-^{(j)})$ be any finite family of smooth positive pairs, let $P_{N,j}$ be the corresponding two-species product laws, and let $J$ be a uniform label. Write $\overline P_N=K^{-1}\sum_jP_{N,j}$. The entropy chain rule gives
\begin{equation*}
\Ent(\overline P_N\mid dx^N)=\frac NK\sum_j \mathcal S(\rho^{(j)})-I(J;X),
\end{equation*}
where $I$ is mutual information. Direct pair counting gives
\begin{equation*}
\frac\beta N\Expect_{P_{N,j}}H_N^\pm-N\mathcal S(\rho^{(j)})
=-N\A_\beta(\rho^{(j)})-B_j,\quad
B_j=\frac\beta4[Q(\rho_+^{(j)})+Q(\rho_-^{(j)})].
\end{equation*}
The Gibbs variational inequality with trial law $\overline P_N$ therefore yields
\begin{equation}
\log Z_N^\pm(\beta)\ge I(J;X)-\frac1K\sum_j[N\A_\beta(\rho^{(j)})+B_j].\label{mf:eq:mixture-lower}
\end{equation}

We use the following elementary information estimate. Suppose the labels form an integer grid of dimension $d$, and an estimator $\widehat J(X)$ has integer displacement $\Delta=J-\widehat J$ with $\Expect|\Delta|^2\le C$. For a periodic grid use the coordinatewise wrapped displacement. Since $J$ is recovered from $(\widehat J,\Delta)$,
$H(J\mid X)\le H(J\mid\widehat J)\le H(\Delta).$
Comparison with the probability mass $Z_d^{-1}e^{-|n|^2}$ on $\mathbb Z^d$ gives $H(\Delta)\le\Expect|\Delta|^2+\log Z_d\le C'$. Consequently,
\begin{equation}
I(J;X)\ge\log K-C'.\label{mf:eq:information-grid}
\end{equation}
The constants are independent of the size of the grid.

\begin{proof}[Proof of the lower bound in Proposition~\ref{critical:prop}]
Let $e_1,\ldots,e_4$ be a real $L^2$-orthonormal basis of the first eigenspace, and write $h_a=\sum_{j=1}^4a_je_j$, $\rho_\pm^a=1\pm h_a$. For $|a|$ sufficiently small these are positive probability densities. Since $Gh_a=\frac1{4\pi^2}h_a$, Taylor expansion of the entropy gives exact cancellation of the quadratic terms:
\begin{equation*}
\A_{4\pi^2}(1+h_a,1-h_a)
=\frac1{12}\int h_a^4+O(|a|^6)\le C|a|^4.
\end{equation*}
Also $B_a=\tfrac12\|h_a\|_2^2$. Fix a small $r>0$, put $L_N=\lfloor rN^{1/4}\rfloor$, and take the coefficient grid
$a=N^{-1/2}k,\qquad k\in\{-L_N,\ldots,L_N\}^4.$
It has $K_N=(2L_N+1)^4\ge cN$ points. Uniformly on this grid, $N\A_{4\pi^2}(\rho^a)+B_a\le C$.

Under the product law of $\rho^a$, the empirical estimator
\begin{equation*}
\widehat a_j=\frac12\left(\int e_j\,dL_n^+-\int e_j\,dL_n^-\right)
\end{equation*}
has mean $a_j$ and mean-square error at most $C/N$. Rounding $\sqrt N\widehat a$ to the nearest grid point, with clipping at its boundary, produces an integer label estimator with uniformly bounded squared displacement. Equation \eqref{mf:eq:information-grid} gives $I(J;X)\ge\log K_N-C$. Inserting this and the uniform action bound into \eqref{mf:eq:mixture-lower} yields
$\log Z_N^\pm(4\pi^2)\ge\log K_N-C\ge\log N-C,$
as required.
\end{proof}

The local behavior of the action is described by its quartic expansion. Let
\begin{equation*}
 v=a_1\cos2\pi x+a_2\sin2\pi x
   +a_3\cos2\pi y+a_4\sin2\pi y,
 \qquad r_x^2=a_1^2+a_2^2,\quad r_y^2=a_3^2+a_4^2.
\end{equation*}
The Taylor expansion \eqref{eq:balanced-full-Taylor} and its first-eigenspace computation, with the $\beta$-dependent quadratic term restored, give
\begin{equation}\label{critical:quartic}
 \F_\beta(v)=\frac14\left(\frac{4\pi^2}\beta-1\right)
 (r_x^2+r_y^2)+\frac1{64}(r_x^4+r_y^4)+O(|a|^6).
\end{equation}
For completeness, let $P_1$ be the first-eigenspace projection and
work in mean-zero $C^{2,\alpha}$, $0<\alpha<1$. Set
\begin{equation*}
 \mathcal R_\beta(u)=-\beta^{-1}\Delta u
 -\frac12\left(\frac{e^u}{A_+(u)}-\frac{e^{-u}}{A_-(u)}\right).
\end{equation*}
On the complement of $E_1$, the derivative of
$(I-P_1)\mathcal R_{4\pi^2}$ at zero is
$-\frac1{4\pi^2}\Delta-I$, an isomorphism onto the corresponding
mean-zero $C^{0,\alpha}$ complement because the next eigenvalue is
$8\pi^2$. The analytic implicit-function theorem gives a correction
$w_\beta(v)\perp E_1$ for $\beta$ near $4\pi^2$.
The map $\mathcal R_\beta$ is odd, the linear cross term vanishes, and
there is no quadratic nonlinearity. Hence $w_\beta(v)=O(|a|^3)$
uniformly for such $\beta$. Orthogonality eliminates the quadratic
cross term in the action; its quartic mixed term is $O(|a|^6)$.
Thus substituting $v+w_\beta(v)$ changes the action only at order six, so
\eqref{critical:quartic} is also the reduced quartic form.
Writing $\delta=1-4\pi^2/\beta$, the quartic polynomial in
\eqref{critical:quartic} is minimized at
$r_x^2=r_y^2=8\delta$ when $\delta>0$, with value $-2\delta^2$;
a stripe has the larger value $-\delta^2$. The exact classification
already identifies the globally minimizing branch. This polynomial
calculation only describes its leading local action.

\end{document}